%% file: main.tex
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm,
            headheight=14pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage{enumitem,booktabs,fancyhdr,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{navy}{RGB}{18,66,111}
\definecolor{teal}{RGB}{0,111,99}
\usepackage[colorlinks,linkcolor=navy,citecolor=teal,urlcolor=teal,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=0,
  pdftitle={Finite Fuller order for generic control-affine systems with a control ball of arbitrary dimension},
  pdfauthor={Haibo Lu},
  pdfsubject={Geometric control theory and time minimization},
  pdfkeywords={Fuller phenomenon, chattering, Pontryagin maximum principle, Goh matrix, switching}]{hyperref}
\setlist{leftmargin=*,itemsep=.24em,topsep=.38em}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\B}{\overline{\mathbb B}}
\newcommand{\dd}{\mathrm d}
\newcommand{\TT}{\mathsf T}
\newcommand{\cF}{\mathcal F}
\newcommand{\cX}{\mathcal X}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cE}{\mathcal E}
\newcommand{\cG}{\mathcal G}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Hp}{H^\dagger}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Var}{Var}
\newcommand{\wh}{\widehat}

\title{\bfseries Finite Fuller order for generic control-affine
systems with a control ball of arbitrary dimension}
\author{Haibo Lu\\[2pt]\normalsize Shanghai Institute of Technology}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For smooth control-affine systems with controls in the closed
unit ball of $\R^k$, we study repeated accumulations of times at
which a Pontryagin extremal admits no smooth local control.
We prove that, on a relatively open dense set
of independent drift and control fields, every extremal has Fuller order
at most $2n-k-2$ for odd $k$ and $2n-k-1$ for even $k$, where $n$ is
the state dimension. This answers the odd-input question of Boarotto,
Chitour and Sigalotti. The proof uses an endpoint condition on
a segment of compatible controls. We also treat tuples that can
lose rank. For $k\ge2$, every time minimizer of a generic tuple
in either space has a unique maximizing covector ray and a switching
zero set of bounded Fuller order. If also $k(k+1)/2+1\ge2n$,
we bound the jump count and total variation uniformly for each
such tuple, compact state region and bounded time horizon.
\end{abstract}

\input{introduction}
\input{return}
\input{jets}
\input{incidence}
\input{dependence}
\input{structure}
\input{optimalrank}
\input{spacing}
\input{cusp}
\input{uniform}
\input{variation}

\input{sharpness}

\input{verification}
\input{comparison}
\appendix
\input{geometry}
\input{quantitative}
\input{minimizers}

\section*{Use of artificial intelligence}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

\input{references}
\end{document}

%% file: introduction.tex
\section{Introduction}\label{sec:statement}

An optimal control can switch infinitely often in a finite time.
In Fuller's example \cite{F60,F}, a bounded input drives a double
integrator and the cost is the integral of the squared tracking
error. The switches accumulate at a single time.
If the accumulation times themselves accumulate,
one can ask how many times this process may repeat. For the
minimum-time problem with a Euclidean ball of controls, Boarotto
and Sigalotti \cite[Theorem~3]{BS} proved a generic finite bound
in the scalar case. Boarotto, Chitour and Sigalotti
\cite[Theorem~6]{BCS} proved such a bound for an even number of
controls when the drift and control fields are everywhere
independent. Both results concern every trajectory satisfying the
Pontryagin extremal equations. In \cite[\S1.3]{BCS} the authors ask
whether their theorem extends to an odd number of controls greater
than one. We prove that it does.

\subsection{The system and the singular set}

Let $M$ be a smooth connected $n$-manifold, $n\ge1$. For a tuple
$f=(f_0,\ldots,f_k)$ of smooth vector fields, set
\begin{equation}\label{eq:model}
 \dot q=F_u(q),\qquad F_v=f_0+\sum_{i=1}^k v_i f_i,\qquad
 u\in L^\infty([0,T],\B^k),\qquad
 \B^k=\{v\in\R^k:\abs{v}\le1\}.
\end{equation}
Here $0<T<\infty$ is arbitrary. A trajectory is a Lipschitz
solution of \eqref{eq:model} almost everywhere. We call it a
\emph{time minimizer} if no admissible trajectory joins its
endpoints in less time.

We use the time-extremals of
\cite[Theorem~7 and Definition~8]{BCS}. A time-extremal
trajectory, or simply an \emph{extremal}, admits a control $u$
as in \eqref{eq:model} and an absolutely continuous lift
$\lambda=(q,p)$ with $p(t)\in T^*_{q(t)}M\setminus\{0\}$ for
every $t\in[0,T]$, such that almost everywhere
\begin{equation}\label{eq:pmp}
 \dot\lambda=\cX_u(\lambda),\qquad
 \cX_v(q,p)=\big(F_v(q),-(\dd F_v(q))^\TT p\big),\qquad
 p(F_u(q))=\max_{v\in\B^k}p(F_v(q)).
\end{equation}
We have written the cotangent lift in local coordinates with $v$
held fixed. There is no restriction on the value of the maximized
Hamiltonian. Every time minimizer has such a lift by the Pontryagin
maximum principle. We call $(q,\lambda,u)$ an extremal triple.

For a trajectory $q$, let $O_q$ be the largest relatively open
subset of $[0,T]$ on which an associated control has a smooth
representative. Following \cite[Definitions~2--3]{BCS}, put
$\Sigma_q=[0,T]\setminus O_q$. For a closed set $D\subset[0,T]$,
let $D^{(0)}=D$ and let $D^{(j+1)}$ be the set of nonisolated
points of $D^{(j)}$. All neighborhoods are taken in $[0,T]$,
including at $0$ and $T$. The Fuller times of order $j$ form the set
\[
             \Sigma_j=\Sigma_q^{(j)}\setminus\Sigma_q^{(j+1)} .
\]
Thus the bound $K$ on the Fuller order means
$\Sigma_q^{(K+1)}=\varnothing$. In particular no points remain
after removing all the finite layers. Each $\Sigma_j$ is discrete in its
subspace topology and hence countable. Already for $K=1$ the
definition allows infinitely many switches.
The smoothness criterion also detects singularities of continuous
controls. For example, in a different double-integrator problem
with unbounded scalar control and a strictly convex control cost,
Brunovsk\'y and Mallet-Paret \cite[\S\S2--4]{BMP} obtain continuous
optimal controls whose points of nondifferentiability accumulate
in finite time.

\subsection{A uniform order bound for all extremals}

Give $\mathrm{Vec}(M)$ the strong Whitney $C^\infty$ topology
and $\mathrm{Vec}(M)^{k+1}$ the product topology. For
$1\le k\le n-1$ we first work in the relative space
\[
 \cF_k(M)=\{f\in\mathrm{Vec}(M)^{k+1}:
      f_0(q)\wedge\cdots\wedge f_k(q)\ne0\ \text{for every }q\in M\}.
\]
This is the frame space of \cite[Definition~5]{BCS}. Independence
includes the drift. We do not assume compactness of $M$.
If the frame space is empty the relative assertion is vacuous.
In a frame the control of a given trajectory is unique
almost everywhere, so its local smooth representatives agree on
overlaps. We use $\Sigma$ for $\Sigma_q$.

\begin{theorem}\label{thm:main}
Let $1\le k\le n-1$. There exists a relatively open dense subset
$\mathcal U\subset\cF_k(M)$ such that for every $f\in\mathcal U$,
every $T>0$ and every time-extremal trajectory of \eqref{eq:model}
on $[0,T]$,
\begin{equation}\label{eq:main}
 \Sigma^{(K+1)}=\varnothing,\qquad
 \Sigma=\bigcup_{j=0}^K\Sigma_j,\qquad
 K=
 \begin{cases}
 2n-k-2 &\text{if $k$ is odd},\\
 2n-k-1 &\text{if $k$ is even}.
 \end{cases}
\end{equation}
In particular the dimension-only bound $2n-3$ holds for every
admissible number of controls.
\end{theorem}

For $k=2m$, $2m+1\le n$, the existence of an order bound depending
only on $n$ is precisely \cite[Theorem~6]{BCS}.
Our proof also answers the separate question in
the first paragraph of \cite[\S1.3]{BCS} about dependence of the
fields. In Theorem~\ref{thm:dependent} we obtain the bound
$\max(0,2n-k-1-\mathbf 1_{\{k\ {\rm odd}\}})$ on an open dense
subset of the full product for any $n,k\ge1$. It holds even for the
singular times of each individual control in an extremal triple.
The drift varies in this product. An assertion of genericity there
does not imply one with a prescribed drift.

For $k=1$, Boarotto and Sigalotti \cite[Theorem~3]{BS} obtained
the generic bound $(n-1)^2$ on the full space of pairs of fields.
On that space Theorem~\ref{thm:dependent} gives $2n-3$ for
$n\ge2$. The bounds agree for $n=2$, and $2n-3$ is smaller
for $n>2$. In dimension three our bound for
all extremals is three. For time minimizers in that dimension,
Boarotto and Sigalotti \cite[Theorem~30]{BS} give the sharper
generic bound two.

\subsection{Why one kernel direction matters}

For an extremal lift write
\[
 h=(p(f_i))_{i=1}^k,\qquad
 a=(p([f_0,f_i]))_{i=1}^k,\qquad H=(p([f_i,f_j]))_{i,j=1}^k.
\]
The switching vector $h$ satisfies $\dot h=a-Hu$, and $u=h/|h|$
almost everywhere off $h=0$. Thus a nonsmooth time must be a
zero of $h$. At an accumulation of such times the average control
between two zeros gives, in the limit, a solution of $Hv=a$ in
the closed ball. We call such a control $v$ \emph{compatible}.

When $H$ is invertible, the compatible control must have norm one
at an accumulation of nonsmooth times \cite[Proposition~20]{BCS}.
For even $k$, \cite[Propositions~19 and 28]{BCS} give the skew
block equations at deficient rank and, at nonisolated singular
times, the range condition $a\in\im H$. For either parity and
$d=\dim\ker H\ge2$, the skew Schur complement gives $d(d-1)/2$
equations beyond the $d$ range equations (see \eqref{eq:block}). In odd size,
maximal rank gives $d=1$. The skew complement then vanishes
identically. Moreover $H S^{k-1}=H\B^k$ since one can complete
a vector to unit length in the kernel. In particular the separation
hypothesis of \cite[(3.2), Theorem~3.4]{AB} fails at every
compatible point of this rank.

Let $e$ be a local unit kernel vector. The equation $e\cdot a=0$
holds at the accumulation time. On an interval where $h=0$ we
could differentiate this equation to determine the free component
of $v$ along $e$. This may use up the only equation. In addition,
the extremal can leave the zero set between consecutive visits.
We show that at the accumulation time the derivative of $e\cdot a$
along the lifted dynamics vanishes for an \emph{endpoint} of the
segment of compatible controls. The derivative includes the variation
of $e$. The proof uses a supporting hyperplane of the ball to
control the transverse rotation of $h/|h|$.

We then work in spaces of jets of the vector fields with an
additional covector. At each further accumulation, a lifted
velocity must be a limit of secants of the preceding set of
constraints. If this requirement cost no dimension, we could
construct smooth constrained arcs through arbitrary higher
extensions of the jets on an open patch. Differentiating along
these auxiliary arcs would give more independent equations at
each order than there are free control derivatives. The
contradiction proves the required increase in codimension even
when ranks change along the original extremal.

\subsection{Time minimizers}

For general extremals the set $D_h=h^{-1}(0)$ can contain a smooth
arc, even on an open family of systems. Time minimizers with at
least two controls satisfy a stronger result. Set
\[
 D_k=\binom{k+1}{2},\qquad B_k=D_k-k+2,\qquad
 J=\max(0,2n-D_k-1).
\]
The following theorem includes both the original frame class and
the full product. The generic sets may be chosen to satisfy the
preceding conclusions as well. A jump means that the one-sided
essential limits exist and are different. For a fixed tuple in
the indicated open dense set and a fixed compact state region,
the same constant $C$ in part~\textup{(b)} works for every
duration, minimizer and maximizing lift.

\begin{theorem}\label{thm:minimum}
Suppose $k\ge2$. In $\cF_k(M)$ when $k<n$, and in
$\mathrm{Vec}(M)^{k+1}$ for all $n,k$, there is an open dense
subset in the respective topology with the following properties
for every time minimizer of \eqref{eq:model}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The associated control is unique almost everywhere and has
norm one almost everywhere. On every subarc of positive length the
maximizing lift is unique up to multiplication of the covector by
a positive constant. For every such lift,
\[
                 D_h^{(J+1)}=\varnothing .
\]
\item If $D_k+1\ge2n$, $D_h$ is finite. The points of $D_h\cap(0,T)$
are precisely the jump times of the control, with smooth extensions from
both sides. At either endpoint the control extends smoothly from
the available side. On any compact state region there is a constant
$C$ such that every minimizer staying there has a representative with
\[
                 \#D_h+\Var_{[0,T]}u\le C(1+T).
\]
\end{enumerate}
\end{theorem}

For example, with five controls in dimension eight,
Theorem~\ref{thm:main} gives order at most nine for every extremal,
while Theorem~\ref{thm:minimum} gives a uniform bound on the number
of jumps of minimizers of bounded duration in a compact region.
With three controls in dimension four the corresponding orders are
three for $\Sigma_q$ and one for $D_h$ on minimizers.

We first exclude smooth interior minimizing controls by a direct
shortening argument. Next we identify the image of the first
variation tangent to the control sphere. This justifies a
second-variation test for the given lift on each subarc. At a
compatible zero we obtain either $H=0$, $a=0$ or a rank-two matrix
with a unique compatible unit control and $k-1$ further differential
conditions. The second alternative requires examining the angular
motion near a zero. Uniform estimates require comparing two
different time scales, since the endpoints and the minimizing arc
may vary together.

\paragraph{Organization.}
Sections~\ref{sec:return}--\ref{sec:inc} prove Theorem~\ref{thm:main}.
Section~\ref{sec:dependent} treats loss of rank.
Sections~\ref{sec:structure}--\ref{sec:cusp} prove the order bound
in Theorem~\ref{thm:minimum} and describe individual contacts.
Sections~\ref{sec:uniform} and~\ref{sec:variation} give the uniform
count and variation bound. Sections~\ref{sec:sharpness}
and~\ref{sec:examples} give sharpness results and examples
delimiting the hypotheses. Section~\ref{sec:limits} discusses the
remaining questions.
Appendix~\ref{sec:geometry} locates points of high order in the
bundle of covector rays. Appendices~\ref{sec:quantitative}
and~\ref{sec:minquant} give power estimates for clustering and
fractional regularity in all dimensions.

\paragraph{Conventions and notation.}
Manifolds are Hausdorff, second countable and without boundary.
Smooth means $C^\infty$,
with one-sided smoothness at endpoints. We use
$[f,g]=\dd g\,f-\dd f\,g$. A dot denotes time differentiation,
and $L_v$ denotes differentiation along $\cX_v$ with $v$ fixed.
We use $|\cdot|$ for Euclidean length and for Lebesgue measure of
time sets. A fixed smooth Riemannian metric gives the norm $|p|$.
In uniform estimates, constants may depend on the fields, the
metric and the compact state region.

%% file: return.tex
\section{An endpoint condition at a nonisolated singular time}\label{sec:return}

We first study a single extremal, with no genericity assumption.
The argument also works for dependent fields if we fix the
particular control of an extremal triple and record its failures
of local smooth representability. We denote this closed set by
$\Sigma_u$. For frames, $\Sigma_u=\Sigma_q=\Sigma$.
In the local argument we use $\Sigma=\Sigma_u$ in either case.

\subsection{The switching equations and compatibility}

For $i=0,\ldots,k$ set $h_i=p(f_i(q))$. In terms of the
switching vector, drift brackets and Goh matrix, respectively,
\[
 h=(h_i)_{i=1}^k,\qquad
 a=(p([f_0,f_i]))_{i=1}^k,\qquad H=(p([f_i,f_j]))_{i,j=1}^k,
\]
the extremal equations give
\begin{equation}\label{eq:sw}
 H^\TT=-H,\qquad \dot h=a-Hu,\qquad
 r=\abs h,\qquad u=h/r\ \text{a.e. on }\{r>0\}.
\end{equation}
Indeed, $\frac{\dd}{\dd t}p(f_i)=p([F_u,f_i])$ with the control frozen
in the bracket. Off $h=0$ the maximizing feedback is smooth and the
lift satisfies a smooth ordinary differential equation. Thus
$\Sigma\subset\{t:h(t)=0\}$. An entire interval of zeros can have
smooth control. Throughout the proof,
\begin{equation}\label{eq:rdot}
 \dot r=u\cdot\dot h\quad\text{a.e.}
\end{equation}
This also holds on $h=0$ since absolutely continuous functions have
derivative zero almost everywhere on any fixed level set. Locally
$\lambda$ is Lipschitz by \eqref{eq:pmp}, and smooth functions of it
are Lipschitz on a sufficiently small closed interval.

If $t_*\in\Sigma^{(1)}$, a sequence of other singular times tends to
$t_*$. A subsequence of the interval averages of $u$ converges to
some $u_*\in\B^k$. Integration of \eqref{eq:sw} between the zeros
and continuity give
\begin{equation}\label{eq:compatible}
 h(t_*)=0,\qquad a(t_*)=H(t_*)u_*.
\end{equation}
For even $k$ this is the averaging argument of
\cite[Lemma~10]{BCS} applied to the components of $h$.
For any $k$ it uses only the vanishing of $h$ at the two ends
of each interval. The other singular times approaching $t_*$
need not be isolated.
Let $\Hp$ be the inverse of $H$ on $(\ker H)^\perp$ extended by zero on
$\ker H$. Put $w=\Hp a$. At \eqref{eq:compatible} the compatible controls
are $(w+\ker H)\cap\B^k$, and $\abs w\le1$. We call a zero of
$h$ \emph{compatible} if $a\in H\B^k$ at that time, and
\emph{incompatible} otherwise.

If $H$ is invertible near $t_*$, let $P=r-w\cdot h$. By
\eqref{eq:sw}--\eqref{eq:rdot} and skew symmetry,
$\dot P=-\dot w\cdot h$ almost everywhere. When $\abs{w(t_*)}<1$
one has $P\ge\delta r$ locally for some $\delta>0$. Gronwall's
inequality in both directions from a zero forces $h=0$ locally. Then
$u=w$ a.e., so \eqref{eq:pmp} is a smooth closed-loop equation.
Thus at $t_*\in\Sigma^{(1)}$ with $H$ invertible one has
$\abs w=1$, recovering \cite[Proposition~20]{BCS}.
The same support function will enter the analysis of a
one-dimensional kernel, where its derivative has an extra term.

\subsection{The compatible segment}

Suppose now $\dim\ker H(t_*)=1$. Then $k$ is odd and the rank
is maximal among skew $k\times k$ matrices. It stays $k-1$ on a
neighborhood in the cotangent bundle. Take a smooth local unit vector
$e$ spanning the kernel, put $\alpha=e\cdot a$, and define
\begin{equation}\label{eq:bc}
 b=L_w\alpha,\qquad c=L_{w+e}\alpha-L_w\alpha,\qquad
 L_{w+z e}\alpha=b+cz .
\end{equation}
In \eqref{eq:bc}, first compute $L_v\alpha$ at fixed $v$, then
substitute the indicated control. This function is affine in $v$.
All the coefficients in \eqref{eq:bc} are smooth, as is $w$.
Indeed,
$\Hp=(H+ee^\TT)^{-1}-ee^\TT$. The derivative $L_v\alpha$
includes the derivative of $e$. In the following theorem the endpoint
equations are independent of the choice of sign of $e$.

\begin{theorem}[Endpoint condition]\label{thm:return}
Let $t_*\in\Sigma^{(1)}$ and $\dim\ker H(t_*)=1$. In addition to
\eqref{eq:compatible} one has, at $t_*$,
\begin{equation}\label{eq:endpoint}
 \alpha=0,\qquad \rho=\sqrt{1-\abs w^2},\qquad
 (b+\rho c)(b-\rho c)=0.
\end{equation}
In particular $L_v\alpha=0$ for at least one endpoint $v$ of
$(w+\R e)\cap\B^k$, including the case of a singleton. No genericity
assumption is used.
\end{theorem}

For $k=1$ we may take $e=1$. Then $w=0$ and
\eqref{eq:endpoint} reduces to $p([f_0\pm f_1,[f_0,f_1]])=0$
for at least one sign, as in \cite[Theorem~18]{BS}.
With several inputs the direction $h/r$ can rotate transversely.
Its instantaneous component along $e$ can exceed $\rho$ in
absolute value even though the compatible segment ends at
$\pm\rho$ in that coordinate. Figure~\ref{fig:chord} illustrates
the support inequality that we will integrate instead.

\input{chord}

\noindent\emph{Proof of Theorem~\ref{thm:return}.}
We first eliminate the derivative of the transverse switching
components from the equation for $\alpha$. The case of a singleton
then follows from control averages. For a nontrivial segment we
must distinguish the two strict inequalities between $|b|$ and
$\rho|c|$.

\paragraph{The correction to $\alpha$.}
We translate $t_*$ to zero. Suppress the argument $\lambda(t)$ on smooth
coefficient functions. On a fixed small compact time neighborhood use
$\nu=e\cdot u$ and $s=e\cdot h$. Write $L_v\alpha=L_0\alpha+g v$
with $g$ a row vector. Projecting \eqref{eq:sw} gives
\begin{equation}\label{eq:elim}
 a=Hw+\alpha e,\qquad u=w+\nu e-\Hp\dot h .
\end{equation}
We introduce the corrected variable $y$ and the gap $P$ by
\begin{equation}\label{eq:correction}
 y=\alpha+g\Hp h,\qquad P=r-w\cdot h .
\end{equation}
The three scalar functions $s,y,P$ satisfy, almost everywhere,
\begin{equation}\label{eq:system}
 \dot s=y+O(r),\qquad
 \dot y=b+c\nu+O(r),\qquad
 \dot P=y\nu+O(r).
\end{equation}
Indeed, $\dot s=\alpha+\dot e\cdot h$,
$\dot\alpha=b+c\nu-g\Hp\dot h$, and
\[
 \dot P=(u-w)\cdot\big(\alpha e-H(u-w)\big)-\dot w\cdot h
        =\alpha\nu-\dot w\cdot h .
\]
Differentiating the correction cancels the term containing $\dot h$.
All coefficients used here are locally Lipschitz in time. Each $O(r)$
is bounded in absolute value by $Cr$ with a constant independent of
the return interval. In particular, no differentiation of $u$ occurs.

By \eqref{eq:compatible}, $h(0)=0$, $\alpha(0)=0$, and $y(0)=0$.
There are other singular times tending to zero from at least one side.
We take that side to be positive. For the other orientation, replacing
$t$ by $-t$ in all functions and changing the signs of $y,\alpha,H,\Hp$
leaves \eqref{eq:elim} and \eqref{eq:system} valid with $b,c,w,e,\nu$
simply composed with the reversal. Equivalently one reverses all
fields and negates the covector on the reversed path. This convention
also covers either endpoint of $[0,T]$.

\paragraph{A single compatible control.}
Suppose $\abs{w(0)}=1$. Take return times $L\downarrow0$ with
$h(L)=0$. Every cluster point of $L^{-1}\int_0^L u$ is compatible,
so these averages converge to $w(0)$. Since $\abs u\le1$,
\[
 \frac1L\int_0^L\abs{u-w(0)}^2\,\dd t
 \le 2-2w(0)\cdot\frac1L\int_0^Lu\,\dd t\longrightarrow0.
\]
Consequently $\int_0^L\abs{\nu}=o(L)$. Also
$\sup_{[0,L]}r=o(L)$ by \eqref{eq:sw} and $a(0)=H(0)w(0)$.
Equation \eqref{eq:system} gives $y(t)=b(0)t+o(L)$ uniformly on
$[0,L]$. Thus $0=s(L)=b(0)L^2/2+o(L^2)$, as required.

\paragraph{A nontrivial segment.}
Now $\abs{w(0)}<1$, so $\rho(t)=\sqrt{1-\abs{w(t)}^2}$ is bounded
below by a positive constant on a short interval. Here $P\ge\delta r$
and $P(0)=0$. As $\abs{y(t)}\le Ct$, \eqref{eq:system} and Gronwall
give
\begin{equation}\label{eq:rbound}
 r(t)\le Ct^2.
\end{equation}
We rule out both strict inequalities between $\abs{b(0)}$ and
$\rho(0)\abs{c(0)}$.

\paragraph{Case 1. The derivative has no root on the segment.}
Assume $\abs{b(0)}>\rho(0)\abs{c(0)}$. Integrate \eqref{eq:elim}
from $0$ to $t$ and integrate the last term by parts. Its integral
is $O(t^2)$ by \eqref{eq:rbound}. With bars for averages over this
interval,
\[
 \bar u=w(0)+\bar\nu\, e(0)+O(t),\qquad
 \abs{\bar\nu}\le \rho(0)+O(t).
\]
The inequality uses $\abs{\bar u}\le1$, orthogonality and $\rho(0)>0$.
Hence $y(t)=t(b(0)+c(0)\bar\nu)+O(t^2)$ has the sign of $b(0)$
and magnitude at least $\eta t$ for some $\eta>0$ and small positive
$t$. From $\dot s=y+O(t^2)$ it follows that $s$ has no such return
to zero.

\paragraph{Case 2. The derivative has an interior root and $c(0)\ne0$.}
Assume $\abs{b(0)}<\rho(0)\abs{c(0)}$. On a smaller interval $c$
is bounded away from zero and $\ell=-b/c$ satisfies
$\abs{\ell}<\rho$. Set
\begin{equation}\label{eq:energy}
 Q=P-\ell s=r-(w+\ell e)\cdot h,\qquad E=Q-\frac{y^2}{2c}.
\end{equation}
For constants $\delta,C>0$ we have
\begin{equation}\label{eq:estE}
 \delta r\le Q\le 2r,\qquad E(0)=0,\qquad
 \abs{\dot E}\le C(r+y^2).
\end{equation}
In fact the terms $y\nu-\ell y-(y/c)(b+c\nu)$ cancel.
The derivatives of the coefficients are bounded, $\abs s\le r$,
and $y$ is bounded. If $c<0$, $E$ controls $r+y^2$ from below by
a positive multiple. Thus $h=0$ locally by Gronwall.

It remains to handle $c>0$. Fix a small return $h(L)=0$ and put
$M_L=\max_{[0,L]}\abs y$. Since $r\le C(\abs E+y^2)$,
\eqref{eq:estE} gives
\begin{equation}\label{eq:saddle}
 \max_{[0,L]}\abs E\le CLM_L^2,\qquad
 \max_{[0,L]}r\le CM_L^2,\qquad y(L)^2\le CLM_L^2.
\end{equation}
The last inequality uses $Q(L)=0$. Suppose $M_L>0$. For small $L$ a
maximum is attained at some $\tau\in(0,L)$ and
\begin{equation}\label{eq:peak}
 2r(\tau)\ge Q(\tau)=E(\tau)+M_L^2/(2c(\tau))\ge\eta M_L^2
\end{equation}
with $\eta>0$ independent of $L$. Take $t_0$ to be the last zero of
$y$ before $\tau$, possibly $0$, and put $\sigma=\operatorname{sign}y(\tau)$.
On $[t_0,\tau]$ consider the nonnegative gap
\[
 D=P-\sigma\rho s=r-(w+\sigma\rho e)\cdot h.
\]
At $t_0$ one has $\delta r(t_0)\le Q(t_0)=E(t_0)$, so
$D(t_0)\le CLM_L^2$. The unit vector $w+\sigma\rho e$ satisfies
$(w+\sigma\rho e)\cdot u\le1$. Consequently
\begin{equation}\label{eq:normal}
 \sigma\nu-\rho
 \ \le\ \frac{\abs w^2-w\cdot u}{\rho}
 \ =\ \frac{w^\TT\Hp\dot h}{\rho}.
\end{equation}
As $\sigma y=\abs y$ there, equations \eqref{eq:system} and
\eqref{eq:normal} give
\[
 \dot D\le R\dot h+Cr,\qquad R=\frac{\abs y\,w^\TT\Hp}{\rho}.
\]
The row $R$ is Lipschitz with $\abs R\le CL$ and
$\abs{\dot R}\le C$ a.e. Integration by parts yields
\[
 D(\tau)\le D(t_0)+[Rh]_{t_0}^\tau+
 \int_{t_0}^\tau (C+\abs{\dot R})r\,\dd t\le CLM_L^2.
\]
By \eqref{eq:peak} the lift is smooth near $\tau$, with the smooth
representative $u=h/r$. At $\tau$ both vectors in the next difference
are unit vectors, so
\[
 \abs{u-(w+\sigma\rho e)}^2=\frac{2D}{r}\le CL .
\]
In particular $\sigma\nu\ge\rho-C\sqrt L$. At this point
\eqref{eq:system} holds with the same error bound by smoothness.
Thus
\[
 \sigma\dot y(\tau)\ge c(\tau)\rho(\tau)-\abs{b(\tau)}
                       -C\sqrt L-Cr(\tau)>0
\]
for small $L$. This contradicts the interior maximum of $\abs y$.
We conclude $M_L=0$ and $h=0$ throughout any sufficiently short
return interval in this case.

\paragraph{Conclusion of Theorem~\ref{thm:return}.}
On the interior of any such zero interval, \eqref{eq:elim} gives
$\alpha=0$ and $u=w+\nu e$ almost everywhere. Then
$0=\dot\alpha=b+c\nu$ almost everywhere and $c\ne0$. The smooth
feedback $u=w+\ell e$ makes the lift and a representative of $u$
smooth there. This also handles the case $c<0$ above. Choose $L$
from a strictly decreasing sequence of other singular times converging
to zero. A subsequent singular time is strictly inside $(0,L)$,
a contradiction. This proves \eqref{eq:endpoint}.\hfill$\square$

\begin{remark}\label{rem:returnstrength}
At
$h=\alpha=0$, $\abs w<1$, there are no nearby returns if $|b|>\rho|c|$.
If $|b|<\rho|c|$ and $c<0$, the lift follows a smooth singular
arc locally. If $|b|<\rho|c|$ and $c>0$, every sufficiently short
return interval based there is a smooth singular arc in its interior.
These assertions require no rank assumptions at distant times.
\end{remark}

\subsection{A larger exceptional set}\label{sec:regularpieces}

To distinguish a smooth singular interval from a change of
feedback, we enlarge the set of times under study. For an extremal
lift $\lambda$ and its given control let $\cE_\lambda$ be the complement
in $[0,T]$ of the union of all relatively open intervals of the
following three types, with the conditions imposed throughout.
\begin{enumerate}[label=(\roman*)]
\item $h\ne0$.
\item $h=0$, $H$ is invertible and $\abs w<1$.
\item $h=0$, $\dim\ker H=1$, $\abs w<1$ and $\abs b<\rho\abs c$.
\end{enumerate}
In these three cases respectively the feedback is
\begin{equation}\label{eq:three}
 h/r,\qquad w,\qquad w-(b/c)e .
\end{equation}
Indeed in (iii) $c\ne0$, and the calculation at the end of the
proof of Theorem~\ref{thm:return} applies. The third formula is
unchanged by reversing $e$. Each feedback is smooth on its local
domain in the cotangent bundle. The last two have norm strictly
less than one. Thus
\begin{equation}\label{eq:incl}
 \Sigma_q\subset\Sigma_u\subset\cE_\lambda\subset h^{-1}(0),\qquad
 \partial_{[0,T]}(h^{-1}(0))\subset\cE_\lambda .
\end{equation}
In particular an isolated smooth contact with $h=0$ belongs to
$\cE_\lambda$. The first inclusion follows because the selected
control is one of the controls associated with $q$.

For $k\ge2$ and any state and adjoint path $\lambda$ solving the
differential equations in \eqref{eq:pmp} with $p\ne0$ and a ball
control, \emph{even without maximization}, define
\[
 \cG_\lambda=\{t:h(t)=0,\ H(t)=0\}.
\]

Both closed sets admit the same initial constraints for the
iteration in Section~\ref{sec:inc}.

\begin{lemma}\label{lem:larger}
At each time in $\cE_\lambda^{(1)}$, compatibility
\eqref{eq:compatible} holds. For nullity zero one also has
$\abs w=1$, and for nullity one \eqref{eq:endpoint} holds.
At each time in $\cG_\lambda^{(1)}$ one has $h=0$, $H=0$ and $a=0$.
\end{lemma}
\begin{proof}
At a nonisolated time of either set we may average $\dot h=a-Hu$
between zeros to get \eqref{eq:compatible}. This proves the claim for
$\cG_\lambda$. For $\cE_\lambda$, the invertible interior case
would give an interval of type (ii). With one kernel direction, the
singleton argument only needs zeros as return times. When $\abs w<1$
the exterior case forbids returns. Under the strict interior
inequality, every sufficiently short return interval has $h=0$
throughout. Its interior is then of type (iii) by continuity,
contradicting the presence there of another time of $\cE_\lambda$
from the same converging sequence.
\end{proof}

%% file: chord.tex
% Coordinates are rational. The tangents have slopes -3/4 and 3/4.
\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.46\linewidth}
\centering
\begin{tikzpicture}[x=2.25cm,y=2.25cm,font=\small,>=Stealth]
  \fill[navy!4] (0,0) circle[radius=1];
  \draw[-{Stealth[length=2mm]},black!66] (-1.14,0)--(1.36,0) node[right] {$x$};
  \draw[-{Stealth[length=2mm]},black!66] (0,-1.13)--(0,1.27) node[above] {$z$};
  \draw[navy,line width=.8pt] (0,0) circle[radius=1];
  \draw[densely dashed,black,line width=.55pt] (.08,1.19)--(1.28,.29);
  \draw[densely dashed,black,line width=.55pt] (.08,-1.19)--(1.28,-.29);
  \draw[teal,line width=1.7pt] (.6,-.8)--(.6,.8);
  \fill (0,0) circle[radius=1.3pt] node[below left] {$0$};
  \fill (.6,0) circle[radius=1.5pt] node[below right] {$w$};
  \fill[teal] (.6,.8) circle[radius=2pt];
  \fill[teal] (.6,-.8) circle[radius=2pt];
  \node[above right] at (.63,.84) {$v_+$};
  \node[below right] at (.63,-.84) {$v_-$};
  \draw[line width=.8pt,fill=white] (.28,.96) circle[radius=2pt];
  \draw[thin] (.23,.93)--(-.21,.72) node[left] {$u$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.52\linewidth}
\small
In the coordinates $x=(w/|w|)\cdot u$ and $z=e\cdot u$ the
ball projects onto the unit disk. The thick segment joins
$v_\pm=(3/5,\pm4/5)$. At the marked point
$u=(7/25,24/25)$ we have $z>\rho=4/5$. The two dashed
supporting lines give
\[
          \pm z-\rho\ \le\ \frac{|w|^2-w\cdot u}{\rho}
\]
for all points of the disk.
\end{minipage}
\caption{A compatible chord for $|w|=3/5$ and the supports of the ball at its ends.}
\label{fig:chord}
\end{figure}

%% file: jets.tex
\section{From accumulation to higher codimension}\label{sec:jets}

At a first accumulation we have equations on the fields through
order two. At a further accumulation we could try to differentiate
these equations. The difficulty is that their zero sets need not
be smooth, and the control need only be measurable. We prove a
dimension estimate that avoids both difficulties. It uses
differentiation along auxiliary smooth arcs and averaging along
the actual extremal.

\subsection{Lifted jets and the velocity at one lower order}
In the jet calculations $r$ indexes a derivative order. Let
$\cJ_r$ denote the open part of the bundle of $r$-jets of tuples
where the values of all $k+1$ fields are independent. Put
\[
 \cA_r=\cJ_r\times_M (T^*M\setminus 0).
\]
A point in coordinates is $x_r=(q,p,A_0,\ldots,A_r)$, with
$A_i=\dd^i f(q)$ the array of symmetric derivatives of the coordinate
components of the tuple. We use $\pi_j$ to truncate to order $j$,
keeping $q,p$. The lifted $r$-jet along a trajectory will be written
$x_r(t)=(j^r_{q(t)}f,\lambda(t))$. For $Y\in\cA_{r+1}$ and $v\in\R^k$
let $V^r_v(Y)\in T_{\pi_rY}\cA_r$ have components
\begin{equation}\label{eq:total}
 \dot q=W=F_v(q),\qquad
 \dot p=-(\dd F_v(q))^\TT p,\qquad
 \dot A_i=A_{i+1}(W,\cdot),\quad 0\le i\le r .
\end{equation}
This is intrinsic, being the velocity of the jet evaluation and
cotangent lift at frozen control. It is affine in $v$, and $W\ne0$
for \emph{every} $v$ by frame independence. The actual lifted jets
satisfy $\dot x_r=V^r_{u(t)}(x_{r+1})$ a.e.

We recall the facts of real algebraic geometry used below
\cite[Chapter~2]{BCR}. By Tarski--Seidenberg, semialgebraic sets
are closed under projection. Thus first-order formulas over the
reals using polynomial equalities and inequalities define
semialgebraic sets. In particular closures are semialgebraic.
Each finite family of semialgebraic sets admits a common finite
partition into smooth semialgebraic submanifolds such that the
frontier $\overline A\setminus A$ of each piece $A$ is a union of pieces of smaller dimension
\cite[Theorems~1.1, 1.3 and the discussion on p.~7]{Coste}.
Dimension adds in products, does not increase under projection
and is unchanged by closure \cite[Remark~1.4, Proposition~1.5
and Lemma~1.6]{Kuh}. In particular, off a set of smaller dimension
a semialgebraic set is locally a smooth manifold of its maximal
dimension. A semialgebraic subset of equal dimension in a smooth
semialgebraic manifold has nonempty relative interior.

We apply these facts in coordinate boxes. The universal expressions
for jets in each chart involve the arrays as independent variables.
No analytic structure on $M$ or analyticity of $f$ is required.

\subsection{A test using smooth arcs}
A smooth arc here consists of local smooth functions $q,p,v$ satisfying
the state and adjoint equations of \eqref{eq:pmp} for a smooth local
tuple $f$. We allow $v\in\R^k$ without any maximum condition in this
test. The following lemma compares the number of equations on
the fields to the number of freely variable control components.

\begin{lemma}\label{lem:arc}
Let $B\subset\cA_s$, $s\ge1$, be semialgebraic in a coordinate box.
Assume that on $B$ there are $m$ equations
$G(q,p,A_0,\ldots,A_a)=0$, $1\le a\le s$, defined by smooth
semialgebraic functions on an open neighborhood of the relevant
$a$-jets. Assume $\partial_{A_a}G$ has rank $m$ on $B$.
Suppose there is a fixed smooth semialgebraic function $U$ on
an open domain such that, on each smooth arc with $x_s(t)\in B$,
one can write locally
\begin{equation}\label{eq:free}
 v=U(q,p,A_0,A_1,z)
\end{equation}
for some smooth function $z$ with values in $\R^l$, $l<m$.
The case $l=0$ is allowed.
For any $N\ge1$ and $R\ge\max(s,a+N)$, the initial $R$-jets with
covector of these arcs lie in a semialgebraic subset of $\cA_R$
of codimension at least $(m-l)N$.
\end{lemma}

\begin{proof}
We adjoin $lN$ real parameters, written as $N$ vectors
$z_0,\ldots,z_{N-1}\in\R^l$, for the derivatives of $z$ through
order $N-1$. Using \eqref{eq:total} with $v=U$ and
$\dot z_j=z_{j+1}$ for $j<N-1$, we compute
$G_i=\dd^i G/\dd t^i$ for $1\le i\le N$. Each $G_i$ uses
only derivatives of $f$ through $a+i$ and of $z$ through $i-1$.
For a variation $T$ in the array of order $a+i$, one has
\begin{equation}\label{eq:symbol}
 \partial_{A_{a+i}}G_i[T]
   =\partial_{A_a}G\big[T(\underbrace{W,\ldots,W}_{i},\cdot)\big],
 \qquad W=F_{U}(q).
\end{equation}
Indeed for $i=1$ only $\dot A_a$ contains $A_{a+1}$, as $a\ge1$
and $U$ itself uses at most first derivatives of $f$. In passing
from $G_i$ to $G_{i+1}$ the only occurrence of $A_{a+i+1}$ is in
$\dot A_{a+i}$. This proves \eqref{eq:symbol} by induction. In
particular, derivatives of the feedback contribute only at lower
orders. For $W\ne0$ the contraction
in \eqref{eq:symbol} is onto the arrays of order $a$. Take a basis
with first vector $W$ and assign all components with the first $i$
slots fixed to $W$ by the specified symmetric array, extending by
symmetry and setting the remaining components to zero.

The Jacobian of $(G_1,\ldots,G_N)$ in $(A_{a+1},\ldots,A_{a+N})$
is block lower triangular with surjective diagonal blocks.
The equations $G_1=\cdots=G_N=0$ thus have rank $mN$ at the
points under consideration. The implicit function theorem bounds their local dimension
by $\dim\cA_R+lN-mN$. These equations and rank restrictions are
semialgebraic, since derivatives of smooth semialgebraic functions
are semialgebraic by the limit definition. The projection which
forgets the $lN$ parameters contains the initial data of all the
specified arcs, and its dimension is at most $\dim\cA_R-(m-l)N$.
\end{proof}

\subsection{The accumulation step}
To relate smooth arcs to actual visits we need a notion of
tangency on a possibly singular set. For $S\subset\cA_r$ and
$x\in S$ use the paratingent cone
$C_x S$. It consists of limits of secants with \emph{both} ends
allowed to move. In coordinates these are
\begin{equation}\label{eq:cone}
 \lim_{i\to\infty}(x_i'-x_i)/\theta_i,\qquad
 x_i,x_i'\in S,\quad x_i,x_i'\to x,\quad
 0\ne\theta_i\longrightarrow0.
\end{equation}
For a smooth coordinate change, the difference of its two values
is the differential at $x$ applied to $x_i'-x_i$ up to
$o(\abs{x_i'-x_i})$, by integration on a segment. This makes
\eqref{eq:cone} intrinsic. In coordinates straightening a manifold
one sees that at a point where $S$ is locally a smooth embedded
submanifold the cone is its tangent space.
For semialgebraic $S$ the condition is semialgebraic. For example a
vector $w'$ is in \eqref{eq:cone} if for every $\epsilon>0$ some
$y,y'\in S$ within $\epsilon$ of $x$ and $0<|\theta|<\epsilon$
satisfy $\abs{y'-y-\theta w'}<\epsilon\abs\theta$. Set
\begin{equation}\label{eq:next}
 \mathcal P(S)=
 \{Y\in\cA_{r+1}: x=\pi_rY\in S,\
        V^r_v(Y)\in C_xS\ \text{for some }v\in\B^k\}.
\end{equation}
This operation is intrinsic and preserves local semialgebraicity.
It also preserves relative closedness. For closed $S$ the graph of
the cone is closed by a diagonal choice of secants, and the control
ball is compact. Moving both ends will matter for the quantitative
estimates in Appendix~\ref{sec:quantitative}. For exact visits
one end can stay at the accumulation point.

\begin{lemma}\label{lem:visit}
Let the state and the nonzero adjoint satisfy the differential
equations in \eqref{eq:pmp} with a measurable ball-valued control.
If $x_r(t)\in S$ for every $t$ in a set of times $D$, then
$x_{r+1}(t_*)\in\mathcal P(S)$ at every $t_*\in D$ nonisolated in $D$.
\end{lemma}
\begin{proof}
Choose other $t_i\in D$ tending to $t_*$. Along a subsequence the
averages of $u$ on the intervals between $t_*$ and $t_i$ converge
to $v\in\B^k$. By continuity of $x_{r+1}$, boundedness of $u$ and
affinity in \eqref{eq:total}, the quotients
$(x_r(t_i)-x_r(t_*))/(t_i-t_*)$ converge to $V^r_v(x_{r+1}(t_*))$.
This is one of the limits in \eqref{eq:cone}, with one end fixed.
The argument uses no condition on the jet values between the
chosen times.
\end{proof}

The next proposition allows us to iterate Lemma~\ref{lem:visit}
without choosing an equation to differentiate at a singular point
of $S$.

\begin{prop}[Dimension drop]\label{prop:drop}
Suppose $\cB\subset\cA_s$ is locally a finite union of semialgebraic
pieces satisfying Lemma~\ref{lem:arc}, possibly with different
$a,m,l,G,U$ for the pieces. For $r\ge s$ let $S\subset\cA_r$ be
semialgebraic in a coordinate box with $\pi_s S\subset\cB$. Then
\begin{equation}\label{eq:drop}
 \codim_{\cA_{r+1}}\mathcal P(S)\ge \codim_{\cA_r}S+1
\end{equation}
with the usual empty-set convention.
\end{prop}

\begin{proof}
We argue by contradiction. The first step is to obtain a smooth
solution of the tangency equations on an open set. The second is
to integrate that solution through arbitrary extensions of the jet.

\paragraph{Step 1. A smooth choice of control.}
Write $D=\codim S$ and suppose $S\ne\varnothing$.
The cylinder $\pi_r^{-1}S$ has codimension $D$.
Over the points where $S$ fails to be locally a smooth manifold of
its top dimension there is already a drop of at least one. If
\eqref{eq:drop} failed, $\mathcal P(S)$ would contain a nonempty
relatively open subset $V$ of the cylinder over a smooth patch of
$S$. We may shrink $V$ so that $\pi_s V$ lies in a single piece
$B$ of $\cB$. Indeed the inverse images of the pieces form a finite
semialgebraic cover there, and at least one has interior on the patch.

For $Y\in V$ the condition $V^r_v(Y)\in T_{\pi_rY}S$ is a consistent
affine linear system in $v$ with smooth coefficients, using local
defining functions of the smooth patch. On a nonempty open subpatch
its coefficient matrix has constant rank. To see this, take a point
of maximal rank on $V$ and keep an invertible minor there, allowing
also rank zero. Solving the pivot equations with the remaining
components set to zero gives a smooth choice $v=v(Y)$ on the
subpatch, which we again denote $V$. The pivot solution may leave
the ball. This is allowed because the smooth arcs used in
Lemma~\ref{lem:arc} have unrestricted controls. Existence of a ball
solution in \eqref{eq:next} was used only for consistency.

\paragraph{Step 2. Integral curves through higher jets.}
Fix any $R\ge r+1$. Over $V$ in $\cA_R$, use \eqref{eq:total} for
the derivatives through order $R-1$ with $v=v(\pi_{r+1}x_R)$,
and put $\dot A_R=0$ in the chosen coordinates. This is a smooth
vector field on the submanifold $\pi_{r+1}^{-1}V$. Indeed, the only
tangency requirement is at order $r$, precisely the system just
solved. We integrate this vector field locally through an arbitrary
point with coordinates $(q_0,p_0,A_0^0,\ldots,A_R^0)$.

To realize the integral curve by actual fields we take the polynomial
tuple
\[
      f(q)=\sum_{i=0}^R \frac{1}{i!}\,A_i^0[q-q_0,\ldots,q-q_0].
\]
Its $R$th derivative equals $A_R(t)=A_R^0$. If
$\dd^{i+1}f(q(t))=A_{i+1}(t)$ then
$\frac{\dd}{\dd t}\dd^i f(q(t))=A_{i+1}(t)(\dot q(t),\cdot)=\dot A_i(t)$.
The initial values agree, so descending induction gives
$\dd^i f(q(t))=A_i(t)$ for every $i$. The equations for $q,p$
are now exactly the state and adjoint equations for $f$.
Independence persists on a neighborhood of $q_0$.

Thus every point over $V$, with all the higher arrays arbitrary,
starts a smooth arc whose projection to $\cA_s$ lies in $B$. The
set of these initial data contains a manifold of codimension $D$
in $\cA_R$. Choose $N$ with $(m-l)N>D$ for this piece and then
$R\ge\max(r+1,a+N)$. This contradicts Lemma~\ref{lem:arc}.
\end{proof}

The smooth controls in this contradiction are constructed solely to
test dimension. The original measurable control entered only through
its interval averages. The proof uses no persistence of a Goh rank,
choice of pivot, or sign along a sequence of singular times.

%% file: incidence.tex
\section{Proof of the order bound for frames}\label{sec:inc}

We apply Proposition~\ref{prop:drop} to the constraints found in
Section~\ref{sec:return}. The first task is to check the strict
inequality $m>l$ of Lemma~\ref{lem:arc} at every rank. We then
project away the covector and prove open dense avoidance.

In the space $\cA_2$ of lifted second jets let $\cB$ consist of the
points with $h=0$, $a\in H\B^k$ and the following conditions,
according to $d=\dim\ker H$.
\begin{enumerate}[label=(\roman*)]
\item If $d=0$, require $\abs w=1$.
\item If $d=1$, require $(b+\rho c)(b-\rho c)=0$,
including $b=0$ if $\abs w=1$.
\item If $d\ge2$, impose no further condition.
\end{enumerate}
By \eqref{eq:compatible} and Theorem~\ref{thm:return}, together
with the invertible case of Section~\ref{sec:return}, we have
$x_2(t)\in\cB$ for every $t\in\Sigma^{(1)}$.
Positive scaling of $p$ preserves $\cB$. Indeed $w$ is unchanged,
and $a,H,\alpha,b,c$ scale by the same factor when we keep the
orientation of the kernel. The set $\cB$ is relatively closed.
Compatibility
with the ball is closed by compactness, and (i) and (ii) apply at
maximal skew rank, an open condition where the additional equations
are continuous. On the rank charts below these conditions are
semialgebraic. In the
case $d=1$ the two possible local choices of $e$ just interchange the
endpoint tests. The function $\alpha$ changes sign, $b$ changes sign
and $c$ stays fixed.

\subsection{Independence of the initial equations}
The $k$ equations $h=0$ are independent in the values of the fields
because $p\ne0$. With the values and $p$ held fixed, the map from
the first derivatives to
\[
 (a,H)\in\R^k\times\mathfrak{so}(k)
\]
is onto. Indeed, the numbers $p(\dd f_j\,f_i)$ for $0\le i,j\le k$
can be prescribed independently since the $f_i$ are independent.
Taking their skew differences gives the assertion. We can therefore
check first-derivative ranks in the variables $a,H$.

After a permutation of control indices we write
\begin{equation}\label{eq:block}
 \begin{gathered}
 H=\begin{pmatrix} A&B\\-B^\TT&C\end{pmatrix},\qquad
 a=\binom{a_1}{a_2},\qquad N_H=\binom{-A^{-1}B}{I_d},\\
 S_H=C+B^\TT A^{-1}B,\qquad \kappa=N_H^\TT a ,
 \end{gathered}
\end{equation}
where $A$ is an invertible principal block of size $k-d$. Such a
block exists for a skew matrix of rank $k-d$. For example the
coordinate vectors contain a basis modulo its kernel, and the form
on that quotient is nondegenerate. For rank zero take $N_H=I_k$,
$S_H=H$, $\kappa=a$ with the empty-block convention. On the open
chart with $A$ invertible the chosen rank is equivalent to $S_H=0$.
Then the columns of $N_H$ span the kernel, so $\kappa=0$ is
equivalent to $a\in\im H$. Ball compatibility additionally requires
$|w|\le1$. The entries strictly above the diagonal of $S_H$
and the $d$ entries of $\kappa$ give $d(d+1)/2$ independent
first-derivative equations by varying $C$ and $a_2$. On their common
zero set all solutions of $Hv=a$ have the form
\begin{equation}\label{eq:blockcontrol}
 v=\binom{A^{-1}a_1}{0}+N_H z,\qquad z\in\R^d .
\end{equation}
Indeed $H N_H=\binom{0}{S_H}$ in block-column notation and
$\kappa=a_2+B^\TT A^{-1}a_1$. If $d=1$, $S_H$ vanishes
identically and $e$ can be taken to be the single column of $N_H$
divided by its length. This describes $e$ and all the first and
second derivatives used in Section~\ref{sec:return} by smooth
semialgebraic expressions on open charts. We now determine how
many of these equations can be used at each successive order.

\begin{lemma}\label{lem:initial}
The set $\cB$ satisfies the hypotheses of
Proposition~\ref{prop:drop} and
\begin{equation}\label{eq:codim1}
 \codim_{\cA_2}\cB\ \ge\ k+\delta_k,\qquad
 \delta_k=\begin{cases}2& k\ \text{odd},\\1& k\ \text{even}.\end{cases}
\end{equation}
\end{lemma}
\begin{proof}
On every auxiliary smooth arc in $\cB$, differentiating $h=0$
gives $Hv=a$ at every time. The table lists the equations $G=0$
to be differentiated in Lemma~\ref{lem:arc}, their jet order,
the number $m$ of independent equations at that order and the
number $l$ of remaining free scalar functions. The auxiliary
control $v$ may take values in all of $\R^k$.

\begin{center}
\begin{tabular}{@{}llccc@{}}
\toprule
Stratum & $G$ & Order & $m$ & $l$\\
\midrule
$d\ge2$ & $((S_H)_{ij})_{i<j},\ \kappa$ & 1 & $d(d+1)/2$ & $d$\\
$d=0$ & $|w|^2-1$ & 1 & 1 & 0\\
$d=1,\ |w|=1$ & $\alpha,\ |w|^2-1$ & 1 & 2 & 1\\
$d=1,\ |w|<1,\ c\ne0$ & $b+\sigma\rho c$ & 2 & 1 & 0\\
$d=1,\ |w|<1,\ c=0$ & $b,c$ & 2 & 2 & 1\\
\bottomrule
\end{tabular}
\end{center}
In the fourth row we use separate pieces for the signs
$\sigma=\pm1$. We justify the five rows in order.

\paragraph{Kernel of dimension at least two.}
The equations in \eqref{eq:block} have top order
one and $m=d(d+1)/2>d=l$. Formula \eqref{eq:blockcontrol} provides
the required $U$ with smooth $z$ given by the last $d$ components of
$v$. These equations contribute at least three beyond $h=0$.

\paragraph{Invertible matrix.}
Here $v=w$ so $l=0$. Use $G=\abs{H^{-1}a}^2-1$. Its differential in
$a$ is nonzero at its zeros, by varying $a$ in the direction $Hw$.
This gives one first-order equation.

\paragraph{One-dimensional kernel, $\abs w=1$.}
Use $G=(\alpha,\abs w^2-1)$ and $v=w+ze$, where $z=e\cdot v$.
At fixed $H$ the variations of $a$ in the directions $e$ and $Hw$
show rank two for $G$. Thus $m=2>1=l$ and there are two first-order
equations beyond $h=0$ without needing to count $b=0$.
This piece is empty when $k=1$.

\paragraph{One-dimensional kernel, $\abs w<1$, $c\ne0$.}
Here $\alpha=0$ gives one independent first-order equation since
$\partial_a\alpha=e^\TT$. We work on the piece with
$G=b+\sigma\rho c=L_{w+\sigma\rho e}\alpha=0$ for a fixed
$\sigma\in\{-1,1\}$. On a smooth arc in this piece, $v=w+ze$
and $0=\dot\alpha=b+cz$. Subtracting $G=0$ yields
$c(z-\sigma\rho)=0$, hence $z=\sigma\rho$. Thus $v=w+\sigma\rho e$
is a first-jet feedback with $l=0$, even though $b,c$ individually
use second jets. With $W=F_{w+\sigma\rho e}$,
\[
 \partial_{A_2}G[T]=\partial_{A_1}\alpha[T(W,\cdot)]
\]
is nonzero as a linear functional, by $W\ne0$ and the contraction
argument in \eqref{eq:symbol}. Hence this single second-order
equation is independent of the first-order equation.

\paragraph{One-dimensional kernel, $\abs w<1$, $c=0$.}
Now $b=0$ as well. Use $G=(b,c)$ with $v=w+ze$, $l=1$. A linear
combination with coefficients $\xi,\zeta$ of the two differentials
in $A_2$ is
\[
 T\longmapsto
 \partial_{A_1}\alpha
 \left[T\left(\xi F_w+\zeta\sum_{i=1}^k e_i f_i,\cdot\right)\right].
\]
For $(\xi,\zeta)\ne(0,0)$ the vector in the first slot is nonzero
by independence of the frame. The functional is therefore nonzero.
This proves rank $m=2>l$ at order two, in addition to $\alpha=0$
at order one.

All pieces have $m>l$ and the required feedback descriptions. Only
even $k$ permits $d=0$. The independent equations established on
each of the finitely many pieces prove \eqref{eq:codim1}.
\end{proof}

\subsection{Iteration and avoidance in the jet bundle}
We can now increase the codimension once for each derivative of
the closed time set. Starting with $S_1=\cB$, set
$S_{j+1}=\mathcal P(S_j)$ for $j\ge1$.
These are subsets of $\cA_{j+1}$ at index $j$. By
Lemmas~\ref{lem:visit}, \ref{lem:initial} and
Proposition~\ref{prop:drop} we have at every index
\begin{equation}\label{eq:induct}
 t\in\Sigma^{(j)}\quad\Longrightarrow\quad x_{j+1}(t)\in S_j,
 \qquad \codim S_j\ge k+\delta_k+j-1 .
\end{equation}
The operation $\mathcal P$ keeps the truncation in its input set,
so each set still lies over $\cB$. The formulas are natural under
coordinate changes by \eqref{eq:total} and \eqref{eq:cone}. In a
chart the sets have the same fiber description at every base point.
In particular the codimension estimate is also a fiber estimate.
Positive scaling of $p$ preserves each $S_j$, since the lifted
velocities transform by the differential of that scaling.

Set $J_*=2n-k-\delta_k+1$ and $R=J_*+1$. By \eqref{eq:induct},
$\codim S_{J_*}\ge2n$. Let $Z\subset\cJ_R$ be its projection
obtained by forgetting $p$. In each chart we can restrict to the
Euclidean unit sphere in the covector coordinates, since the
radial factor is free. Hence
\[
 \dim Z\le\dim S_{J_*}-1
      \le\dim\cJ_R+n-2n-1=\dim\cJ_R-(n+1).
\]
The sets $S_j$ are relatively closed by \eqref{eq:next}, starting
with $\cB$. After unit normalization the projected factor is a
compact sphere. Thus $Z$ is relatively closed and locally
semialgebraic, even though its individual rank pieces need not
be closed.

We give the local perturbation argument for avoidance, in a form
that will also apply when there is no rank restriction on the fields
(compare \cite[Lemma~16]{BCS}). The set of tuples in $\cF_k(M)$ whose
$R$-jet sections miss $Z$ is relatively open in the strong Whitney
topology since the avoidance condition is open in the jet bundle.
It is dense, as the following local perturbation argument shows.

Fix a compact subset of a coordinate box. We add to all components of
the fields arbitrary polynomials of degree at most $R$ in those
coordinates, multiplied by a smooth cutoff supported in the box
and equal to one on a neighborhood of the compact set. On that
neighborhood, evaluation of the perturbed $R$-jet as a function of the
point and polynomial parameters is a submersion. The parameters
already span every vertical jet at each point. For small parameters
we stay among frames. The preimage of each smooth stratum of $Z$
has dimension at most the parameter dimension minus one because
the point contributes $n$ dimensions and the codimension is at
least $n+1$. Its projection to parameters is null, by the elementary
measure bound for smooth maps from lower-dimensional manifolds.
Thus arbitrarily small perturbations give avoidance on the compact
set.

We choose a countable cover by such compact sets with locally finite,
relatively compact supporting boxes. We perturb successively to achieve
avoidance on each new compact set, keeping it on the previous finitely
many by openness there. The perturbations can remain in any prescribed
Whitney neighborhood of the original tuple. Indeed, in a basic
neighborhood with locally finite compact controls on derivatives,
each compact support meets only finitely many such controls. At step
$i\ge1$ use less than $2^{-i-1}$ of each of the corresponding positive
tolerances, shrinking the neighborhood initially to stay among
frames. The sum is locally finite. Near each compact set the section
eventually stops changing, so all avoidance conditions hold in the
limit.

For every tuple in this open dense set we have
$j^R_q f\notin Z$ for all $q\in M$. By \eqref{eq:induct},
$\Sigma^{(J_*)}=\varnothing$ for every extremal at once. As
$J_*-1=2n-k-\delta_k$, this proves
Theorem~\ref{thm:main}.\hfill$\square$

%% file: dependence.tex
\section{Extension to tuples that can lose rank}\label{sec:dependent}

Independence entered the frame proof in two ways. It gave
surjectivity of the bracket map in Section~\ref{sec:inc} and
ensured $F_v(q)\ne0$ in \eqref{eq:symbol}. To answer the first
question of \cite[\S1.3]{BCS}, we must replace both arguments.
We allow arbitrary tuples in this section, including $k\ge n$.

\begin{theorem}\label{thm:dependent}
For every $n\ge1$, $k\ge1$ and smooth $n$-manifold $M$ there is
an open dense set in the full space of smooth $(k+1)$-tuples of
vector fields with its product strong Whitney $C^\infty$ topology
such that for each tuple in that set and every extremal triple
\eqref{eq:model}--\eqref{eq:pmp}, the set $\Sigma_u$ of times
where the given control has no smooth local representative satisfies
\[
 \Sigma_u^{(K+1)}=\varnothing,\qquad
 K=\max\{0,2n-k-\delta_k\},\qquad
 \delta_k=\begin{cases}2& k\ \text{odd},\\1& k\ \text{even}.\end{cases}
\]
For $k\ge2n$ in fact $h^{-1}(0)=\varnothing$ and $\Sigma_u=\varnothing$.
The same conclusions hold for $\Sigma_q$.
\end{theorem}

For possibly nonunique controls the definition of $O_q$ is still
unambiguous. We cover the union of the open smoothness sets by a
countable collection of intervals with smooth local controls.
A subordinate locally finite partition of unity gives a smooth
control on that union. It takes values in the ball by convexity
and produces the same velocity off the union of the countably
many exceptional null sets, by affinity. We use any associated
control on the complement. Thus $\Sigma_q\subset\Sigma_u$ for
each associated $u$. It suffices to prove the theorem for
$\Sigma_u$ of an extremal triple, to which
Section~\ref{sec:return} applies directly.

We now take $\cJ_i,\cA_i$ to include all jets, retaining $p\ne0$.
Let $\cB_*$ be the relatively closed set in this larger $\cA_2$
defined by the conditions of $\cB$, including $b=0$ for $d=1$,
$\abs w=1$. The following two estimates suffice.
\begin{enumerate}[label=(\alph*)]
\item $\codim\cB_*\ge\min\{2n,k+\delta_k\}$.
\item For $k\le2n-2$, if $S\subset\cA_i$ is locally semialgebraic,
$i\ge2$, $\pi_2 S\subset\cB_*$ and $\codim S<2n$, the dimension
drop \eqref{eq:drop} holds.
\end{enumerate}
For $k\ge2n$ the $k$ equations $h=0$ alone
have codimension $k$ since $p\ne0$ and the field values are free.
Projection and avoidance as in Section~\ref{sec:inc} give the last
assertion of the theorem. Henceforth $k\le2n-1$. We first
determine the available bracket variations. These give the
initial codimension and will handle arcs with moving state in
the proof of (b). Arcs with constant state require a separate
count. This distinction matters because dependence alone need
not preclude motion. For example, \cite[pp.~1--2]{IY} describe
an open family of driftless triples in dimension three admitting
moving singular trajectories in the dependence locus.

\subsection{Value relations and bracket relations}
To keep track of relations among the values at $q$, let
$E=\R^{k+1}$, $E_c=\{0\}\times\R^k$ and define the evaluation maps
\[
 \mathsf F:E\to T_qM,\quad \mathsf F x=\sum_{a=0}^k x_a f_a(q),
 \qquad C:\R^k\to T_q M,\quad Cz=\mathsf F(0,z).
\]
In this section $r=\rank\mathsf F$, $s=k+1-r$, $D=\ker\mathsf F$,
and $c_0=n-r$. Write $\wh v=(1,v)$ for the vector obtained by
including the drift. Let
\[
 \Gamma=\begin{pmatrix}0&a^\TT\\-a&H\end{pmatrix},\qquad
  K_0=\ker\Gamma,\qquad
 t=\dim(D\cap K_0),\qquad j=\dim\mathsf F K_0 .
\]
On $\cB_*$ we have $Hw=a$. Skew symmetry gives
\begin{equation}\label{eq:aug}
 K_0=\R\wh w\oplus(\{0\}\times\ker H),\qquad
 j+t=d+1,\qquad
 \Gamma\wh v=0\ \Longleftrightarrow\ Hv=a.
\end{equation}
Indeed $\Gamma\wh v=(a^\TT v,Hv-a)$ and $a^\TT v=0$ if
$a=Hv$. On every smooth arc in $\cB_*$, $\wh v\in K_0$ since
$h=0$ along the arc. In particular $F_v=\mathsf F\wh v\ne0$
requires $j\ge1$.

Keeping $\mathsf F,p$ fixed, the first-derivative map to $\Gamma$
is onto the space of alternating forms on $E$ vanishing on $D\times D$.
Indeed the bilinear form
\[
 (x,y)\longmapsto p\Big(\sum_a y_a\,\dd f_a\,\mathsf F x\Big)
\]
can be prescribed arbitrarily subject to vanishing when $x\in D$.
Its antisymmetrization is $\Gamma$. In a splitting $E=E'\oplus D$
the available forms therefore have arbitrary blocks
\begin{equation}\label{eq:reld}
 \Gamma=\begin{pmatrix}A&B\\-B^\TT&0\end{pmatrix},
 \qquad A\in\mathfrak{so}(r),\quad B\in\R^{r\times s}.
\end{equation}
These coordinates can be chosen smoothly by minors on a fixed-rank
piece, with smooth semialgebraic extensions of the formulas to
open minor charts. For example, choose $r$ independent columns,
express the others in them using $r$ fixed rows with invertible minor,
and subtract these linear combinations in the domain to obtain a
basis of $D$. This still gives a change of basis off the rank piece.

\subsection{Smooth arcs with moving state}\label{sec:moving}
We establish arbitrarily large codimension in high jets for the
initial data of smooth arcs in a fixed piece of $\cB_*$ with $W\ne0$.
The pieces refine the finitely many ranks, minors and alternatives
used here. Lemma~\ref{lem:arc} applies without frame independence
whenever the initial velocity of the arcs under consideration is
nonzero. In its proof one restricts the augmented parameter space
to the open condition $F_{U}(q)\ne0$ before using \eqref{eq:symbol}.

Write $l_B=\rank B=s-t$ in \eqref{eq:reld} and $L=\ker B^\TT$ of
dimension $r-l_B$. The projection of $K_0$ to $E'$ equals the
kernel of the restriction of $A$ as an alternating form to $L$.
Indeed $x\in L$ can be completed to a kernel vector $(x,y)$ just
when $Ax\in\im B=L^\perp$ in these coordinates. Thus the restricted
form has nullity $j$. The ranks in \eqref{eq:reld} impose
\begin{equation}\label{eq:countmoving}
 m_1=t(r-l_B)+j(j-1)/2
\end{equation}
independent first-jet equations. To see this, the rank-$l_B$ matrix
condition on $B$ has $(s-l_B)(r-l_B)$ independent Schur complement
entries. With $B$ fixed, the restriction of $A$ to $L$ is arbitrary.
The skew Schur complement at its specified rank gives $j(j-1)/2$
independent entries, as in \eqref{eq:block}. A basis of $L$ is
again available on minor charts. All these equations have maximal
rank with respect to first derivatives alone.

There are $d$ free controls by \eqref{eq:blockcontrol}. From
\eqref{eq:aug} one obtains
\begin{equation}\label{eq:excess}
 m_1-d=t(r-l_B-1)+(j-1)(j-2)/2 .
\end{equation}
For a moving state, $r-l_B\ge j\ge1$. If the right side is positive,
Lemma~\ref{lem:arc} supplies the assertion. There are three ways
for it to vanish.

\paragraph{The cases $t=0$, $j=1$ or $2$.}
Here $\mathsf F$ is injective on $K_0$, and $d$ is $0$ or $1$.
For both cases the map
\begin{equation}\label{eq:variation}
 \delta\Gamma\ \longmapsto\ \delta a-\delta H\,w
\end{equation}
on the available forms is onto. Indeed its pairing with $z$ is
$\delta\Gamma(\wh w,(0,z))$. Since $\wh w\notin D$, take a covector
$\theta$ on $E$ vanishing on $D$ with $\theta(\wh w)=1$. Use
$\delta\Gamma=\theta\wedge\eta$ with $\eta(\wh w)=0$ and arbitrary
$\eta$ on $E_c$. For $d=1$, differentiation of
$a=Hw+\alpha e$ at $\alpha=0$ gives
\[
 \delta\alpha=e^\TT(\delta a-\delta H\,w),\qquad
 \tfrac12\delta\abs w^2=w^\TT\Hp(\delta a-\delta H\,w).
\]
The second formula holds also for $d=0$. Hence the norm test has
a nonzero first-order differential at $\abs w=1$ and is independent
of $\alpha$ if present. The second-order tests of
Lemma~\ref{lem:initial} for $d=1$ need only $\partial_{A_1}\alpha\ne0$
and independence of $F_w$ and $Ce$, both available here by
\eqref{eq:variation} and injectivity on $K_0$. The same lists $G,U$
in that lemma now prove the assertion.

\paragraph{The case $j=1$, $t>0$, $r-l_B=1$.}
Here $1\le r=s-t+1\le s$. If $r<n$, the rank-$r$ locus of
$\mathsf F$ has $s(n-r)\ge s$ independent equations in the values
alone on the usual minor charts. If $r=n$, then $\rank C=n-1$,
since $p\ne0$ annihilates $C$ and adding $f_0$ raises the rank by
at most one. In this case the rank-$(n-1)$ locus for $C$ alone
has $k-n+1=s$ independent value equations. In either case we use
$s$ independent equations. A moving arc has velocity
$\dot q=\sum_{i=1}^r \beta_i(t) f_{a_i}(q)$, with smooth
coefficients obtained by the chosen minor. After reordering we
may take $\beta_1\ne0$ locally. Reparametrization by
$\tau=\int_0^t\beta_1(\xi)\,\dd\xi$ gives
\[
  \frac{\dd q}{\dd\tau}= f_{a_1}(q)
        +\sum_{i=2}^r(\beta_i/\beta_1) f_{a_i}(q).
\]
Only the base path is needed, so a reversal of orientation causes
no difficulty. We allow $r-1$ arbitrary smooth coefficients.
The derivatives through order $N$ of the
value equations now give $Ns$ independent constraints using
the field arrays through order $N$ and $N(r-1)$ auxiliary parameters.
Indeed \eqref{eq:symbol} holds here at order zero because the
equations depend only on values and the reparametrized velocity
uses only values and the free coefficients. In the first derivative
only $\dot A_0$ contains $A_1$, and induction is as before.
Since $s\ge r>r-1$, the codimension grows without bound,
even after forgetting the coefficients and allowing arbitrary $p$.

\subsection{The initial codimension in all ranks}\label{sec:codimall}
We can now estimate $\codim\cB_*$ using only the original second
jets. At fixed $p\ne0$, the $k$ conditions $h=0$ mean that the
control columns belong to $\ker p$. We need at least
$\min(2n-k,\delta_k)$ further independent conditions.

\paragraph{When $k<n$.}
For $s=0$, Lemma~\ref{lem:initial} applies. For $s=1$, dependence
costs at least one more value condition, since full rank is possible
and dense subject to $h=0$. For odd $k$, compatibility in
\eqref{eq:aug} requires $\Gamma$ to be singular in even size, an
additional codimension of at least one in first derivatives because
all alternating forms are available for $s=1$. For $s\ge2$, either
$\rank C\le k-2$, or $\rank C=k-1$ and $f_0\in\im C$. In the first
case the matrix of $C$ into $\ker p$ loses at least two ranks and
the additional codimension is at least two. In the second case
$f_0\in\im C$ alone costs $n-k+1\ge2$ conditions for fixed $C$.

\paragraph{When $n\le k\le 2n-1$.}
If $\rank C\le n-2$, the rank loss in the $(n-1)$-plane costs at
least $k-n+2\ge2$. Suppose then $\rank C=n-1$. If $f_0\in\im C$,
there is one further condition. When two are needed, $k$ is odd
and $k\le2n-3$, so $r=n-1$ and $s=k-n+2\le r$. A nonsingular
$\Gamma$ is possible in \eqref{eq:reld}. Take $B$ of full column
rank and $A$ nondegenerate on $\ker B^\TT$, of even dimension
$r-s$. Thus singularity of $\Gamma$ costs at least one more
condition in first derivatives, by the nonzero determinant polynomial.

Finally, if $f_0\notin\im C$ then $r=n$, $s=k+1-n\le r$,
and $j\ge1$ because $\wh w\notin D$. For $k=2n-1$ the same
determinant argument supplies the one additional condition needed.
Otherwise $s\le r-1$. When $t>0$ we have $r-l_B=r-s+t\ge2$,
so \eqref{eq:countmoving} gives at least two conditions. When
$t=0$ and $j\ge3$ that formula gives at least three. For $t=0$
and $j=1,2$, the independence argument using \eqref{eq:variation}
gives one additional condition for $d=0$ and at least two for
$d=1$, precisely as in Lemma~\ref{lem:initial}. This proves (a).

\subsection{Smooth arcs with constant state}\label{sec:stationary}
For the proof of (b) suppose $k\le2n-2$. We show that the lifted
jets at the start of a smooth arc in
$\cB_*$ with constant state already lie in a semialgebraic set of
codimension at least $2n$ in $\cA_2$. The point here is that time
differentiation of field values no longer detects higher jets.

At a fixed state such an arc has, writing $v$ for its control at a time,
\begin{equation}\label{eq:stationary}
 f_0=-Cv,\quad \rank C=r,\quad R_0=\im C,\quad p|_{R_0}=0,\quad
 A_v=\dd f_0+\sum_{i=1}^k v_i\dd f_i,\quad (p A_v)|_{R_0}=0.
\end{equation}
The last equation follows by differentiating the annihilation of
$R_0$ at constant $q$, using $\dot p=-A_v^\TT p$. Necessarily $s\ge1$.
If $r=0$ the vanishing of all columns already costs $n(k+1)\ge2n$.

For $r>0$, adjoin the $k$ parameters $v$. The rank condition on $C$
costs $(s-1)c_0$ in the values. The first equation in
\eqref{eq:stationary} costs $n$ in $f_0$, the annihilation condition
costs $r$ in $p$, and the last condition costs $r$ in the free
matrix $A_v$, since $\dd f_0$ is free. After projecting away $v$ the
codimension is at least
\begin{equation}\label{eq:statbasic}
 (s-1)c_0+n+2r-k=2n-1+(s-2)(c_0-1).
\end{equation}
Here $c_0\ge1$ because $p\ne0$ annihilates $R_0$. This suffices
for $s\ge3$ and $c_0\ge2$. For $s=2$ or $c_0=1$ with $s\ge2$
it gives $2n-1$, to be increased by one below.

For $s=1$ the control on the constant-state arc is unique and
constant since $C$ is injective. The curve $p(t)$ evolves by a
constant matrix. The span $L_0$ of the iterates of $A_v^\TT$
on the initial covector is contained in the annihilator $R_0^\circ$
by repeated differentiation of $p(t)|_{R_0}=0$. Write
$a_0=\dim L_0$, so $1\le a_0\le c_0$. In place of the last $r$
conditions in \eqref{eq:stationary} impose invariance of $L_0$
under $A_v^\TT$. This costs $a_0(n-a_0)$ independent entries for
fixed $L_0$. The space of $a_0$-planes in $R_0^\circ$ through the
line of $p$ has dimension $(a_0-1)(c_0-a_0)$ by the Grassmannian
chart formula. Hence the codimension is at least
\begin{align}
 n+r-k+a_0(n-a_0)-(a_0-1)(c_0-a_0)
 &=2n-1+(a_0-1)(r-1) \notag\\
 &\ge 2n-1,\qquad s=1. \label{eq:statsingle}
\end{align}

\paragraph{One further condition.}
In every case still requiring an extra condition,
$\dim\ker C=s-1\le r$. This follows from $s\le2$ and $r>0$,
or from $c_0=1$ and $k\le2n-2=2r$. Independently of $A_v$, the
matrix $H$ can vary over all alternating forms on $\R^k$ vanishing
on $\ker C\times\ker C$, by the argument for \eqref{eq:reld}
applied to the control columns, adjusting $\dd f_0$ to preserve $A_v$.
Among these forms there exist matrices of maximal skew rank with
$\ker H\cap\ker C=\{0\}$. Indeed, in a splitting by $\ker C$
choose the off-diagonal block of size $r\times(s-1)$ of full
column rank, and a skew block of maximal possible rank on the
kernel of its transpose. Consequently either failure, $d\ge2$
or $\ker H\cap\ker C\ne\{0\}$, costs at least one additional
condition by minors.

If $d=0$, $v=w$ and $\abs v=1$. Requiring unit length costs one
parameter in the adjoining of $v$ above. Those counts were uniform
with $v$ fixed. It remains to treat $d=1$ with $Ce\ne0$.
Let $v_* = w+\sigma\rho e$ be an endpoint with
$L_{v_*}\alpha=0$ as required in $\cB_*$, allowing $\rho=0$.
If $F_{v_*}=0$, then $C(v_*-v)=0$ and $H(v_*-v)=0$.
As $Ce\ne0$, $v=v_*$ and we again have the unit-length constraint.
If $F_{v_*}\ne0$, the endpoint equation is a new independent
second-jet constraint. In fact $\partial_{A_1}\alpha\ne0$ in the
unrestricted first-derivative space by varying $\dd f_0$ on $Ce$.
Its contraction with $F_{v_*}$ is a nonzero differential on the
entire second array, which was unused in \eqref{eq:statbasic} and
\eqref{eq:statsingle}. When $\rho=0$ one uses $L_w\alpha=b$,
so no derivative of a square root at zero is needed.
All counts are on finite rank and Grassmannian charts with
semialgebraic projections. This proves the claimed codimension
for constant-state arcs.

\subsection{Conclusion for arbitrary tuples}
We now combine the two arc counts to prove (b).
If (b) failed, the open patch and pivot argument of
Proposition~\ref{prop:drop} would construct a smooth choice of control
on a nonempty relatively open part of the cylinder of codimension
$\codim S<2n$. We restrict to a single piece, fixing the ranks and
minor charts used above. If the selected velocity is nonzero anywhere,
it is nonzero on a nonempty open subpatch. The integral curves
constructed there contradict Section~\ref{sec:moving} for sufficiently
large $R$. Otherwise the selected state velocity vanishes throughout
that patch. The constructed integral curves have constant state
while they stay in the patch, so their initial data contradict
Section~\ref{sec:stationary}. Thus (b) holds.

For $k=2n-1$ the initial estimate (a) already gives codimension
$2n$ at the first derived set. For $k\le2n-2$ we start with
$\cB_*$ and apply \eqref{eq:next} as in
\eqref{eq:induct}. Once codimension reaches $2n$ it cannot decrease,
since each step lies over the previous set. Before that threshold it
increases by at least one by (b). The initial count (a), projection by
positive covector scaling, relative closure and the same avoidance
argument prove Theorem~\ref{thm:dependent}.\hfill$\square$

%% file: structure.tex
\section{From singular times to all switching zeros on a minimizer}\label{sec:structure}

Theorem~\ref{thm:main} leaves open the possibility of intervals
where $h=0$ and the control is smooth. We first isolate the two
possible smooth interior feedbacks from \eqref{eq:three}. A
shortening argument then excludes both on minimizers for $k\ge2$.
Throughout this section we use the same open dense sets as in
Theorems~\ref{thm:main} and~\ref{thm:dependent}, with their respective
bounds $K$.

\subsection{Smooth feedbacks and a spanning property}

Recall from Section~\ref{sec:regularpieces} the set $\cE_\lambda$
of times outside the three open regimes and the simultaneous
zero set $\cG_\lambda=\{t:h(t)=0,\ H(t)=0\}$. For the latter set
we need no maximizing condition.

\begin{theorem}\label{thm:exception}
For every extremal, $\cE_\lambda^{(K+1)}=\varnothing$. Thus outside
one closed countable set of this bounded order the lift is smooth,
and each connected component of its complement has one of the
three feedbacks in \eqref{eq:three}. For $k\ge2$, every state and
adjoint path as in Section~\ref{sec:regularpieces}, with arbitrary
admissible control, satisfies $\cG_\lambda^{(K+1)}=\varnothing$.
If $k\ge2n$ both sets are empty.
\end{theorem}

\begin{proof}
For $D=\cE_\lambda$ or $\cG_\lambda$, the second jets at
$D^{(1)}$ lie in $\cB$ or $\cB_*$ by Lemma~\ref{lem:larger}.
In the second case $d=k\ge2$. Lemma~\ref{lem:visit}
uses only the state and adjoint equations with bounded controls.
Consequently the induction \eqref{eq:induct} with $D$ in place of
$\Sigma$ and the same avoidance apply. The alternative $k\ge2n$
follows from absence of zeros. The three open sets are disjoint, so
a connected component lies in just one of them.
\end{proof}

One interpretation concerns the rank of the controlled directions
and their brackets transported by an \emph{arbitrary} admissible
trajectory. Write $\Phi(t,0)$ for the linearized state flow, the
solution operator of $\dot\xi=(\dd F_{u(t)})\xi$ from time zero to
time $t$. For $k\ge2$, take any set $I$ of times of positive measure,
or indeed any uncountable set. Then the vectors
\begin{equation}\label{eq:span}
 \Phi(t,0)^{-1}f_i(q(t)),\qquad
 \Phi(t,0)^{-1}[f_i,f_j](q(t)),
 \quad 1\le i,j\le k,\quad t\in I,
\end{equation}
span $T_{q(0)}M$. Otherwise, for a nonzero annihilator $p_0$ of
their span, the adjoint $p(t)=\Phi(t,0)^{-\TT}p_0$ would satisfy
$h(t)=0$ and $H(t)=0$ for all $t\in I$. This would contradict the
countability of $\cG_\lambda$ in Theorem~\ref{thm:exception}.
For comparison,
\cite[Corollary 2.7]{CJT} concerns exclusion of nontrivial Goh
singular trajectories for $2\le k<n$.

\subsection{Shortening an interval with interior control}

We will use the spanning property on an interval where the
control is strictly inside the ball. It gives the following
first conclusion about all zeros, without selecting a preferred
extremal lift.

\begin{theorem}\label{thm:min}
Let $k\ge2$. On every time minimizer and for \emph{every} extremal lift
of it, the entire switching zero set $D_h=h^{-1}(0)$ satisfies
\[
 D_h=\cE_\lambda,\qquad D_h^{(K+1)}=\varnothing .
\]
It is empty for $k\ge2n$. The control associated with the minimizing
trajectory is unique up to null sets, has norm one almost everywhere
and has the smooth representative $h/\abs h$ off $D_h$.
\end{theorem}

The distinction between existence and universality of a multiplier
is important here. Under the hypotheses of \cite[Theorem~2.14]{AB},
on an interior optimal arc there exists an extremal lift
annihilating the controlled brackets. This does not assert
$H=0$ for an arbitrarily prescribed lift.

For example, on $\R^4$ with coordinates $(s,x,y,z)$ take the frame
$f_0=\partial_s$, $f_1=\partial_x$, $f_2=\partial_y+x\partial_z$.
The zero control gives $q(t)=(t,0,0,0)$, which minimizes time
since $\dot s=1$ for every control. Both $\dd s$ and
$\dd s+\dd z$ solve the adjoint equation along this arc, since
$\dd F_0=0$. Both have $h=0$ and maximized Hamiltonian one.
Yet $[f_1,f_2]=\partial_z$, so the two values of $H_{12}$
are zero and one, respectively. Here $\dd s$ annihilates
every vector in \eqref{eq:span}, so this frame fails the
generic spanning property.

If even one lift followed an interior feedback on an interval,
the spanning property \eqref{eq:span} on a subinterval of
positive length would allow us to shorten the trajectory itself.
We establish uniqueness of the maximizing ray separately under
the generic hypotheses of Lemma~\ref{lem:unique}.

\begin{lemma}\label{lem:goh}
Suppose an admissible trajectory has smooth control of norm strictly
less than one on an open time interval. On a compact subinterval
$[a,b]$ of positive length in it, suppose the vectors
\eqref{eq:span}, based at $a$ and evaluated at times in $(a,b)$,
span the tangent space at $q(a)$. Then the trajectory can be shortened
between $q(a)$ and $q(b)$.
\end{lemma}

\begin{proof}
We first construct variations with prescribed first-order
displacements in moving coordinates. We then show that their
endpoints contain a neighborhood of the reference endpoint even
after a small reduction in the final time.

\paragraph{Step 1. Variations in moving coordinates.}
Let $\phi_t$ be the local flow from $a$ to $t$ of the given
time-dependent field $F_{u(t)}$. We use a coordinate neighborhood of
$x_0=q(a)$ small enough that the maps $\phi_t$ are defined there for
$a\le t\le b$. In moving coordinates $q_{\rm new}(t)=\phi_t(x(t))$
the perturbation $u+\eta$ gives
\[
 \dot x(t)=\sum_i \eta_i(t)g_i(t,x(t)),\qquad
 g_i(t,\cdot)=\phi_t^*f_i,\qquad x(a)=x_0 .
\]
These fields are smooth. Their values and spatial brackets at $x_0$
are the transported vectors of \eqref{eq:span} since pullback by a
diffeomorphism preserves the bracket. We choose a basis of $n$ such
vectors at times in $(a,b)$. Since linear independence is open,
we can perturb the times slightly to make them distinct while
keeping a basis. We reserve disjoint time windows around them
with closures in $(a,b)$, ordered chronologically.
Fix $\epsilon>0$ so small that every perturbation with
$\abs\eta\le\epsilon$ on $[a,b]$ is admissible.

In a window with selected time $t_0$ we use a small signed scalar
parameter $z$. For a value $g_i(t_0,x_0)$ take a pulse of length
$\abs z$ starting at $t_0$ with amplitude
$\epsilon\operatorname{sign}(z)$ in direction $i$. Its map at $x$ is
$x+\epsilon z g_i(t_0,x)+O(z^2)$. For a bracket
$[g_i,g_j](t_0,x_0)$ take eight consecutive pulses starting at
$t_0$, each of length $l=\sqrt{\abs z}$ and magnitude $\epsilon$.
For $z>0$ the signed directions, in order, are
\[
 +i,\ +j,\ -i,\ -j,\quad -i,\ -j,\ +i,\ +j .
\]
For $z<0$ interchange $i,j$. For $z=0$ do nothing. Outside the
pulses $\eta=0$. The map of this window is
\begin{equation}\label{eq:commute}
 x+2\epsilon^2 z[g_i,g_j](t_0,x)+O(\abs z^{3/2}).
\end{equation}
To see this, write $B(t,x)=\sum_i\eta_i(t)g_i(t,x)$ on the window.
Two iterations of the integral equation give the displacement
\[
 \int B(t,x)\,\dd t+
 \iint_{s<t}\dd_x B(t,x) B(s,x)\,\dd s\,\dd t+O(l^3).
\]
The error bound is uniform near $x_0$, by bounded spatial
derivatives up to order two and a displacement of size $O(l)$.
The zeroth and first time moments of each coefficient $\eta_i$
about $t_0$ vanish. The second block negates the first and both
have zero integral. Hence the first integral is $O(l^3)$ by Taylor
expansion in time. In the double integral we may freeze the fields
at $t_0$ at a cost $O(l^3)$. The cross term between blocks vanishes.
Within the first block with $z>0$, the diagonal half-squares and
the ordered cross terms sum to
$\epsilon^2 l^2(\dd g_j\,g_i-\dd g_i\,g_j)$. Negating both
directions gives the same term in the second block. This proves
\eqref{eq:commute}.

\paragraph{Step 2. A neighborhood of endpoints.}
The composite endpoint in moving coordinates after all windows
is a continuous function of the vector $z$ of the $n$ parameters,
by continuous dependence in the integral equation, including at
zero pulse lengths. From the expansions it is
$x_0+Pz+e(z)$, where $P$ is invertible and
$e(z)=O(\abs z^{3/2})$ uniformly. Indeed the first-order columns
are the chosen basis scaled by $\epsilon$ or $2\epsilon^2$, and
changing a window's initial point by $O(\abs z)$ in those
coefficients only affects terms of order two. The image contains
a neighborhood of $x_0$. For a sufficiently small parameter ball,
$z\mapsto P^{-1}(x_*-x_0-e(z))$ maps this closed ball into itself
when $x_*$ is close to $x_0$. A fixed point exists by Brouwer's
theorem, and the endpoint at that parameter is $x_*$.

After the last window the moving coordinate is constant. For
$b'<b$ sufficiently near $b$, the point
$x_*=\phi_{b'}^{-1}(q(b))$ is defined and close to $x_0$. The same
windows therefore reach $q(b)$ at $b'$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:min}]
Every subarc of a time minimizer is minimizing, by concatenation and
autonomy. Fix any extremal lift of the minimizer. Neither (ii)
nor (iii) in Section~\ref{sec:regularpieces} can hold on a nonempty
relatively open interval, since
\eqref{eq:span} and Lemma~\ref{lem:goh} would shorten a compact
subarc. Thus $D_h=\cE_\lambda$. Apply
Theorem~\ref{thm:exception}. Off this closed countable set the
maximizer is unique and has norm one. Any other associated control
has the same velocity almost everywhere, hence the same pairing with
$p$ and therefore the same maximizing value. It must coincide almost
everywhere with the original control.
\end{proof}

%% file: optimalrank.tex
\section{The minimizing lift and the rank at a compatible zero}\label{sec:optimalrank}

We now use that a minimizing control is on the sphere almost
everywhere. At $h\ne0$ the maximization condition fixes this
control. It does not immediately determine the ray of the covector.
We identify that ray using the first variation and then test
the second variation on shrinking intervals. These tests restrict
the rank of $H$ even at an isolated or one-sided compatible zero.

\begin{theorem}\label{thm:optimalrank}
Let $k\ge2$. In each of the two spaces of Theorem~\ref{thm:minimum}
we can further restrict the open dense set of
Theorem~\ref{thm:min} to an open dense subset such that on every
time minimizer the following assertions hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item On each subarc of positive length the maximizing lift is
unique up to a constant positive factor on the covector.
\item At every zero of $h$ with $a\in H\B^k$, either $H=0$ and
$a=0$, or
\begin{equation}\label{eq:optimalnecessary}
       \rank H=2,\qquad a=Hw,\qquad w=\Hp a,\qquad |w|=1.
\end{equation}
\end{enumerate}
\end{theorem}

\subsection{One covector ray on every minimizing subarc}

We express uniqueness as an image condition for the endpoint map. Fix $x_0=q(0)$ and
use the reference flow $\phi_t$ from zero and the transported fields
$g_i(t)=\phi_t^* f_i$ of Lemma~\ref{lem:goh}. For a vector of
coefficients $b\in\R^k$ write $g_b=\sum b_i g_i$. Put
\begin{equation}\label{eq:tangentmap}
 \mathcal L d=\int_0^T g_{d(t)}(t,x_0)\,\dd t .
\end{equation}
We use bounded measurable variations. Although the reference control
is only measurable, the flow is smooth in the initial state on a
common neighborhood of $x_0$. The pulled-back fields and their
first two spatial derivatives are locally Lipschitz in time there.
These facts follow from the integral equations for the flow and
its spatial derivatives, using finitely many charts along the
compact reference path. We will prove the image condition even
when the variations are confined to a time set with empty interior.

\begin{lemma}\label{lem:unique}
For $k\ge2$, on a further open dense subset of each set in
Theorem~\ref{thm:min}, on every minimizing
trajectory with maximizing lift $p$, and for any measurable subset
$I\subset[0,T]$ of positive measure,
\[
 \{ \mathcal L d:\ d=0\ \text{a.e.\ off }I,\quad
               u\cdot d=0\ \text{a.e.}\}
    =\ker p(0).
\]
Without the orthogonality constraint the image is $T_{x_0}M$.
\end{lemma}

\begin{proof}
We exclude persistent collinearity for two adjoints, first at
nonzero state velocity and then at the remaining times. Duality
will give the image formula.

\paragraph{Step 1. Independent adjoints.}
Consider an interval with $h\ne0$ and use the smooth
feedback $u=h/|h|$. Let $\widetilde p$ be any second adjoint,
linearly independent of $p$, and use tildes for its switching
quantities. Set
\[
 \sigma=\frac{\widetilde h\cdot h}{|h|^2},\qquad
 P_u=I_k-uu^\TT,\qquad
 G=P_u\big(\widetilde a-\widetilde H u-\sigma(a-Hu)\big).
\]
At an accumulation of zeros of $\widetilde h-\sigma h$ in this
interval all derivatives of that difference vanish, by Taylor's
formula applied componentwise. By \eqref{eq:sw},
\[
 P_u(\widetilde h-\sigma h)'=
 P_u\big(\widetilde a-\widetilde H u-\sigma(a-Hu)-\dot\sigma h\big)=G .
\]
It follows that all derivatives of $G$ vanish there as well.

We can generically exclude such a point whenever $W=F_u(q)\ne0$.
Indeed, in the lifted jets with two independent covectors, $G$
has rank $k-1$ in the first derivatives of the fields.
With the values fixed the covector $\widetilde p-\sigma p$ is
nonzero. The bracket variation in \eqref{eq:variation} with this
covector and $u$ in place of $w$ is onto $\R^k$, since $W\ne0$.
Equivalently one can prescribe the variations of $\dd f_i$ on
$W$ freely, compensating in $\dd f_0$ so the variation of
$\dd F_u$ is zero. Projection by $P_u$ gives the stated rank. More explicitly, writing
$\zeta=\widetilde p-\sigma p$, one obtains
\[
    \delta G=P_u\big(\zeta(\delta\dd f_i\, W)\big)_{i=1}^k
       \quad\text{when }\delta\dd f_0=-\sum_{i=1}^k u_i\delta\dd f_i.
\]

We choose $k-1$ independent rows on minor charts. The equations from
their first $N$ time derivatives have rank $(k-1)N$ in the jet
arrays, by \eqref{eq:symbol} with $a=1$. The same proof works with
two adjoint equations since both use only first derivatives of
the fields. No control parameters are needed. The condition of
vanishing of $G$ and its first $N$ derivatives is intrinsic, and
semialgebraic in local jets on $h\ne0$, $W\ne0$.
We choose $N$ with $(k-1)N>3n$. After projection away from
both covectors the codimension is at least $(k-1)N-2n>n$.
Taking the relative closure preserves this dimension estimate
by semialgebraicity. Avoidance as in
Section~\ref{sec:inc} gives the required open dense condition.
Consequently collinearity of $\widetilde h$ and $h$, including
$\widetilde h=0$, occurs only at isolated times on this open region.

\paragraph{Step 2. Zero velocity.}
On a minimizing trajectory $h\ne0$ except on a closed countable set
by Theorem~\ref{thm:min}. Also $W$ cannot vanish on a set with
an accumulation point inside an interval where $h\ne0$.
Otherwise, by Taylor's formula, all derivatives of $\dot q=W$
would vanish at such a point. Thus $q$ would agree to all orders
there with a constant $q_0$. With $q$ frozen at $q_0$ the system
\[
   \dot p=-(\dd F_{u(p)}(q_0))^\TT p,\qquad
   u(p)=h(q_0,p)/|h(q_0,p)|
\]
is analytic in $p$ near the point. Here $\dd F_{u(p)}$ is the
state differential with the control fixed. Its solution with the given covector has the same
Taylor coefficients as the actual adjoint, by successive
differentiation. The corresponding frozen state velocity is analytic
and flat, so it vanishes locally. The constant state and this
adjoint therefore solve the original smooth feedback equation.
Uniqueness gives a constant subarc, which could be deleted.
In the frame case $W$ never vanishes in the first place.

\paragraph{Step 3. The annihilator.}
The image in the lemma lies in $\ker p(0)$ by maximization and
$p(0)g_i(t,x_0)=h_i(t)$. An annihilator of the image propagates
to an adjoint $\widetilde p$ with $P_u\widetilde h=0$ almost
everywhere on $I$ by testing arbitrary bounded tangent directions.
If it were independent of $p$, this would contradict the isolated
collinearity result, since the omitted times form a countable set.
Thus the annihilator is exactly the line of $p(0)$.
Dropping the constraint adds, for instance, the direction from
$d=\mathbf 1_I u$ with pairing $\int_I |h|>0$.
\end{proof}

\noindent\textbf{Proof of Theorem~\ref{thm:optimalrank}(a).}
On the subarc, all associated controls agree almost everywhere
by Theorem~\ref{thm:min}. Every maximizing lift annihilates the
tangent image of Lemma~\ref{lem:unique}. Its initial covector
therefore belongs to the same line as $p(0)$, taking the subarc
to start at time zero. The adjoint equation is linear, so the
factor is constant. Since $h\ne0$ almost everywhere and the two
lifts maximize at the same control, this factor is positive.
\hfill$\square$

The unrestricted image in Lemma~\ref{lem:unique} refers to the
linearized fixed-time endpoint map with all control variations.
For comparison, \cite[Theorem~2.6]{CJT} states generic corank
one for nontrivial singular trajectories of the unrestricted
endpoint map with $k<n$. The
corank-one assertion here is for sphere-tangent variations
on a time minimizer.

\subsection{A second variation for the given maximizing lift}

From now on take a tuple in the open dense set of
Lemma~\ref{lem:unique}. We work on an arbitrary minimizing subarc
of positive length, parametrized by $[0,T]$. Let $d$ be a bounded measurable
variation with $u\cdot d=0$ a.e.\ and $\mathcal Ld=0$.
In coordinates near $x_0$ define
\begin{equation}\label{eq:secondvariation}
 Q(d)=\int_{s<t}\dd_x g_{d(t)}(t,x_0)g_{d(s)}(s,x_0)\,\dd s\,\dd t
              -\tfrac12\int_0^T |d(t)|^2 g_{u(t)}(t,x_0)\,\dd t .
\end{equation}
The first integral is over $0\le s<t\le T$. The second accounts
for the curvature of the control sphere. We claim that
\begin{equation}\label{eq:secondineq}
                  p(0)Q(d)\le0 .
\end{equation}
Indeed, by Lemma~\ref{lem:unique} we can choose bounded tangent
variations $e_j$ whose images form a basis of $\ker p(0)$. Put $e_b=\sum_{j=1}^{n-1}b_j e_j$.
For $\alpha>0$ and small $\epsilon>0$ consider
\[
 (1-\epsilon^2\alpha)
 \frac{u+\epsilon d+\epsilon^2 e_b}{|u+\epsilon d+\epsilon^2 e_b|}.
\]
It is admissible for bounded parameters since $|u|=1$ a.e.
In moving coordinates its endpoint is
\[
 x_0+\epsilon^2\big(Q(d)+\mathcal L e_b-\alpha\mathcal L u\big)
       +O(\epsilon^3)
\]
uniformly on compact parameter sets. The normalized vector in the
formula equals $u+\epsilon d+\epsilon^2(e_b-|d|^2u/2)+O(\epsilon^3)$
before multiplication by $1-\epsilon^2\alpha$. Two iterations of
the integral equation as in Lemma~\ref{lem:goh} give the expansion.

Suppose $p(0)Q(d)>0$. Since
$p(0)\mathcal L u=\int_0^T|h|>0$, the vectors $\mathcal L e_j$
together with $-\mathcal L u$ form a basis. Hence the coefficient
of $\epsilon^2$ is an affine isomorphism in $(b,\alpha)$. At its
unique zero,
$\alpha=p(0)Q(d)/\int_0^T |h|>0$. Use this coefficient as parameter
on a small closed ball about zero keeping $\alpha>0$. For fixed
sufficiently small $\epsilon$ the endpoint minus $x_0$, divided
by $\epsilon^2$, is uniformly within a quarter of the ball radius
of the identity. Restrict all these controls to $[0,T']$ with
$T'<T$ sufficiently close to $T$. The same rescaled map is now
within half the radius of the identity by the uniform velocity
bound. The target $(\phi_{T'}^{-1}(q(T))-x_0)/\epsilon^2$ has
norm less than a quarter of the radius. The endpoint maps depend
continuously on the parameters, so Brouwer's theorem as in
Lemma~\ref{lem:goh} gives an exact hit at $T'$. This proves
\eqref{eq:secondineq}.

\subsection{The limit of short minimizing arcs}

For a fixed compatible zero we can take shorter and shorter
intervals with that endpoint. To obtain uniform estimates later,
we need to allow the entire minimizing trajectory to vary.

\begin{lemma}\label{lem:pairs}
For a tuple as in Lemma~\ref{lem:unique}, consider any
sequence of minimizing arcs of
lengths $L_m\downarrow0$, whose initial lifts converge to
$\lambda_*$ with nonzero covector in a chart. Suppose that
$|h|=o(L_m)$ at both ends, or that $|h|=o(L_m)$ at one end
and $a_*\in H_*\B^k$. At the limit either
$H_*=0$, $a_*=0$, or
\begin{equation}\label{eq:pair}
 \rank H_*=2,\qquad a_*=H_* w,\qquad w=H_*^\dagger a_*,\qquad |w|=1 .
\end{equation}
In the second case, the rescaled controls converge in $L^2(0,1)$
to $w$.
\end{lemma}

\begin{proof}
We first estimate $h$ and the mean control. We then test
\eqref{eq:secondineq} on commutators of tangent variations. The
last step in rank two will distinguish a single limiting direction
from rapid alternation between opposite controls.

\paragraph{Step 1. The frozen switching equation.}
We use the reference flow from the beginning of each short interval.
The state, covector and coefficients $a,H$ stay uniformly close to
their initial values, with errors $O(L_m)$. Spatial derivatives
of the transported fields through order one converge uniformly at
the initial points to those of the original fields at $q_*$.
Write $u_m(s)$ for the rescaled control at time $L_m s$, $0<s<1$.
After passage to a subsequence, take weak-star limits in $L^\infty$
\[
 u_m\rightharpoonup^* U,\qquad
 u_m u_m^\TT\rightharpoonup^* R,\qquad
 P_m=I_k-u_m u_m^\TT\rightharpoonup^* P=I_k-R .
\]
Here weak-star sequential compactness on bounded sets follows
from separability of $L^1$. Almost everywhere
$R\ge UU^\TT$ and $\operatorname{tr}R=1$. For the inequality, test
the squares of fixed linear functionals on measurable subsets,
use weak lower semicontinuity in $L^2$, and take a countable dense
family of functionals. In particular $P\ge0$ has rank at least $k-1$.

Choose $v\in\B^k$ with $a_*=H_*v$. This is possible in the
two-end case by integration with $v=\int_0^1 U(s)\,\dd s$.
We have
\begin{equation}\label{eq:shortswitch}
 \sup_{[0,L_m]} |h|=o(L_m),\qquad H_* U(s)=a_*\quad\text{a.e.}
\end{equation}
Indeed if $|v|<1$, the gap $|h|-v\cdot h$ controls $|h|$ and its
time derivative is $(u-v)\cdot(a-Hv)=o(1)$ uniformly a.e.
If $|v|=1$, consider any uniform subsequential limit $Z(s)$ of
$h(L_m s)/L_m$. These functions are equi-Lipschitz and bounded
by the endpoint condition. The same gap derivative gives
$|Z|-v\cdot Z=0$. Thus $Z$ is a nonnegative multiple of $v$.
On the open set where that multiple is positive, $u_m\to v$
locally uniformly up to null sets by maximization, so $Z'=0$
there by \eqref{eq:sw}. Since $Z$ vanishes at one end, continuity
gives $Z=0$ everywhere. This proves the bound in both cases.
Integrate over any rescaled
subinterval and divide by $L_m$ to obtain the second assertion.

\paragraph{Step 2. Isotropy of the limiting tangent directions.}
We claim
\begin{equation}\label{eq:isotropy}
                     P(s) H_* P(s)=0\quad\text{a.e.}
\end{equation}
Fix a Lebesgue point $s_0\in(0,1)$ of $P$, write $P_0=P(s_0)$,
and choose $b,c\in\R^k$. In rescaled time take $n+1$ consecutive
blocks starting at $s_0$, each consisting of four slots of length
$\eta>0$ small enough that they lie in $(0,1)$. On each block
use the same slot values $z=b,c,-b,-c$ in order. On block $j$
set, in original time,
\[
 d(L_m s)=\frac{\omega_j}{L_m\eta}\,P_m(s)z(s),
\]
and take zero elsewhere. Choose $\sum_{j=1}^{n+1}\omega_j^2=1$
with $\mathcal L d=0$. This is always possible by the number of
unknowns, and $d$ is bounded for each choice of $m,\eta$.
Use \eqref{eq:secondineq}. The last term of \eqref{eq:secondvariation}
paired with the initial covector is bounded in absolute value by
$C\sup |h|/(L_m\eta)$, tending to zero for fixed $\eta$.

In the ordered double integral we can freeze the fields and their
first derivatives at the limiting point and replace $P_m$ by $P$
with error tending to zero as $m\to\infty$ for fixed $\eta$,
uniformly in the unit vector of weights. Indeed the primitives
of each bounded weak-star convergent slot function converge
uniformly by equicontinuity and pointwise convergence. Integrate
the outer factor against the primitive and use weak-star convergence
again. There are only finitely many quadratic coefficients in the
weights. Replacing $P$ in turn by $P_0$ costs $o(1)$ as $\eta\to0$,
since its $L^1$ difference on the blocks is $o(\eta)$ and the double
integral carries the factor $\eta^{-2}$.

With the constant matrix $P_0$, each block has zero mean so distinct
blocks give no cross term. The four ordered slots give the bracket
of the two controlled fields with coefficients $P_0 b,P_0 c$, as
in the first block of \eqref{eq:commute}. After pairing and summing,
the result is
\[
 \sum_j\omega_j^2\, b^\TT P_0 H_*P_0 c=b^\TT P_0 H_*P_0 c .
\]
Thus this number is nonpositive. Interchanging $b,c$ proves
\eqref{eq:isotropy}.

\paragraph{Step 3. The possible ranks and the norm of the mean.}
Since $\im P$ has codimension at most one, its isotropy implies
$\rank H_*\le2$ by writing the skew form in a basis adapted to it.
Rank zero gives $a_*=0$. Suppose the rank is two. Now $P$ has
rank $k-1$ a.e., and $R$ is a rank-one orthogonal projection
by its trace. Write $R=\nu\nu^\TT$ pointwise with $|\nu|=1$.
The hyperplane $\nu^\perp$ is isotropic, so it contains $\ker H_*$
by projection to the nondegenerate two-plane $\im H_*$. Hence
$\nu\in\im H_*$. The inequality $R\ge UU^\TT$ puts $U$ on the same
line, and \eqref{eq:shortswitch} gives $U=w=H_*^\dagger a_*$
a.e. In particular $a_*\perp \nu$ and
$u_m\cdot a_*\to0$ in $L^2$ by the limit of the squares.

It remains to show that the mean has norm one. The map
$\Psi(h)=hh^\TT/|h|$, extended by zero,
is Lipschitz by homogeneity and smoothness on the sphere. Along
each minimizing arc, away from the null set $h=0$,
\[
 \frac{\dd}{\dd t}\Psi(h)=
 (a-Hu)u^\TT+u(a-Hu)^\TT-(u\cdot a)uu^\TT .
\]
The rescaled functions $\Psi(h(L_m s))/L_m$ converge uniformly
to zero by \eqref{eq:shortswitch}. Their derivatives in $s$
therefore tend to zero distributionally. The last term on the right tends to
zero in $L^1$ since $u_m\cdot a_*\to0$ in $L^2$.
The weak limit of $(a-Hu_m)u_m^\TT$ is
$a_* w^\TT-H_*R=H_*(ww^\TT-R)$. Together with the transpose
this gives
\[
 H_*(ww^\TT-R)+(ww^\TT-R)H_*^\TT=0\quad\text{a.e.}
\]
But $ww^\TT-R=(|w|^2-1)\nu\nu^\TT$, and $H_*\nu$ is nonzero and
orthogonal to $\nu$. Applying this matrix identity to $\nu$ proves
$|w|=1$. Convergence in $L^2$ follows from the means. Every
subsequence admits the same conclusion, proving the lemma.
\end{proof}

\noindent\textbf{Proof of Theorem~\ref{thm:optimalrank}(b).}
Fix a compatible zero. On either available side we take
arbitrarily short subarcs with one endpoint at that zero. The
initial lifts converge to the lift at the zero even if the fixed
endpoint is the right endpoint. Lemma~\ref{lem:pairs} gives the
alternatives in the theorem.
\hfill$\square$

%% file: spacing.tex
\section{Angular motion and separated switches}\label{sec:spacing}

The limit in Lemma~\ref{lem:pairs} distinguishes two kinds of
small switching values. For minimizers, we quantify the restriction
on $H$ by testing the second variation on a measurable set. For
any extremal, we then derive an estimate on the angular velocity
of $h$. It yields smooth one-sided germs when $a\notin H\B^k$ and
will also apply in the rank-two case of \eqref{eq:optimalnecessary}.

\subsection{Testing on a time set of small switching values}

Here $k\ge2$ and the tuple belongs to the open dense set of
Theorem~\ref{thm:optimalrank}. We work on sufficiently short
intervals over a compact subset of a chart with the lift normalized
at one time to have unit covector. Compactness gives the uniform
bounds on the state, adjoint and transported fields used in
Section~\ref{sec:optimalrank}. For a skew matrix $H$ write
$\sigma_3(H)$ for its third largest singular value, counting
multiplicities and using zero for $k=2$. Thus it is the norm on
the orthogonal complement of a leading invariant two-plane
when $H\ne0$.

\begin{lemma}\label{lem:smallblock}
On a minimizing interval of length $l$ suppose $|h|\le e_0$ on
a measurable time set of measure $\mu>0$. Then at every time
of the interval
\begin{equation}\label{eq:smallblock}
                 \sigma_3(H)\le C(l+e_0/\mu).
\end{equation}
If both endpoints are zeros, let $v$ be the mean of $u$,
$\eta=(1-|v|^2)^{1/2}$. In that case
\begin{equation}\label{eq:shortstats}
 \sigma_3(H)\le C\sqrt l,\qquad \eta\,\sigma_3(H)\le Cl.
\end{equation}
\end{lemma}

\begin{proof}
Use the second variation on this subarc with time starting at
zero. For a bounded tangent $d$ in the kernel of $\mathcal L$ with
$\|d\|_1$ bounded by a fixed constant, \eqref{eq:secondineq} implies
\begin{equation}\label{eq:area}
 \int_{s<t} d(s)^\TT H_0 d(t)\,\dd s\,\dd t
     \le Cl+\int |h(t)|\, |d(t)|^2\,\dd t ,
\end{equation}
where $H_0$ is any skew matrix with $\|H_0-H(0)\|\le C_0 l$.
The constant may depend on $C_0$. In particular we can take
$H_0$ at any time of the interval.
Indeed we freeze the first term of \eqref{eq:secondvariation} at time
zero at cost $O(l)$. Put
$B(b,c)=p(0)(\dd_x g_c)g_b$ there. Its alternating difference
$B(b,c)-B(c,b)$ is $b^\TT H(0)c$. Twice the contribution of its
symmetric part to the ordered integral is $B(m,m)$, $m=\int d$.
This is $O(l)$ since $g_m(0,x_0)=\mathcal Ld+O(l)=O(l)$ and $m$
is bounded. Multiply by two and change $H(0)$ to $H_0$ at the same
cost to obtain \eqref{eq:area}.

On a subset of measure $\mu'\ge\mu/k$ of the given set some
fixed coordinate unit vector $v_0$ has $|u\cdot v_0|\ge1/\sqrt k$.
Let $Z=(H_0v_0)^\perp$. If $\sigma_3(H_0)>0$, choose unit vectors
$b,c\in Z$ with $b^\TT H_0 c\ge\sigma_3(H_0)$. Indeed, in a
three-dimensional span of top right singular vectors choose a
unit $b$ with $b,H_0b\in Z$, imposing at most two linear conditions.
Then take $c=-H_0b/|H_0b|$.

Divide the subset into $4(n+1)$ successive measurable slots of
equal measure $a_0=\mu'/(4(n+1))$ by cutting at quantiles of its
time measure. In each block $j$ use $z=b,c,-b,-c$ as before, but
with
\[
 d(t)=\frac{\omega_j}{a_0}
      \left(z-\frac{u(t)\cdot z}{u(t)\cdot v_0}v_0\right).
\]
Take zero elsewhere. Choose the unit vector of weights in the
kernel of the first variation. The $L^1$ norm is bounded and
$\int |d|^2\le C/\mu$. Since $z\in Z$, every correction along
$v_0$ drops out of the alternating pairing, at all pairs of times.
The ordered integral is exactly $2b^\TT H_0c$ by summing the six ordered pairs of slots in each block and $\sum_j\omega_j^2=1$. This proves
\eqref{eq:smallblock}.

For two endpoint zeros let $r_*=\sup |h|$. Averaging gives
$|a-Hv|\le Cl$ throughout. Also
$\int |u-v|^2=l\eta^2$. Direct integration of $\dot h$ and
integration of the identity
$(|h|-v\cdot h)'=(u-v)\cdot(a-Hv)$ give, respectively,
\[
 r_*/l\le C(l+\eta),\qquad (1-|v|)r_*\le C l^2\eta .
\]
Consequently $r_*/l\le C\sqrt l$ and $\eta r_*/l\le Cl$,
by splitting at $\eta=\sqrt l$. Apply \eqref{eq:smallblock} on
the whole interval with $e_0=r_*$ to get \eqref{eq:shortstats}.

\end{proof}

\subsection{The angular equation}

We record a regular singular ODE fact to justify smoothness up to
a zero. It will also be useful for a different local behavior in
Section~\ref{sec:cusp}.

\begin{lemma}\label{lem:stable}
Suppose $G(x,y)$ is smooth near $(0,y_*)$, $G(0,y_*)=0$, and all
eigenvalues of $A=\partial_y G(0,y_*)$ have negative real parts.
Then
\[
             x\,\frac{\dd y}{\dd x}=G(x,y),\qquad y(0)=y_*
\]
has a unique continuous local solution for $x\ge0$ solving the
equation for $x>0$. It is smooth up to zero.
\end{lemma}

\begin{proof}
Write $Y=y-y_*$ and $F(x,Y)=G(x,y_*+Y)-AY$. For
$0<s\le1$, $\|s^{-A}\|\le C s^\delta$ for some $\delta>0$,
by Jordan form. Variation of constants, sending the lower endpoint
to zero for a continuous solution, gives
\[
 Y(x)=\int_0^1 s^{-A} F(sx,Y(sx))\,\frac{\dd s}{s}.
\]
Conversely any continuous fixed point solves the equation for
$x>0$ by changing variables to $sx$ and differentiating in the
upper limit and the matrix factor. Since $\partial_Y F(0,0)=0$,
take a small closed ball for $Y$ and small time interval so that
$\sup\|\partial_Y F\|\int_0^1\|s^{-A}\|\,\dd s/s<1/2$ and the
map sends the ball of continuous functions with $Y(0)=0$ into
itself, using $F(x,0)=O(x)$. This proves existence and uniqueness.

Iterate from zero. Smoothness of each iterate follows by
differentiation under the integral. Suppose the iterates converge
in $C^{j-1}$ for $j\ge1$. In the formula for their $j$th derivatives
the part using the previous $j$th derivative is the integral
operator with matrix factor
$s^{-A}s^j\partial_Y F(sx,Y(sx))$ against $\dd s/s$, of norm
less than $1/2$. These operators converge in norm by uniform
convergence of the coefficients. The remaining terms converge
uniformly by the induction hypothesis. The successive derivatives
therefore converge to the unique fixed point of the limiting
affine contraction. Indeed the next error is at most half the
previous error plus a quantity tending to zero. This proves
$C^j$ convergence by induction.
\end{proof}

For any extremal, on $r>0$ write
\[
 \mathcal X^{\rm ang}(a,H,u)=a-Hu-(a\cdot u)u,\qquad
 X=\mathcal X^{\rm ang}(a,H,u),\qquad r\dot u=X .
\]
There is a cancellation on each interval with $r>0$,
with local constants from the coefficient bounds.
\begin{equation}\label{eq:angcancel}
                  \left|\frac{\dd}{\dd t}(r|X|)\right|\le Cr .
\end{equation}
Indeed $X\perp u$ and
$X\cdot(\partial_u\mathcal X^{\rm ang})X=-(a\cdot u)|X|^2$
by skew symmetry. The term from $\dot u$ in $r(|X|)'$
therefore cancels $\dot r|X|$. The $a,H$ derivatives are bounded,
and the inequality holds a.e.\ also on $X=0$. We extend $r|X|$
by zero on $h=0$. In particular from a zero at $0$ the upper
bound $r(t)|X(t)|\le C\int_0^t r$ holds for all $t>0$ with
$r(t)>0$ by starting integration at the last zero.

If $a$ lies outside $H\B^k$, the radius grows at least
linearly on either side of a zero. In this case
\eqref{eq:angcancel} gives a bound on $|\dot u|$ up to the zero.

\begin{prop}\label{prop:simple}
On any extremal, at a zero with $a\notin H\B^k$, the control has a representative extending
smoothly up to the zero on each available side, with different
limits if both sides occur. The limiting directions are
\begin{equation}\label{eq:simplejump}
         u_\pm=(H\pm d I_k)^{-1}a,\qquad
         a^\TT(d^2 I_k-H^2)^{-1}a=1,\qquad d>0 .
\end{equation}
The data on the right are evaluated at the zero. Each side is
uniquely determined as an extremal germ by the initial lift.
\end{prop}

This is the separated switching case of
\cite[Theorem 3.4]{AB} in its frame range. We include a direct
proof, also for dependent fields.

\begin{proof}
Translate the zero to $0$. By strict separation from the compact
convex set $H\B^k$ some unit $z$ has $z\cdot(a-Hv)\ge c>0$ for
all $|v|\le1$, throughout a neighborhood. Thus
$ct\le r(t)\le Ct$ on the right. By \eqref{eq:angcancel},
$|\dot u|\le C$ there, so the right limit $u_+$ exists. Integrate
the equation for $h$ at zero to get
$a-Hu_+=d u_+$ with $d=\lim r(t)/t\ge c$.
The norm condition gives \eqref{eq:simplejump}. Its scalar
left side decreases strictly from a value greater than one
(possibly infinite) to zero, by the orthogonal skew decomposition
and incompatibility. On the left, reverse as in
Section~\ref{sec:return}. This changes $H,a$ to $-H,-a$ and
gives the same $d$. The two directions must differ since $d>0$.

For smoothness use $(\lambda,u,R)$ with $R=r/t$ on the right.
They have limits at zero and solve
\[
 t\dot\lambda=t\cX_u(\lambda),\qquad
 t\dot u=\mathcal X^{\rm ang}(a,H,u)/R,\qquad
 t\dot R=a\cdot u-R.
\]
To apply Lemma~\ref{lem:stable}, replace $\lambda$ as an unknown by
$V=(\lambda-\lambda_*)/t$ in local coordinates, with
$t\dot V=\cX_u(\lambda_*+tV)-V$ and limit $\cX_{u_+}(\lambda_*)$.
For the $u$ equation use local sphere coordinates. Its linearization
in $u$ on the tangent space at $t=0$ is minus the identity plus
the skew compression of $-H/d$. The derivatives in $V,R$ are
zero. The other two equations have diagonal blocks $-I$ and
$-1$, respectively, with dependence on $u$. The lemma applies.
Conversely, for its solution the derivative of $tRu$ is $a-Hu$
and both $tRu$ and the actual switching vector start at zero.
They coincide, so the germ satisfies maximization. Reversal gives
the other side.
\end{proof}

%% file: cusp.tex
\section{Rank-two contacts and the order of minimizing zeros}
\label{sec:cusp}

At a compatible zero, Theorem~\ref{thm:optimalrank}(b) leaves
the alternative $a=H=0$ and the rank-two case with $|w|=1$.
The second case can give an isolated continuous singularity
on a general extremal. We construct the corresponding local
solution, then use \eqref{eq:area} to exclude it on minimizers.
A further test on the angular deviation will give a necessary
condition on all $k-1$ components orthogonal to $w$, even at
an endpoint.

At a lifted point $\lambda_*$ with $h=0$ suppose
\begin{equation}\label{eq:cuspdata}
 \rank H_*=2,\qquad w=H_*^\dagger a_*,\qquad
 |w|=1,\qquad a_*=H_* w .
\end{equation}
Use the fixed orthogonal splitting with first unit vector $w$,
second unit vector $e=H_*w/\sigma$ for $\sigma=|H_*w|>0$, and
remaining subspace $\ker H_*$. Denote the three components by
subscripts $x,y,z$ respectively. Thus $H_*e=-\sigma w$.
Put
\[
 B=\big(L_w a-(L_w H)w\big)(\lambda_*).
\]
For now we work to the right of time zero at $\lambda_*$. Reversal
of the fields and the covector as in Section~\ref{sec:return} keeps
$h,w,B$ and the kernel subspace, while negating $H_*,a_*,e$.
Thus it changes the sign of $B_y$.

\begin{theorem}\label{thm:cusp}
Assume \eqref{eq:cuspdata}. If $B_z\ne0$ or $B_y>0$, there is
exactly one right extremal germ through $\lambda_*$, up to a.e.\
control equality. It is smooth in $\theta=\sqrt t$ up to zero,
with $r>0$ for $t>0$ small. Set $Z_*=B_z/2$. Let $A_*$ be the
unique positive root of
\[
                15 A_*^2-4B_y A_*-|Z_*|^2=0.
\]
Then $X_*=\sqrt{2\sigma A_*}$, $Y_*=3A_*$ give
\begin{equation}\label{eq:cuspasymp}
 \begin{aligned}
 r(t)&=X_* t^{3/2}+O(t^2),\\
 u(t)&=w+\sqrt t\,\frac{Y_*e+Z_*}{X_*}+O(t).
 \end{aligned}
\end{equation}
In particular this control extends with exact H\"older exponent
$1/2$ at the zero. If $B_z\ne0$, both sides exist with the
corresponding formulas and match continuously. This theorem does
not require genericity or optimality.
\end{theorem}

\subsection{Size estimates at the compatible point}

For any right extremal under \eqref{eq:cuspdata} put
$M(t)=\max_{0\le s\le t}r(s)$. At unit controls a calculation gives
\begin{equation}\label{eq:frozenang}
        |\mathcal X^{\rm ang}(a_*,H_*,u)|=\sigma(1-u_x).
\end{equation}
In fact $a_*-H_*u=\sigma(u_y w+(1-u_x)e)$ and removing the
component along $u$ subtracts $\sigma^2 u_y^2$ from the squared
norm. Hence \eqref{eq:angcancel} and Lipschitz continuity of
$a,H$ imply, for $s\le t$,
\[
 r(s)|u(s)-w|^2\le C t M(t)\quad\text{a.e.}
\]
This is automatic at zeros. Since $|a\cdot u|\le C(|u-w|+t)$,
we get $|(r^2)'|\le C\sqrt t\, M(t)$ a.e.\ on $[0,t]$.
Integration up to a maximum gives $M(t)\le C t^{3/2}$.
In particular
\begin{equation}\label{eq:angest}
 r(t)\le Ct^{3/2},\qquad
 r-h_x\le Ct^{5/2},\qquad |h_y|+|h_z|\le Ct^2.
\end{equation}
For the last inequality use $h_y^2+|h_z|^2\le2r(r-h_x)$.
The continuous quantities have the bounds everywhere.

Integration of $\dot h_y=\sigma(1-u_x)+O(t)$ now gives
\begin{equation}\label{eq:deficit}
 \int_0^t |u-w|^2\le 2\int_0^t (1-u_x)\le Ct^2,\qquad
 \lambda(t)=\lambda_*+t\cX_w(\lambda_*)+O(t^{3/2}).
\end{equation}
Thus Taylor expansion yields
\begin{equation}\label{eq:hyz}
 \dot h=a_*-H_*u+t B+O(t^{3/2}+t|u-w|),\qquad
 \begin{cases}
 h_y(t)=\sigma\displaystyle\int_0^t(1-u_x)+t^2 B_y/2+O(t^{5/2}),\\
 h_z(t)=t^2 B_z/2+O(t^{5/2}).
 \end{cases}
\end{equation}
Here and below a vector in the last subspace is identified with
its inclusion in $\R^k$. If $B_z\ne0$ or $B_y>0$, we have
$h_y^2+|h_z|^2\ge c t^4$. Combining with \eqref{eq:angest} gives
\begin{equation}\label{eq:cuspsize}
           r\ge c t^{3/2},\qquad |u-w|\le C\sqrt t
\end{equation}
on the punctured interval, taking the smooth maximizing
representative there.

\subsection{The rescaled equation}

The bounds on the three components suggest different powers of
$\theta=\sqrt t$. After division by these powers, the two planar
components satisfy a limiting system whose bounded entire
solutions we can identify by an energy identity.

\begin{proof}[Proof of Theorem~\ref{thm:cusp}]
In local coordinates write
\[
 t=\theta^2,\qquad
 h_x=\theta^3 X,\qquad h_y=\theta^4 Y,\qquad h_z=\theta^4 Z,\qquad
 \lambda=\lambda_*+\theta^2 V .
\]
Then $R=(X^2+\theta^2(Y^2+|Z|^2))^{1/2}$ satisfies $r=\theta^3 R$,
and $u=(X,\theta Y,\theta Z)/R$. All these scaled variables stay
bounded, with $X$ bounded away from zero on the positive side by
\eqref{eq:cuspsize}. Further $Z\to Z_*$ and
$V\to V_*=\cX_w(\lambda_*)$ by \eqref{eq:deficit}--\eqref{eq:hyz}.
The expression
\[
 \widehat B=
 \frac{a(\lambda_*+\theta^2 V)-a_*-
                (H(\lambda_*+\theta^2 V)-H_*)u}{\theta^2}
\]
extends smoothly in $(\theta,V,X,Y,Z)$ near $\theta=0$, $X>0$ by
the integral formula for first differences. At $\theta=0$ it is
$\dd a[V]-(\dd H[V])w$, equal to $B$ for $V=V_*$. Denote
$\theta\,\dd/\dd\theta$ by a prime in this proof. The equations are
\begin{equation}\label{eq:scaled}
 \begin{aligned}
 X'&=2\sigma Y/R-3X+2\theta\widehat B_x,\\
 Y'&=2\sigma(Y^2+|Z|^2)/(R(R+X))+2\widehat B_y-4Y,\\
 Z'&=2\widehat B_z-4Z,\qquad
 V'=2\cX_u(\lambda_*+\theta^2V)-2V .
 \end{aligned}
\end{equation}
The second equation uses $1-X/R=\theta^2(Y^2+|Z|^2)/(R(R+X))$.

Set $A=X^2/(2\sigma)$ and use time $\log\theta$. Translating
time by any sequence tending to $-\infty$, we can extract a
subsequence converging uniformly on bounded time intervals by
the compact bounds and \eqref{eq:scaled}. In the limit we get
an entire solution in a compact subset of $A>0$ of
\begin{equation}\label{eq:limitplanar}
    A'=2Y-6A,\qquad
    Y'=\frac{Y^2+|Z_*|^2}{2A}+2B_y-4Y.
\end{equation}
The unique equilibrium is $(A_*,Y_*)$ as stated. Eliminate $Y$
to get
\[
 A''=\frac{(A')^2}{4A}-7A'-15A+|Z_*|^2/A+4B_y .
\]
For $D=A^{3/4}$ this gives $D''+7D'=-U'(D)$, where the derivative
of the potential is
\[
 U'(D)=\tfrac34 A^{-1/4}(15A-|Z_*|^2/A-4B_y).
\]
It has a unique zero and changes from negative to positive there.
The mechanical energy $(D')^2/2+U(D)$ has derivative $-7(D')^2$.
Every entire solution of \eqref{eq:limitplanar} contained in a
compact subset of the half-plane $A>0$ is constant.
Indeed its energy has a finite limit at $-\infty$. A further
backward sequence of translates has a limit with that constant
energy, hence with $D'=0$, at the unique potential minimum.
As energy is nonincreasing it must always equal that minimum.

It follows that $A,Y$ of the original solution tend to $A_*,Y_*$.
The linearization of \eqref{eq:limitplanar} at this equilibrium
has trace $-7$ and determinant $15+|Z_*|^2/A_*^2$.
At $\theta=0$ the full system \eqref{eq:scaled} in variables
$V,Z,A,Y$ is block triangular at the equilibrium, with additional
diagonal blocks $-2I$ and $-4I$. Lemma~\ref{lem:stable} therefore
gives existence, uniqueness and smoothness in $\theta$. As in
Proposition~\ref{prop:simple}, the reconstructed switching vector
agrees with the actual one by equality of their derivatives and
initial data. It is nonzero immediately to the right, so the
resulting germ is maximizing. Expansion gives
\eqref{eq:cuspasymp} with $Y_*>0$, and reversal proves the
left-hand assertion.
\end{proof}

\subsection{Testing an angular deviation at a shrinking scale}

The next version of the tangent test detects a deviation which is
small even in mean square. We will use it at a fixed zero and also
on moving intervals.

\begin{lemma}\label{lem:angularscale}
Consider a sequence of minimizing intervals of length $L\to0$
in a compact coordinate region as in Lemma~\ref{lem:smallblock},
with a positive parameter $d\to0$ and $L=o(d)$. On each interval
choose a fixed orthogonal splitting as at the beginning of this
section, possibly varying with the interval. Suppose that a skew
matrix $H_0=H(0)+O(L)$ has a block on the first
plane, $H_0w=\sigma e$, $H_0 e=-\sigma w$, with $\sigma$ bounded
above and away from zero, and a complementary block of norm $o(d)$.
Write $D=1-u_x$. Suppose uniformly, a.e.\ for derivatives,
\begin{equation}\label{eq:scalehyp}
 \begin{gathered}
  r=o(Ld),\qquad h_y=o(Ld^2),\\
  \dot h_x=\sigma u_y+O(d^2),\qquad
  \dot h_y=\sigma D+O(d^2),\qquad
  \dot r=\sigma u_y+O(d^2).
 \end{gathered}
\end{equation}
In rescaled time $s=t/L\in[0,1]$ the measures $D\,\dd s/d^2$
cannot converge weakly to an atomless measure $\omega$ positive
on every nontrivial interval.
\end{lemma}
\begin{proof}
Suppose there is such convergence. In original time
$\int_0^L |u-w|^2=2\int_0^L D=O(Ld^2)$.
The derivative of $h_y-h_xh_y/r$ using the Lipschitz map $\Psi$
of Lemma~\ref{lem:pairs} is a.e.
\[
 D\dot h_y-u_y\dot h_x+u_x u_y\dot r
    =\sigma D(D-u_y^2)+O(d^2|u-w|).
\]
The differentiated function has size at most $2|h_y|$.
So on every subinterval,
$\int D^2\,\dd t=\int D u_y^2\,\dd t+o(Ld^2)$.
Since $2D=D^2+1-u_x^2$ and $D u_y^2\le2(1-u_x^2)$, some
subsequence of the positive measures
$\dd\mu_L=(1-u_x^2)\,\dd s/d^2$ converges weakly to a measure with
\begin{equation}\label{eq:mass}
                \tfrac23\,\dd\omega\le\dd\mu\le2\,\dd\omega .
\end{equation}
Indeed the bounds hold on intervals up to vanishing errors with
$D\,\dd s/d^2$ on the right and left. The cumulative integrals
of these latter measures converge uniformly by monotonicity and
continuity of the limiting cumulative integral. Extract a
subsequence of the former at rational endpoints and use the
upper bound and monotonicity to get uniform convergence throughout.

Consider the two tangent variations in rescaled time
\[
             b_L=(I_k-uu^\TT)e,\qquad
             c_L=(I_k-uu^\TT)w/d .
\]
Their $L^2(\dd s)$ norms are bounded. For their components, as
vector measures on $[0,1]$, we have
\begin{equation}\label{eq:twoslots}
 \big((b_L)_y,(b_L)_x/d\big)\dd s\to(\dd s,0),\qquad
 \big((c_L)_y,(c_L)_x/d\big)\dd s\to(0,\dd\mu).
\end{equation}
Indeed $\int u_y^2\,\dd s=O(d^2)$ and the off-diagonal components
$-u_xu_y/d$ have uniformly vanishing primitives.
For $u_y/d$ this follows from \eqref{eq:scalehyp} by integrating
the equation for $r$. Multiplying by $u_x$ costs at most
$\int D\,\dd s/d=O(d)$. All the measures in \eqref{eq:twoslots}
have bounded total variation and the convergences are uniform on
cumulative integrals.

Use $n+1$ four-slot blocks on $[0,1]$ with equal positive slot
lengths, in the order $b_L,c_L,-b_L,-c_L$.
Divide each $b_L$ slot by its length and each $c_L$ slot by its
limiting $\mu$-mass, positive by \eqref{eq:mass}. Multiply by
the block weights and by $1/L$ in original time, choosing unit
weights in the kernel of the first variation. Denote the result by
$\chi$. Then $\|\chi\|_1$ is bounded and $\int|\chi|^2\le C/L$.
In the skew integral of \eqref{eq:area} divided by $d$,
the small block contributes $o(1)$, while \eqref{eq:twoslots}
gives $2\sigma+o(1)$ uniformly over the weights on the first
plane. Indeed $e^\TT H_0w=\sigma$, and the limiting slots in the
scaled components each have integral a signed unit vector.
Their ordered integrals converge by uniform convergence of
primitives and weak convergence of measures against continuous
functions. This applies on each slot by the cumulative convergence.
Within a limiting slot the alternating integral is zero and
distinct blocks give zero cross terms.
But \eqref{eq:area} bounds the divided integral by
$C(L+\sup r/L)/d=o(1)$, a contradiction.
\end{proof}

\subsection{A second-order necessary condition for a minimum}

We can now treat both signs of $B_y$ on a single available
side of the zero. This is essential at the endpoints. We also
need a one-sided test in the uniform estimates of
Section~\ref{sec:uniform}.

\begin{theorem}\label{thm:sharpmin}
Let $k\ge2$. In each space of Theorem~\ref{thm:minimum} there
is an open dense set such that the following assertions hold
on every time minimizer for every maximizing lift.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every zero with $a\in H\B^k$, including an endpoint, satisfies
either $H=0$, $a=0$, or
\begin{equation}\label{eq:sharptest}
 \rank H=2,\quad w=\Hp a,\quad |w|=1,\quad a=Hw,\quad
             L_w a-(L_w H)w\in\R w .
\end{equation}
\item The entire zero set satisfies
\begin{equation}\label{eq:sharporder}
 D_h^{(J+1)}=\varnothing,\qquad
              J=\max(0,2n-D_k-1).
\end{equation}
If $D_k+1\ge2n$, all its points are incompatible
($a\notin H\B^k$). Hence there are just finitely many interior
jumps with smooth one-sided extensions, and no other failures
of smooth representability. Every minimizing control in this
range has bounded variation on its compact time interval.
\end{enumerate}
\end{theorem}

\noindent\textbf{Proof of Theorem~\ref{thm:sharpmin}(a).}
We use \eqref{eq:area} and the conclusions of
Theorem~\ref{thm:optimalrank}. We may impose the generic conditions
also for the negated tuple by intersection, since negation is a
homeomorphism and time reversal preserves minimality for that
tuple. It suffices to prove (a) on the right of a zero satisfying
\eqref{eq:cuspdata}. We first exclude the cases of
Theorem~\ref{thm:cusp}, then the remaining strict sign of $B_y$.

\paragraph{Case 1. $B_z\ne0$ or $B_y>0$.}
Write $d_1=Y_*/X_*>0$. From \eqref{eq:cuspasymp} we get
\[
       u_y/u_x=d_1\sqrt t+O(t),\qquad
       \sigma d_1=3X_*/2 .
\]
Choose a Lipschitz function $\varphi$ on $[0,1]$ vanishing near
zero and at $1$, with
\begin{equation}\label{eq:weighted}
 c_\varphi=\tfrac34\int_0^1 s^{-1/2}\varphi^2\,\dd s
             -\int_0^1 s^{3/2}(\varphi')^2\,\dd s>0.
\end{equation}
Indeed $1-s$ gives $2/5$. Multiplying by a cutoff which is zero
up to $\delta$, linear to one by $2\delta$, then one, changes
the expression by $O(\sqrt\delta)$.

For a small length $l$, put $\phi(t)=\varphi(t/l)$ on $[0,l]$
and zero elsewhere. Take tangent variation components
\[
            d_y=\phi',\qquad d_x=-(u_y/u_x)\phi',\qquad d_z=0
\]
on its support, zero elsewhere. Its $L^1$ norm is uniformly bounded.
We first compute the two integrals in \eqref{eq:area} without
imposing $\mathcal L d=0$. The skew integral with $H_0=H_*$
equals $2\sigma\int\phi d_x$ since $\int d_y=0$.
It is
\[
 -2\sigma d_1\int_0^l\sqrt t\,\phi\phi'\,\dd t+O(l)
 =\tfrac34 X_*\sqrt l\int_0^1 s^{-1/2}\varphi^2\,\dd s+O(l).
\]
The radial integral is
$X_*\sqrt l\int_0^1 s^{3/2}(\varphi')^2\,\dd s+O(l)$.
Thus the excess is $X_*\sqrt l\,c_\varphi+O(l)$.

Choose $n+1$ such variations with $l_j=L(\delta/2)^j$,
$0\le j\le n$. Their supports are disjoint. Every cross term
between different supports in the skew integral vanishes because
each integrated vector is along $w$. A unit vector of weights
makes their combination lie in $\ker\mathcal L$. The excess is
now bounded below by $c\sqrt L$ for small $L$, contradicting
\eqref{eq:area} on $[0,L]$. This excludes $B_z\ne0$ and $B_y>0$.

\paragraph{Case 2. $B_z=0$ and $B_y<0$.}
Write $B_y=-\sigma\beta$ with $\beta>0$. In the
fixed two-plane choose $v_1$ with $H_*v_1=B$. Then
$w\cdot v_1=-\beta$. Define $v(t)=w+t v_1$ and $P=r-v\cdot h$.
From \eqref{eq:deficit}, $a-Hv=O(t^{3/2})$. Also
\[
 P\ge(1-|v|)r=(\beta t+O(t^2))r,\qquad
 P'=(u-v)\cdot(a-Hv)-v_1\cdot h .
\]
By \eqref{eq:angest} the last term is $\beta r+O(t^2)$, so
\[
 P'\le (1/t+C)P+C(t^2+t^{3/2}|u-w|).
\]
Since $P/t\to0$ by \eqref{eq:angest}, integrate the inequality
for $e^{-Ct}P/t$ from zero. Cauchy--Schwarz and
\eqref{eq:deficit} give $\int_0^t s^{1/2}|u-w|\,\dd s\le Ct^2$.
Consequently
\begin{equation}\label{eq:quadrat}
        P=O(t^3),\qquad r=O(t^2),\qquad
        r-h_x=O(t^3),\qquad |h_y|+|h_z|=O(t^{5/2}).
\end{equation}

On $[0,L]$ apply Lemma~\ref{lem:angularscale} with $d=\sqrt L$,
$H_0=H_*$ and the fixed splitting. Equations \eqref{eq:hyz}
and \eqref{eq:quadrat} give \eqref{eq:scalehyp}. In rescaled time
$s=t/L$ the measures $(1-u_x)\,\dd s/L$ converge to
$\beta s\,\dd s$, by the formula for $h_y$ and its improved bound.
This contradicts Lemma~\ref{lem:angularscale}. The only remaining
possibility is $B_z=B_y=0$, as required.\hfill$\square$

\subsection{Counting the equations at compatible zeros}
\label{sec:contactcount}

Two counts are useful. The first concerns limits of shrinking
minimizing intervals and will give a separation estimate. The
second applies at each compatible zero itself.

Let $\mathcal R$ consist of the lifted first jets with $h=0$ and
either $H=0$, $a=0$, or \eqref{eq:optimalnecessary}. Let
$\mathcal T_+$ consist of the lifted second jets over $\mathcal R$
satisfying \eqref{eq:sharptest} in the rank-two case. Both sets
are locally semialgebraic, conic in $p$ and relatively closed.
Indeed all relevant formulas are continuous at constant rank,
and at a drop to rank zero boundedness of $w$ implies $a=0$.
Moreover $\mathcal T_+$ lies in $\cB$ for frames and in $\cB_*$
for arbitrary tuples. For $d=0$ we have $|w|=1$. For $d=1$,
differentiating $e^\TT H=0$ at $a=Hw$ gives
\[
      b=L_w(e^\TT a)=e^\TT\big(L_w a-(L_w H)w\big)=0,
\]
since $e\perp w$. Here $e$ denotes the unit kernel vector of
Section~\ref{sec:return}. For $d\ge2$ compatibility suffices.

We claim that in the respective spaces of lifted jets
\begin{equation}\label{eq:optcounts}
 \codim\mathcal R\ge\min(2n,B_k),\qquad
 \codim\mathcal T_+\ge\min(2n,D_k+1).
\end{equation}
Use the notation $r,s,D,C,\Gamma,c_0$ of
Section~\ref{sec:dependent}, so $s$ is the dimension of the
space of relations among all $k+1$ values.

\paragraph{At most one relation.}
For $s\le1$ all alternating forms $\Gamma$ are available after
the $k$ value equations $h=0$. The zero form costs $D_k$ further
equations. For $\rank H=2$ set $d=k-2$. The rank and range
constraints cost $d(d+1)/2$ first-jet equations by \eqref{eq:block}.
The norm costs one more by scaling $a$ at fixed $H$. Thus the
count for $\mathcal R$ is at least $k+d(d+1)/2+1=B_k$.

For $\mathcal T_+$, suppose first that $F_w(q)\ne0$. With the
lower arrays fixed, varying the second derivatives by $T$
changes $L_w a-(L_w H)w$ by \eqref{eq:variation} evaluated on
the perturbation $T(F_w,\cdot)$ of the first derivatives.
The contraction is onto by \eqref{eq:symbol} and so is
\eqref{eq:variation}. Projection onto $w^\perp$ therefore gives
$k-1$ independent second-order equations, for a total of
$B_k+k-1=D_k+1$. If $F_w(q)=0$, then $s=1$, $C$ is injective
and $f_0(q)=-Cw$. Since $\Gamma$ is a free coordinate in the first
derivatives on the open set $s\le1$, this equality fixes $f_0(q)$
for given $C,p,\Gamma$. It costs $n\ge k$ equations in the values
independently of $h=0$.

\paragraph{At least two relations.}
For $s\ge2$ and $r=0$ the values alone cost $n(k+1)\ge2n$. For $r\ge1$, the additional cost in values after $h=0$
is at least $s(c_0-1)+1$. Indeed for $f_0\notin\im C$ the rank of
$C$ is $r-1$ in $\ker p$, costing $s c_0$. For $f_0\in\im C$ the
cost is $(s-1)(c_0-1)+c_0$ including the drift condition.

The available forms have dimension $D_k-\binom{s}{2}$ by
\eqref{eq:reld}. Compatibility gives $\rank\Gamma=\rank H$.
A rank-two form vanishing on $D\times D$ can be written
$\theta\wedge\zeta$ with $\theta\ne0$ annihilating $D$.
Indeed it is decomposable and the two factors have dependent
restrictions to $D$. Choosing the line of $\theta$ takes $r-1$
parameters, then with a fixed representative, $\zeta$ modulo
$\theta$ takes $k$ more. Thus the codimension in the available
forms is at least
\[
 M_0=D_k-\binom{s}{2}-(r-1+k)
     =\tfrac12(r-1)(r+2s-4).
\]
The zero form already costs at least $M_0+1$. For rank two
with $\rank H=2$, the condition $|w|=1$ again costs at least
one more dimension. To verify this, fix an available $H$ and
write $a=Hw$, $w\in\im H$. When $f_0\notin\im C$ there is no
restriction on $w$ from $D\times D$. Otherwise fix $v$ with
$F_v=0$. Then $D=\R(1,v)\oplus(\{0\}\times\ker C)$, and the
remaining restriction is
\[
                 w-v\perp H\ker C .
\]
Since $\ker C$ is isotropic for $H$, its projection to the
nondegenerate two-plane has dimension at most one. Thus $w$
ranges in an affine line or plane before the norm equation.
The unit circle cuts the fiber dimension by at least one.
This dimension subtraction is valid on the whole set by
partitioning according to the fiber dimension. On minor charts
one solves the indicated linear equations, obtaining the affine
fibers with free coordinates. For lines the norm equation then
has at most two roots, and for planes one has a circle.

Combining the estimates gives
\[
 k+s(c_0-1)+1+M_0+1-2n
    =\tfrac12(r-1)(r+2s-6)+(s-2)c_0\ \ge0 .
\]
Indeed the first term on the right vanishes for $r=1$ and
is nonnegative for $r\ge2$. This proves \eqref{eq:optcounts}.

\begin{proof}[Proof of Theorem~\ref{thm:sharpmin}(b)]
Let $C_h=\{t:h(t)=0,\ a(t)\in H(t)\B^k\}$. This is a closed set.
By part (a), $x_2(t)\in\mathcal T_+$ for every $t\in C_h$.
Start with $\mathcal T_+$ at index zero and iterate
\eqref{eq:next}. By Lemma~\ref{lem:visit}, the $j$th incidence
contains the lifted jets of $C_h^{(j)}$. Its codimension is at
least $\min(2n,D_k+1+j)$ by \eqref{eq:optcounts},
Proposition~\ref{prop:drop} and, for arbitrary tuples, assertion
(b) of Section~\ref{sec:dependent}. For $k\ge2n-1$ the initial
count already suffices.

After $J$ steps, projection and avoidance as in
Section~\ref{sec:inc} give $C_h^{(J)}=\varnothing$ on a further
open dense subset. For $B_k\ge2n$ we also impose avoidance of
$\mathcal R$ by \eqref{eq:optcounts}, for use in the next section.
We may take each intersection also for the negated tuple.
Averaging $\dot h$ gives $D_h^{(1)}\subset C_h$, hence
\eqref{eq:sharporder}. If $J=0$ then $C_h=\varnothing$ and
$D_h$ is finite by compactness. Proposition~\ref{prop:simple}
gives the one-sided extensions and the distinct limits at interior
zeros. Between these zeros the control is smooth, proving the
remaining assertions.
\end{proof}

%% file: uniform.tex
\section{Counting all switches uniformly}\label{sec:uniform}

The absence of compatible zeros on a single minimizing trajectory
does not give a uniform bound on the number of its zeros as the
trajectory varies. In particular the lengths of the minimizing
arcs under consideration may tend to zero. We first treat the
case where even the limiting first jets in Lemma~\ref{lem:pairs}
are excluded. We use the open dense sets constructed in the proof
of Theorem~\ref{thm:sharpmin} throughout this section.

\begin{theorem}\label{thm:spacing}
Suppose $k\ge2$ and $B_k\ge2n$. For every compact $Q\subset M$
there exist $\tau>0$ and $C<\infty$ with the following properties.
On any time minimizer, distinct zeros of $h$ with states in $Q$
are at least $\tau$ apart. If the entire minimizer stays in $Q$,
then for every maximizing lift and $0<\epsilon\le1$,
\begin{equation}\label{eq:linear}
       \left|\{t:|h(t)|\le\epsilon |p(t)|\}\right|
           \le C(1+T)\epsilon .
\end{equation}
\end{theorem}

\begin{proof}
For this range of dimensions the lifted first jets avoid
$\mathcal R$ of Section~\ref{sec:contactcount}. If there were
distinct zeros arbitrarily close together with initial states
in $Q$, we could extract a subsequence of the initial lifts
converging after normalization. By the local speed bound the
short arcs would stay in a common chart about the limiting state.
By Lemma~\ref{lem:pairs} the limit would lie in $\mathcal R$.

For the estimate on the measure assume the trajectory stays in
$Q$. By compactness we work in finitely many charts and normalize
the covector at the left end of each short interval. Its norm
then stays between two positive constants independent of the
interval. There exist $l_0,c>0$ such that on every interval
of length $l\le l_0$, either $\min r\ge cl$ or there is a unit
vector $z$ with $z\cdot(a-Hv)\ge c$ throughout for every
$|v|\le1$. Otherwise we could take shrinking intervals with
$\min r/l\to0$ on which no uniform positive separation is possible.
Pass to a limiting initial lift. Incompatibility there would give
uniform separation by continuity. In the compatible case, use
a subinterval from a minimum of $r$ to the farther endpoint,
of length at least $l/2$. The second hypothesis on small values
in Lemma~\ref{lem:pairs} applies, so the limit belongs to
$\mathcal R$, again a contradiction.

In the first case a nonempty sublevel set requires $l\le C\epsilon$.
In the second, $z\cdot h$ increases with speed at least $c$, so
the sublevel set has measure at most $C\epsilon$. Partitioning
into at most $1+T/l_0$ such intervals gives \eqref{eq:linear}.
\end{proof}

The range $B_k<2n\le D_k+1$ calls for a different argument.
On a sequence of short minimizing arcs the distance between
zeros might tend to zero. We bound the number of zeros
on each arc. The following bound also holds in the preceding
range.

\begin{theorem}\label{thm:uniform}
Let $k\ge2$, $D_k+1\ge2n$. For the open dense sets of
Theorem~\ref{thm:sharpmin}, on each compact state region there
is a constant $C$ such that all time minimizers staying there
and all their maximizing lifts satisfy, for $0<\epsilon\le1$,
\begin{equation}\label{eq:nzeros}
 \#D_h\le C(1+T),\qquad
 \left|\{t:|h(t)|\le\epsilon|p(t)|\}\right|
       \le C(1+T)\epsilon^{2/3}.
\end{equation}
\end{theorem}

We prove both estimates by comparing a short interval with a
longer one that starts on it. The short interval gives sufficiently
accurate control of the first jets at the initial point of the long one.
The latter detects the second-jet equations of
\eqref{eq:sharptest} in the limit. We give the sampling details
because the small values are only of size $o(l^{3/2})$ on the
short scale $l$, whereas the required transverse errors in $h$
are $o(l^2)$.

\subsection{A limit test using two small endpoint values}

We isolate the argument on the longer interval. It requires
a first-order approximation to compatibility at its initial time
and small transverse components of $h$ at both ends. We use
the splitting $(w,e,\{w,e\}^\perp)$ with component subscripts
$x,y,z$ as in Section~\ref{sec:cusp}, writing $D=1-u_x$.
The splitting is constant on each interval but may vary along
the sequence.

\begin{lemma}\label{lem:long}
Let minimizing intervals $[0,L]$ shrink to length zero with
$\lambda(0)\to\lambda_*$ in a compact chart, $p_*\ne0$.
Suppose $w,e$ converge to $w_*,e_*$ and there is a skew
matrix $H_0=H(0)+O(L)$ such that in these coordinates
\[
 H_0=\begin{pmatrix}0&-\sigma&0\\ \sigma&0&0\\0&0&S\end{pmatrix},
 \qquad \sigma\to\sigma_*>0 .
\]
Assume
\begin{equation}\label{eq:longdata}
 \begin{gathered}
 \|S\|=o(\sqrt L),\qquad |a(0)-H(0)w|=o(L),\\
 r(0)=o(L^{3/2}),\qquad (r-h_x)(0)=o(L^{5/2}),\\
 |h_y(L)|+|h_z(L)|=o\left(L^2+\int_0^L D\right).
 \end{gathered}
\end{equation}
Then the limiting lifted second jet belongs to $\mathcal T_+$.
\end{lemma}
\begin{proof}
The hypotheses imply \eqref{eq:cuspdata} at $\lambda_*$ with
$w=w_*$ there. At the initial point
$|h_y(0)|+|h_z(0)|=o(L^2)$ by $h_y^2+|h_z|^2\le2r(r-h_x)$.
Since $H(t)=H_0+O(L)$ and $a(t)-H(t)w=O(L)$, we have
$\dot h_y=\sigma D+O(L)$. Integrating and absorbing the small
multiple of $\int_0^L D$ in \eqref{eq:longdata} gives
\begin{equation}\label{eq:longcontrol}
 \int_0^L |u-w|^2=2\int_0^L D=O(L^2),\qquad
 |h_y(L)|+|h_z(L)|=o(L^2).
\end{equation}
Write $B$ for the vector in Section~\ref{sec:cusp} at the
limiting point with the limiting direction $w_*$. We have
\begin{equation}\label{eq:longexpand}
 a(t)-H(t)w=t B+o(L),\qquad
       \dot h=H_0(w-u)+t B+E(t),\qquad
               \int_0^L |E(t)|\,\dd t=o(L^2).
\end{equation}
In fact the initial error is $o(L)$, the lift increment is
$t\cX_{w_*}(\lambda_*)+o(L)$ uniformly by \eqref{eq:longcontrol},
and $(H(t)-H_0)(w-u)$ has $L^1$ norm $O(L^{5/2})$.
The small skew block also contributes only
$o(\sqrt L)\,O(L^{3/2})=o(L^2)$ in $L^1$. Integrating the $y,z$
equations, with components of $B$ taken at the limit, yields
\[
 0=\sigma\int_0^L D+L^2 B_y/2+o(L^2),\qquad
 0=L^2 B_z/2+o(L^2).
\]
Thus $B_z=0$ and $B_y\le0$. Equality $B_y=0$ gives
\eqref{eq:sharptest}.

It remains to exclude $B_y<0$. In the moving leading plane
choose $v_1$ with $H_0 v_1$ equal to the projection of $B$ on
that plane. Then $w\cdot v_1\to-\beta$ for
$\beta=-B_y/\sigma_*>0$. Set $v(t)=w+t v_1$.
Since $B_z=0$ at the limit, \eqref{eq:longexpand} gives
$a-Hv=o(L)$ uniformly. Consider the gap $P=r-v\cdot h$.
We have $P(0)=o(L^{5/2})$ by \eqref{eq:longdata}. Also
\[
 \sup r=O(L^{3/2}),\qquad
 r'=\sigma u_y+O(L)
\]
by integration and \eqref{eq:longcontrol}. Thus
\[
 \begin{aligned}
 P(t)&\ge (\beta+o(1))t\,r(t),\\
 P(t)&=P(0)+\int_0^t\big((u-v)\cdot(a-Hv)-v_1\cdot h\big)
             =\beta\int_0^t r+o(L^{5/2})
 \end{aligned}
\]
uniformly. In the second line use
$\int|u-v|=O(L^{3/2})$ and
$\int r|u-w|=O(L^3)$.

The functions $R_L(s)=r(Ls)/L^{3/2}$ are uniformly bounded
and equicontinuous since their derivatives are bounded in $L^2$
by \eqref{eq:longcontrol}. Any uniform subsequential limit $R$
has $R(0)=0$ and satisfies $sR(s)\le\int_0^s R$. The average
$s^{-1}\int_0^s R$ is nonincreasing with limit zero at zero.
Nonnegativity gives $R=0$. Hence
\[
      \sup r=o(L^{3/2}),\qquad
      \sup P=o(L^{5/2}),\qquad
      \sup |h_y|=o(L^2).
\]
For the last bound use $r-h_x=P+t v_1\cdot h$ and
$h_y^2\le2r(r-h_x)$. By the integrated $y$ equation in
\eqref{eq:longexpand}, the measures $D\,\dd s/L$ in rescaled time
converge to $\beta s\,\dd s$. This contradicts Lemma~\ref{lem:angularscale} with $d=\sqrt L$.
Indeed \eqref{eq:longdata} gives $\|S\|=o(d)$, and from
$H(t)=H_0+O(L)$, $a(t)=\sigma e+O(L)$ we have
$\dot h_x=\sigma u_y+O(L)$, $\dot h_y=\sigma D+O(L)$ and
$\dot r=\sigma u_y+O(L)$.
\end{proof}

\subsection{Sampling at small values}

The task is now to find intervals satisfying \eqref{eq:longdata}.
We first show how to choose endpoints with small transverse
components. In the proof of Theorem~\ref{thm:uniform} all limits
are taken along sequences, passing to subsequences when needed.

Fix a unit vector $w$ and write $D=1-u\cdot w$.
For any anchor time $a$ define
\[
               J_a(t)=\mu^2+\left|\int_a^t D\right|
\]
with a parameter $\mu>0$. On either side of $a$,
\begin{equation}\label{eq:sampling}
           \int D(t)/J_a(t)^2\,\dd t\le1/\mu^2
\end{equation}
by differentiation. Hence in a sequence with $e_0=o(\mu^{3/2})$
one can discard a time set of measure $o(\mu)$ so that
\begin{equation}\label{eq:goodend}
             e_0\sqrt{D(t)}=o(1) J_a(t)
\end{equation}
uniformly elsewhere. Indeed the measure for which the ratio
exceeds $\delta>0$ is bounded by $2e_0^2/(\delta^2\mu^2)$, and
$\delta$ may tend to zero sufficiently slowly. We may discard
null sets to use $h=ru$ and $|u|=1$ as well. At a remaining
time with $|h|\le e_0$, the orthogonal component of $h$ to $w$
has length at most $e_0\sqrt{2D(t)}$.

\subsection{Choosing the short interval}

We argue by contradiction. Suppose either bound in \eqref{eq:nzeros} fails. Partitioning
time into intervals of a fixed small length shows that we can
find a sequence of closed intervals with lengths tending to zero
on which, respectively,
\begin{enumerate}[label=(\roman*)]
\item the numbers of zeros tend to infinity, or
\item the closed sets $A=\{t:|h|\le\epsilon |p|\}$ within the
intervals have measure $m$ with $\epsilon=o(m^{3/2})$.
\end{enumerate}
Indeed a uniform bound on all intervals of any one sufficiently
small length or shorter would suffice. In case (i), take a
closest pair of zeros and a farther zero at a distance much
larger than the pair's separation, for example the farther
extreme zero from the first of the pair. This is possible since
the minimum gap is at most the diameter divided by the number of
gaps. Use the pair as the short interval, and call its first
endpoint the anchor.

In case (ii), take the interval between the first and third
time quartiles of $A$ for its restricted Lebesgue measure, of
length $L_0\ge m/2$. Divide it into $N$ equal closed cells where
$N\to\infty$ slowly enough that $\epsilon=o((m/N)^{3/2})$.
Some cell contains hits of measure $\mu\ge m/(2N)$. Use their
time median as anchor. We can reserve a set of hits of measure
$m/4$ in the outer quartile on the side farther from the
midpoint of this cell. All of these reserved times are at
distance at least $L_0/3$ from the cell for large $N$.

Normalize the covector at the anchor. After extraction use a
single compact chart about the limiting lifted point $\lambda_*$,
with nonzero limiting covector. Throughout the shrinking
intervals the data converge there. In (ii) we have $|h|\le
e_0=C_0\epsilon$ at all hits, since the covectors are uniformly
bounded. Apply Lemma~\ref{lem:pairs} to the short pair in (i)
or to the first and last hits of the selected cell in (ii), whose gap
is at least $\mu$. As the tuple avoids $\mathcal T_+$, the
zero-form case is excluded. Thus the limit satisfies
\eqref{eq:cuspdata}.

For each member of the sequence use the leading invariant
two-plane of $H$ at the anchor. It is well defined for large
indices by the spectral gap and converges to $\im H_*$.
Choose the unit vector $e$ in the direction of the projection
of $a$ there, and $w$ in the plane with $H w=\sigma e$ for
$\sigma=\|H\|_{\rm op}$ at the anchor. Use the subscripts
$x,y,z$ of Section~\ref{sec:cusp} for this fixed splitting on
the interval. At the anchor we have
\begin{equation}\label{eq:anchor}
 H_0=\begin{pmatrix}0&-\sigma&0\\ \sigma&0&0\\0&0&S\end{pmatrix},
 \qquad a_0=(0,\sigma\tau,a_{0,z}),\qquad
 \sigma\to\sigma_*>0,\quad\tau\to1,\quad S\to0 .
\end{equation}
The frames $w,e$ tend to the directions of \eqref{eq:cuspdata}.
All quantities on the kernel side may be read as projections
in the ambient Euclidean space.

In (ii) apply \eqref{eq:goodend} with this $w$, this anchor and
the mass $\mu$ of the selected cell. Choose a remaining hit in
each of the first and last quartiles of its hits. Take these as
ends of the short interval. The interval contains the anchor and
hits of measure at least $\mu/2$, and has length $l\ge\mu/2$.
In (i) write $l$ for the pair gap. For both cases put
\[
             d^2=\frac1l\int_{\rm short} D,\qquad D=1-u_x .
\]
By the sampling estimate the transverse endpoint errors satisfy
\begin{equation}\label{eq:shortend}
               |h_y|+|h_z|=o\big(l^2+l d^2\big)
\end{equation}
at both ends. In (i) they are zero. Applying
Lemma~\ref{lem:pairs} on this interval gives $d\to0$.
We have
\begin{equation}\label{eq:smallS}
                    \|S\|=O(\sqrt l).
\end{equation}
In (i) use \eqref{eq:shortstats}. In (ii) use
\eqref{eq:smallblock} since $l+e_0/\mu=O(\sqrt l)$.

\subsection{Mean-square deviation on the short interval}

Averaging $\dot h=a-Hu$ at the short scale and using
\eqref{eq:shortend}, we have
\begin{equation}\label{eq:avgshort}
 \tau=1-d^2+O(l)+o(d^2),\qquad
 |a_{0,z}|\le C\|S\|d+O(l)+o(d^2).
\end{equation}
Indeed the coefficients vary by $O(l)$ and
$\int_{\rm short}|u-w|^2=2ld^2$. We claim
\begin{equation}\label{eq:defsmall}
                     d=O(\sqrt l).
\end{equation}
Suppose along a subsequence $d/\sqrt l\to\infty$.
Then $\|S\|=o(d)$, $1-\tau\sim d^2$ and $a_{0,z}=o(d^2)$.
Put $v=\tau w$, $P=r-v\cdot h$. On the short interval
\[
 |a-Hv|=o(d^2),\qquad
 \int |P'|\le\int |u-v|\,|a-Hv|=o(ld^3).
\]
At some point $P=o(ld^3)$. This is immediate in (i). In (ii)
some hit within the interval has $D\le Cld^2/\mu$ by its hit
measure, so there
\[
 P=r(1-\tau+\tau D)\le C e_0 ld^2/\mu=o(ld^3)
\]
since $e_0/\mu=o(\sqrt\mu)=o(d)$. Thus $P=o(ld^3)$ throughout.
It follows that $r=o(ld)$ and $|h_y|=o(ld^2)$, the latter from
$h_y^2\le2r(r-h_x)$ with $r-h_x\le P/\tau$.

We can now apply Lemma~\ref{lem:angularscale} at length $l$
and parameter $d$. The component equations give
$\dot h_x=\sigma u_y+O(l)$,
$\dot h_y=\sigma D-\sigma d^2+o(d^2)$ and
$\dot r=\sigma u_y+O(d^2)$ by \eqref{eq:anchor}--\eqref{eq:avgshort}.
The estimate on $h_y$ therefore gives convergence of the measures
$D\,\dd s/d^2$ to $\dd s$ on rescaling the interval to $[0,1]$,
by integration from the left endpoint to any time. This
contradicts the lemma and proves \eqref{eq:defsmall}.
In particular
\begin{equation}\label{eq:anchoraccuracy}
                      |a_0-H_0 w|=O(l).
\end{equation}

\subsection{Application to the longer interval}

We choose the ends of a longer interval so that
Lemma~\ref{lem:long} applies. Figure~\ref{fig:scales} shows
the choices in case~(ii).

In (i) take the anchor as initial point of the long interval,
and the farther zero as the other endpoint. In (ii) choose as
initial point a hit on the short interval with $D\le C l^2/\mu$,
available by \eqref{eq:defsmall}. Its data satisfy
\begin{equation}\label{eq:longstart}
 r=o(l^{3/2}),\qquad r-h_x=o(l^{5/2}),\qquad
                  |h_y|+|h_z|=o(l^2).
\end{equation}
Indeed $rD\le C e_0 l^2/\mu=o(l^{5/2})$. These bounds are
automatic in (i). Translate this initial point to zero.
Take the time direction toward the farther zero or reserved hits,
reversing if necessary after taking a fixed side on a subsequence.
The reversal changes $e$ to $-e$ and keeps $w,D$ and all
the estimates just obtained. All limiting data below are in this
orientation.

In (ii), apply \eqref{eq:goodend} again with anchor now zero
and mass parameter $m/4$ to choose a reserved hit as the far end.
Denote the resulting long interval by $[0,L]$ in both cases. Then
$l=o(L)$, $L\to0$, and
\[
          |h_y(L)|+|h_z(L)|=o(1)\left(L^2+\int_0^L D\right).
\]
In (ii) this uses $L\ge L_0/3\ge m/6$. In (i) it follows from
the endpoint zero.

\input{scales}

The initial time differs from the first anchor by at most $l$.
Hence $H_0=H(0)+O(l)$ and $|a(0)-H(0)w|=O(l)$ by
\eqref{eq:anchoraccuracy}. Also $\|S\|=O(\sqrt l)$ by
\eqref{eq:smallS}. In view of $l=o(L)$, \eqref{eq:longstart}
and the far endpoint estimate give all of \eqref{eq:longdata}.
Lemma~\ref{lem:long} contradicts avoidance of $\mathcal T_+$.
This excludes both sequences. Partitioning as at the start of
the contradiction argument proves Theorem~\ref{thm:uniform}.
\hfill$\square$

%% file: scales.tex
% Two intervals on a common oriented time axis. Horizontal positions
% are schematic. Only the marked endpoints and the new origin need be hits.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    origin/.style={rectangle,fill=teal,rotate=45,inner sep=0pt,minimum size=5.5pt}]
  \coordinate (leftend) at (0,1);
  \coordinate (anchor) at (1.2,1);
  \coordinate (hit) at (3.3,1);
  \coordinate (rightend) at (4.3,1);
  \coordinate (start) at (3.3,0);
  \coordinate (farend) at (12.6,0);
  \draw[black!70,densely dashed,line width=.6pt] (hit)--(start);
  \draw[navy,line width=1.2pt] (leftend)--(rightend);
  \draw[teal,line width=1.2pt] (start)--(farend);
  \foreach \pt in {leftend,rightend,farend}
    \fill (\pt) circle[radius=2.1pt];
  \draw[fill=white,line width=.85pt] (anchor) circle[radius=2.6pt];
  \node[origin] at (hit) {};
  \node[origin] at (start) {};
  \node[above=3pt] at (anchor) {first anchor};
  \node[above right=2pt] at (hit) {hit with $D\le Cl^2/\mu$};
  \node[below=3pt] at (1.65,1) {length $l$};
  \node[below=3pt] at (start) {$0$};
  \node[above=1pt] at (7.95,0) {length $L$};
  \node[below left=1pt] at (farend) {reserved hit at $L$};
  \draw[-{Stealth[length=2mm]},line width=.65pt]
     (10.3,1.1)--(12.6,1.1) node[midway,above] {oriented time};
\end{tikzpicture}

\begin{minipage}{.94\linewidth}
\small
The dots mark the two short-interval endpoints and the far hit.
The diamonds mark a single hit, taken as time $0$.
After orienting time toward the far hit, the first anchor can
lie on either side of $0$ or at $0$.
Its distance from $0$ is at most $l$, and $l/L\le3/N\to0$
since $l\le L_0/N$ and $L\ge L_0/3$.
In Lemma~\ref{lem:threelevels} the anchor itself serves as $0$
and the far end is an endpoint of the outer excursion.
\end{minipage}
\caption{The two intervals in case~\textup{(ii)}, shown schematically.}
\label{fig:scales}
\end{figure}

%% file: variation.tex
\section{Uniform total variation in the finiteness range}
\label{sec:variation}

To control the turning between successive jumps we estimate
$r^2|\dot u|$ on intervals where $r$ is small. The sublevel
bound of Theorem~\ref{thm:uniform} controls the lengths of these
intervals. Lemma~\ref{lem:long} will limit how often $r$ can
rise and fall at widely separated heights.

\begin{theorem}\label{thm:variation}
For $k\ge2$ and $\binom{k+1}{2}+1\ge2n$, on the same open dense
sets as Theorem~\ref{thm:uniform}, for every compact state region
there is a constant $C$ such that every time minimizer staying
there has a representative with
\begin{equation}\label{eq:varfull}
                   \operatorname{Var}_{[0,T]}u\le C(1+T).
\end{equation}
For every $1\le p_*<\infty$,
\[
 \int_0^{T-\ell}\abs{u(t+\ell)-u(t)}^{p_*}\,\dd t
       \le 2^{p_*-1} C(1+T)\ell,\qquad 0<\ell<T .
\]
Consequently $u\in W^{s,p_*}([0,T])$ for $0<s<1/p_*$.
\end{theorem}

Work on short closed time intervals in one chart, with covector
length bounded above and below after a fixed normalization on
each chart interval. Use the same scaling throughout when taking
subintervals. Recall $X$ of Section~\ref{sec:spacing}. Define
\[
            F=r|X|=r^2|\dot u|\quad(r>0),\qquad F=0\quad(r=0).
\]
For a closed interval $I$ of positive length use the notation
\[
            L=|I|,\qquad M=\max_I r,\qquad V=M/L .
\]
Here $M>0$ by Theorem~\ref{thm:min}. We use the estimates
\begin{equation}\label{eq:fv}
       L\le C M^{2/3},\qquad L\le C V^2,\qquad
       \operatorname{osc}_I F\le C LM .
\end{equation}
The first two are equivalent and follow from \eqref{eq:nzeros}
applied on the subarc, since $|p|$ is bounded below. For large $M$
use $L\le1$. The last follows from \eqref{eq:angcancel} by
continuity across the finitely many zeros.

\subsection{A bound on the angular velocity}

When $V$ is small we improve the elementary bound $F\le Cr$.
We need a local version of this improvement at a smaller peak
inside $I$.

\begin{lemma}\label{lem:fbound}
Uniformly on these intervals,
\begin{equation}\label{eq:fup}
               \sup_I F\le C M V^2 .
\end{equation}
At any positive interior local maximum of $r$ of value $m$,
one also has $F\le C m V^2$ at that point.
\end{lemma}

\begin{proof}
The assertion for $V$ bounded away from zero holds by $F\le Cr$.
Take a sequence with $V\to0$ and normalize as above. On a
subsequence the lifts at an arbitrarily chosen anchor in $I$
converge to a limit $\lambda_*$, and $L\to0$ by \eqref{eq:fv}.
Since $M=o(L)$, the limit satisfies \eqref{eq:cuspdata} by
Lemma~\ref{lem:pairs} and avoidance of $\mathcal T_+$.
Use the moving splitting \eqref{eq:anchor} at that anchor and write
\[
 D=1-u_x,\quad d^2=\frac1L\int_I D,\quad
 b=|1-\tau|+|a_{0,z}|,\quad P^2=d^2+b+V^2 .
\]
Here $P$ denotes the positive square root. We have $d\to0$ and
$\|S\|\le C(L+V)\le C'V$ by \eqref{eq:smallblock} on the whole
interval.

Compare $X$ with the angular field of \eqref{eq:frozenang} for
the leading plane alone, with $a=\sigma e$ and zero small block.
The difference in norm is at most
$C(b+L+\|S\|\sqrt D)$ since $|u_z|^2\le2D$. Absorbing a small
multiple of $D$ gives
\begin{equation}\label{eq:fD}
 F\le Cr(D+b+V^2),\qquad
 rD\le C\big(F+r(b+V^2)\big)
\end{equation}
a.e. Average the first bound and use the oscillation estimate
in \eqref{eq:fv}. Then the second bound gives
\begin{equation}\label{eq:prelim}
 \sup_I F\le CMP^2,\qquad
 r-h_x\le CMP^2,\qquad
 |h_y|+|h_z|\le C\sqrt{Mr}\,P
\end{equation}
everywhere by continuity. Integrating $\dot h_y,\dot h_z$ and
using $\|S\|\le CV$ gives
\[
   |1-\tau-d^2|\le C(VP+L),\qquad
   |a_{0,z}|\le C(VP+Vd+L).
\]
Indeed the endpoint displacements divided by $L$ are $O(VP)$.
Consequently $P^2\le C(d^2+VP+V^2)$ and $P\le C'(d+V)$.

If $d/V$ were unbounded, take a subsequence with $V=o(d)$.
Now $r\le M=o(Ld)$, $|h_y|\le CMP=o(Ld^2)$,
$1-\tau=d^2+o(d^2)$, $|a_{0,z}|=o(d^2)$,
$\|S\|=o(d)$ and $L=o(d^2)$. Thus \eqref{eq:scalehyp}
holds, with $\dot h_y=\sigma(D-d^2)+o(d^2)$.
This last equation gives convergence of $D\,\dd s/d^2$
in rescaled time to Lebesgue measure. Lemma~\ref{lem:angularscale}
excludes this. We have proved, in this splitting,
\begin{equation}\label{eq:controlf}
    P=O(V),\qquad b=O(V^2),\qquad
    r-h_x\le CM V^2,\qquad |h_y|+|h_z|\le C\sqrt{Mr}\,V ,
\end{equation}
as well as \eqref{eq:fup}.

At a positive local maximum of value $m$, the trajectory is
smooth nearby. Using $(r^2)'=2h\cdot a$ we get
\[
             0\ge (r^2)''/2=(a-Hu)\cdot a+h\cdot\dot a .
\]
With \eqref{eq:anchor} and $b=O(V^2)$ the first term is
$\sigma^2 D+O(V^2)$. Indeed the leading plane contributes
$\sigma^2\tau(\tau-u_x)$ at the anchor coefficients, and the
complement contributes at most $C|a_{0,z}|$. Changes of the
coefficients cost $O(L)$. The last term is $O(m)=O(V^2)$ since
$m\le LV$ and $L\le CV^2$. Thus $D\le CV^2$ there, and
\eqref{eq:fD} gives the asserted $F\le C m V^2$.
All bounds are uniform. Otherwise the same subsequence argument
applied to intervals with diverging ratios would contradict the
bounds just proved.
\end{proof}

\subsection{Excursions at different heights}

Call $I$ an excursion of factor $Q\ge4$ if both endpoint values
of $r$ are at most $M/Q$. On any sufficiently short such interval
\begin{equation}\label{eq:flow}
                     \sup_I F\ge c M V^2
\end{equation}
with $c>0$ independent of $Q$. Indeed, in the component of
$r>M/2$ through a maximum, there are points with
$r'\ge V/2$ and with $r'\le -V/2$ by the mean value theorem.
Throughout this component $r'=a\cdot u$, and
$|\dot u|\le4\sup_I F/M^2$. Consequently
$V\le CL+C L\sup_I F/M^2$. Here $L/V\le C\sqrt L$ by
\eqref{eq:fv}, proving \eqref{eq:flow}.

\begin{lemma}\label{lem:threelevels}
There exist $Q\ge4$ and $L_*>0$ such that on a time interval
of length at most $L_*$ there are no three nested excursions
$I_1\subset I_2\subset I_3$ of factor $Q$ with
$M_1\le M_2/Q$, $M_2\le M_3/Q$, using subscripts for their
respective maxima.
\end{lemma}
\begin{proof}
Otherwise take shrinking intervals and such triples with
$Q\to\infty$. For $i=2,3$ the preceding smaller maximum is an
interior local maximum inside $I_i$. Lemma~\ref{lem:fbound} bounds
$F$ there by $C M_{i-1} V_i^2$. On the other hand \eqref{eq:flow}
gives a point in $I_i$ with $F\ge c M_i V_i^2$.
The oscillation in \eqref{eq:fv} therefore implies
\[
 V_i^2\le C L_i,\qquad
 c L_i^{3/2}\le M_i\le C L_i^{3/2},\qquad i=2,3 .
\]
In particular $L_2=o(L_3)$.

Use the same anchor in $I_2$ for both splittings in
\eqref{eq:controlf}. Put $l=L_2$.
At the anchor, by the estimates on $I_2$,
\[
 \|S\|\le C\sqrt l,\quad |a_0-H_0 w|\le Cl,\quad
 r\le C l^{3/2},\quad r-h_x\le C l^{5/2},\quad
 |h_y|+|h_z|\le C l^2 .
\]
Use the interval from this point to the farther endpoint of $I_3$
and orient it forward. Its length $L$ is comparable to $L_3$,
with $l=o(L)$. The estimates on $I_2$ give an initial
$r=o(L^{3/2})$, $r-h_x=o(L^{5/2})$ and transverse components
$o(L^2)$. At the far endpoint $r\le M_3/Q$, so
\eqref{eq:controlf} on $I_3$ gives
$|h_y|+|h_z|\le C M_3 V_3/\sqrt Q=o(L^2)$.
After extraction the lifts at the anchor converge with nonzero
covector, and the orthonormal pairs also converge, reversing
the sign of $e$ when we reverse time. Thus \eqref{eq:longdata}
holds. Lemma~\ref{lem:long} contradicts avoidance of
$\mathcal T_+$.
\end{proof}

\subsection{A finite partition and a summable estimate}

We first bound the number of disjoint excursions. By cutting
the interval at a bounded number of points we can then estimate
the variation on each piece by summing over the dyadic ranges of $r$.

\begin{proof}[Proof of Theorem~\ref{thm:variation}]
Fix the factor $Q$ of Lemma~\ref{lem:threelevels} and restrict to
intervals sufficiently short for that lemma and \eqref{eq:flow}.
The closed hull of any nonempty finite collection
of such excursions is again one, since the endpoint values can
only decrease relative to the new maximum. If a subexcursion
of height $m$ and length $l$ lies in a hull of height $M$ and
length $L$, then \eqref{eq:flow} and \eqref{eq:fup} give
\[
                    c\,m^3/l^2\le C\,M^3/L^2 .
\]
Thus a subexcursion of height at least $M/Q$ has length at least
$c_1 Q^{-3/2}L$. Choose an integer $N>Q^{3/2}/c_1$.
If there were $N^2$ disjoint excursions, group them in time
order into $N$ groups of $N$. Of the disjoint group hulls one
has height less than $1/Q$ times that of the full hull.
Within this group some member has height less than $1/Q$
times that of its group hull. This contradicts
Lemma~\ref{lem:threelevels}.

There is consequently a set of at most $N^2$ points meeting
every closed excursion on the short interval. For any finite
collection, choose the earliest right endpoint, discard intervals
containing it, and repeat. The chosen intervals are pairwise
disjoint. For all excursions at once, use the finite intersection
property on the compact product of $N^2$ copies of the short
interval. Meeting a fixed closed interval is a closed condition
on the list of points.

Cut at these points. On the closure of each remaining piece,
for $a\le t\le b$ in it we have
\begin{equation}\label{eq:quasi}
                   r(t)\le Q\max(r(a),r(b)).
\end{equation}
A strict violation would give a closed excursion strictly inside
the piece, moving the ends inward slightly if necessary. Choose
a point of minimum value $m$ in the piece and work on each side
of it. For a dyadic value $q=2^j$ with $j\in\mathbb Z$, consider
the times on this side with $q\le r<2q$. If there are any, let
$I$ run from the minimum to the farthest point on that side with
$r\le2q$. It contains all the times under consideration.
Omit zero-length intervals in this integral estimate. Write
$L=|I|$. We have $M\le 2Qq$ by \eqref{eq:quasi}, and
$L\le C q^{2/3}$ by \eqref{eq:fv}. Also $F$ at the minimum is
at most $Cm$. Therefore
\[
 \sup_I F\le C\min(q^3/L^2,\ m+Lq)
\]
by \eqref{eq:fup} and the oscillation bound in \eqref{eq:fv}.
The variation integral on the selected times is at most
\[
 \frac{L}{q^2}\sup_I F
 \le C\min\left(\frac qL,\frac{mL}{q^2}+\frac{L^2}q\right)
 \le C'\left(\sqrt{m/q}+q^{1/3}\right).
\]
For the last inequality use the geometric mean for the first
two alternatives and $L^2/q\le C q^{1/3}$. This sums uniformly
over the dyadic values, since $q>m/2$ and $q$ is bounded above
by the compact-region bound on $r$. When $m=0$ the first term
vanishes identically.

The integral of $|\dot u|$ over $r>0$ is thus uniformly bounded
on every short interval. There are uniformly finitely many
jumps there by Theorem~\ref{thm:uniform}, and each contributes
at most two to the variation. Choosing the right limit at interior
jumps and the interior limits at the ends gives \eqref{eq:varfull}
after summing the short intervals. Finally
$\int_0^{T-\ell}|u(t+\ell)-u(t)|\,\dd t\le\ell\operatorname{Var}u$
by integration against the variation measure. Since $|u|\le1$,
we obtain the stated bound for every $p_*\ge1$. Integration
against $\ell^{-1-sp_*}\,\dd\ell$ gives a finite fractional
Sobolev seminorm for $sp_*<1$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:minimum}]
\textbf{(a)} Intersect the finitely many open dense sets used in
Theorems~\ref{thm:min}, \ref{thm:optimalrank} and~\ref{thm:sharpmin}
in the respective spaces. These give uniqueness and saturation
of the control, uniqueness of the covector ray on each subarc,
and \eqref{eq:sharporder} for each lift.

\textbf{(b)} If $D_k+1\ge2n$, Theorem~\ref{thm:sharpmin}(b)
and Proposition~\ref{prop:simple} identify every interior zero
as a jump and give smooth extensions up to the endpoints.
Off the zeros the maximizing feedback is smooth, so there
are no further jumps. Adding \eqref{eq:nzeros} and
\eqref{eq:varfull} gives the stated uniform bound.
\end{proof}

%% file: sharpness.tex
\section{Sharp sublevel estimates in the frame space}
\label{sec:sharpness}

For frames, the two explicit exponents in
Theorems~\ref{thm:spacing} and~\ref{thm:uniform} are sharp as
generic bounds. The following examples also limit the possible
exponents in the remaining range. They use strict time minimizers
and allow open perturbations of all fields.

\begin{theorem}\label{thm:sharpness}
Let $2\le k<n$ and use the frame space on $\R^n$. Put
\[
 \alpha=\begin{cases}
       1   & B_k\ge2n,\\
       2/3 & B_k<2n\le D_k+1,\\
       1/2 & D_k+1<2n .
 \end{cases}
\]
There is a nonempty relatively open set of frames with the
following property. For each frame in it there are $c,C>0$,
a compact state region and, for all sufficiently small
$\epsilon>0$, a time minimizer of duration $c\epsilon^\alpha$
in that region with a maximizing lift satisfying throughout
\begin{equation}\label{eq:lowerex}
       C^{-1}\epsilon\le |h|/|p|\le C\epsilon .
\end{equation}
In the first range every frame has this property. In each range
the estimate
\[
 \left|\{t:|h(t)|\le\epsilon|p(t)|\}\right|
          \le C'(1+T)\epsilon^\gamma,\qquad 0<\epsilon\le1 ,
\]
uniform over minimizing arcs in each compact region, fails on
this open set for every $\gamma>\alpha$.
\end{theorem}

Thus no higher exponent can hold on a dense subset of frames.
When $D_k+1<2n$ the example gives only a restriction on possible
exponents. In that range Appendix~\ref{sec:minquant} proves a
power estimate, leaving a gap to the exponent $1/2$.

\subsection{A short minimizing arc at a prescribed covector}

At a point $q_*$ choose $p_*$ with $h_*=0$ and $p_*(f_0)>0$,
possible by independence. Write $\lambda_*=(q_*,p_*)$.
For $\alpha=1$ choose any unit $w$. For $\alpha=2/3$
assume \eqref{eq:cuspdata} and use its $w$. For $\alpha=1/2$
assume in addition $B\in\R w$ as in \eqref{eq:sharptest}.
We first establish \eqref{eq:lowerex} under these respective
point conditions.

We take $q(0)=q_*$ and $p(0)=p_*+O(\epsilon)$ with
$h(0)=\epsilon w$, possible by independence of the controlled
columns. We solve the smooth maximizing equations off $h=0$. We claim that up to $T=c\epsilon^\alpha$
with $c>0$ sufficiently small we have
\begin{equation}\label{eq:duration}
 \tfrac12\epsilon\le r\le 2\epsilon,\qquad
 \Delta=\sup_{[0,T]}|u-w|\le
 \begin{cases}
 2 &\alpha=1,\\
 C(T+T^2/\epsilon)&\alpha=2/3,\\
 CT&\alpha=1/2 .
 \end{cases}
\end{equation}
All constants apart from $c$ can be taken independent of sufficiently
small $c,\epsilon$. The first case follows from the uniform Lipschitz
bound on $h$. In the other two cases
\[
 |\dot r|\le C(\epsilon+t+|u-w|),\qquad
 |X|\le C(\epsilon+t+|u-w|^2)
\]
by $a_*\perp w$ and \eqref{eq:frozenang}.
For $\alpha=1/2$ we have the stronger bound
\begin{equation}\label{eq:betterX}
 |X(t)|\le C\left(\epsilon+t^2+|u(t)-w|^2+
                               \int_0^t |u-w|\right).
\end{equation}
Indeed at $\lambda_*,u=w$ the derivative in $\lambda$ of the
angular field along $\cX_w$ is $B-(B\cdot w)w=0$.
The lift increment from $\lambda_*$ is
$t\cX_w(\lambda_*)+O(\epsilon+t^2+\int_0^t|u-w|)$.
Use Taylor expansion in the lift, bounding the mixed term by
$C(t^2+|u-w|^2)$.

Set $b=T+T^2/\epsilon$ in the second case, $b=T$
in the third. While $r$ stays in the indicated range and
$|u-w|\le K b$, integrate $|\dot u|=|X|/r$. For $\alpha=2/3$
the result is bounded by $C b+C K^2 T b^2/\epsilon$.
For $\alpha=1/2$ it is bounded by
$C T+C(1+K+K^2)T^3/\epsilon$ by \eqref{eq:betterX}.
Choose $K$ large, then $c$ small. The bounds are strictly below
$K b$, since $Tb/\epsilon$ is small in each case.
Also $|r-\epsilon|\le C T(\epsilon+T+K b)<\epsilon/2$.
A first-exit argument proves \eqref{eq:duration}, as bounded
state and covector speeds keep the solution in a compact chart.
This yields \eqref{eq:lowerex} for that arc.

\paragraph{Comparison with all competitors.}
In a common chart let $C_*$ be the matrix of the controlled
columns at $q_*$. Suppose a competitor $v$ hits $q(T)$ at time
$0\le T'\le T$. All competitors stay in the chart up to this
time by the local speed bound for small $T$. Put
\[
 z=v-u,\qquad m=\int_0^{T'} z,\qquad
 d=\int_0^{T'} |z|,\qquad b'=T-T'.
\]
Use moving coordinates for the chosen reference from $q_*$.
The competitor displacement at $T'$ is
$C_* m+O(Td)$ by the integral equation. The required displacement
is
\begin{equation}\label{eq:competitor}
 \phi_{T'}^{-1}(q(T))-q_*
   =b'f_0(q_*)+C_*\int_{T'}^T u+O(Tb').
\end{equation}
This follows by integrating the reference velocity after $T'$
and using $\dd\phi_{T'}^{-1}=I+O(T)$ in the chart.
Independence of the frame gives
$b'+|m-\int_{T'}^T u|\le C T(d+b')$. Absorbing the last term,
\begin{equation}\label{eq:competitormean}
                         |m|+b'\le CT d .
\end{equation}
The displacement \eqref{eq:competitor} paired with $p(0)$ is
at least $c_0 b'$ for some $c_0>0$ by $p_*(f_0)>0$ and
$h(0)=\epsilon w$.

On the other hand expansion of the actual displacement paired
with $p(0)$ gives
\begin{equation}\label{eq:competitorcost}
 \int_0^{T'} h\cdot z+
 \tfrac12\int_{s<t} z(s)^\TT H(0) z(t)\,\dd s\,\dd t+
                       O(T d^2+|m|^2).
\end{equation}
Indeed the remainder after two iterations is $O(d^3)$ by bounded
spatial derivatives, and $d\le2T$. Freeze only the quadratic term
at time zero, costing $O(Td^2)$. Its symmetric part depends
quadratically on $m$ as in \eqref{eq:area}. These estimates use
no derivatives of either control. Since $u$ is unit and $|v|\le1$,
the first term is at most $-(\epsilon/4)\int_0^{T'}|z|^2$.

For $\alpha=1$ the remaining terms cost at most
$C d^2\le C T\int_0^{T'} |z|^2$. For the other cases $H_*$
vanishes as a form on $w^\perp$, and $H(0)-H_*=O(\epsilon)$.
The longitudinal component has the additional bound
\[
 \int_0^{T'} |w\cdot z|
 \le-\int_0^{T'} u\cdot z+\Delta d
 \le |m|+2\Delta d\le C(T+\Delta)d.
\]
This uses $u\cdot z\le0$ pointwise. Thus the terms after the
first in \eqref{eq:competitorcost} are bounded by
\[
              C(T+\Delta+\epsilon)T\int_0^{T'} |z|^2 .
\]
For $\alpha=2/3$ this coefficient is
$O(T^2+T^3/\epsilon+\epsilon T)$, and for $\alpha=1/2$ it is
$O(T^2+\epsilon T)$. Thus in all three cases, by decreasing $c$
if necessary, we can bound the terms after the first by
$(\epsilon/8)\int_0^{T'}|z|^2$. We get
\[
 0\le c_0 b'\le -(\epsilon/8)\int_0^{T'}|z|^2 .
\]
Consequently $T'=T$ and $z=0$ a.e., proving strict optimality.

\subsection{Persistence of the point conditions}

We verify existence on open families. In local coordinates on
$\R^n$ write the first $k+1$ coordinate vectors as
$E_0,E_1,\ldots,E_k$ and the $l=n-k-1$ extra ones as $Z_a$.
Use the origin, the values $f_i(0)=E_i$ and $p_*=\dd x_0$.
Take the first derivatives so that $H_*e_1=e_2$,
$H_* e_2=-e_1$ with all other columns zero, and $a_*=e_2$,
writing $e_i$ for the control basis. These assignments are possible
by the first-derivative surjectivity of Section~\ref{sec:inc},
using only the $\dd x_0$ components of the derivatives. Thus
$w=e_1$. In the following assignments use the constant coordinate
basis $W=E_0+E_1,E_1,\ldots,E_k,Z_1,\ldots,Z_l$ and the corresponding
fields $g_W=f_0+f_1$, $g_{E_j}=f_j$ for $j\ge1$. We write
$\Gamma(A,B)=p([g_A,g_B])$ for pairs of these first $k+1$
directions.

Fix $p(E_0)=1$ and solve $h=0$ for $p(E_i)$, $1\le i\le k$.
This leaves $n+l=2n-k-1$ coordinates, namely $q$ and $p(Z_a)$.
We need the equations for the remaining point conditions to have
independent differentials in these coordinates for a single
fixed tuple. This will ensure persistence when the tuple varies.
The first-jet condition remaining in \eqref{eq:cuspdata} is smooth
at the model point, of codimension
$m=\binom{k-1}{2}+1$. Its normal rows there can be taken to be
the variations of
\begin{equation}\label{eq:pairedrows}
 \begin{gathered}
 \Gamma(A,B)\quad \text{for all unordered pairs from }
                 \{W,E_3,\ldots,E_k\},\\
                         \Gamma(W,E_2).
 \end{gathered}
\end{equation}
Choose either orientation for each unordered pair. Indeed the
rank equations differentiate to $\delta H_{ij}=0$ for $i,j\ge3$.
The range equations give the components $j\ge3$ of
$\delta a-\delta H e_1$, and the norm equation gives component
$2$, as follows from \eqref{eq:block} or differentiation on the
rank and range locus. These components are precisely the remaining
rows of \eqref{eq:pairedrows}.

\paragraph{First jets when $B_k<2n$.}
Here $m\le n+l$. We explain how to get independent rows on the
remaining coordinates. Assign distinct coordinate directions to
the pairs as follows. Assign $E_2$ to $(W,E_2)$. If $k\ge4$,
arrange the $k-1$ vertices of the first list of
\eqref{eq:pairedrows} in a cycle. Assign each cycle edge to
its starting vertex. If $k=3$ assign its only edge to $W$,
and if $k=2$ there are no such edges. In the cycle case assign
any remaining edges to distinct members of
\[
                E_1,\qquad Z_a,\qquad p(Z_a)
\]
where the last symbols mean variations of the covector coordinates.
There are enough by $m\le n+l$.

For a pair $(A,B)$ assigned to endpoint $A$, prescribe
$\dd x_0(\dd^2 g_B[A,A])$. This contributes only to the indicated
row and column among the tested pairs, up to orientation.
For an assignment to an outside state direction $Z$ (including
$E_1$), use $\dd x_0(\dd^2 g_B[Z,A])$. The other entry due to
symmetry has $Z$ in the bracket pair, hence is outside the list.
For the covector column $p(Z_a)$ prescribe the $Z_a$ component
of the bracket by the corresponding first derivatives. This
does not alter the prescribed form at $p_*$. It realizes an
arbitrary column on the tested pairs, since $p(E_i)$ have
zero derivative in this column at the model values. Choose these
columns first. Subsequent scalar second derivatives do not change
them. In the state columns the already prescribed lower jets
contribute fixed entries. Taking the assigned second derivatives
with a common sufficiently large coefficient gives full row rank
by the nonzero leading term of the designated minor.

\paragraph{Second jets when $D_k+1<2n$.}
Now $m+k-1\le n+l$. Use a different assignment for the first rows.
Each $(W,E_i)$, $2\le i\le k$, uses $E_i$, by the second derivative
of $g_W$ along $E_i,E_i$. The remaining
$\binom{k-2}{2}$ pairs use distinct extra state or covector
directions. For $k\ge3$ we have
$2l\ge D_k-2k=k(k-3)/2\ge\binom{k-2}{2}$, and for $k=2$ there
are no such pairs.

We must impose the $k-1$ equations of $B\in\R w$ as well. At
the model point, in component $i\ge2$ the second-derivative part
of $B$ is
\[
        \dd x_0\big(\dd^2 f_i[W,W]-\dd^2 g_W[W,E_i]\big).
\]
Prescribe the first term to make each such $B_i$ vanish.
These terms use none of the assigned directions for the first
rows, since their effect on those rows is in the $W$ column.
Conversely the scalar second derivatives assigned above avoid
these terms and the mixed ones displayed here. Thus the first
rows retain full rank.

On the first incidence impose $B_i-(w_i/w_1)B_1=0$ for $i\ge2$.
In the state columns of their differentials one can prescribe
arbitrary entries by the third derivatives
$\dd x_0(\dd^3 f_i[Z,W,W])$ as $Z$ ranges over all state basis
directions. Each component and column has its own entry, because
$i\ge2$ and $g_W=f_0+f_1$. The covector columns can first be
prescribed independently by the extra $Z_a$ components of
$\dd^2 f_i[W,W]$. They enter by varying $p(Z_a)$, and at $p_*$
these extra components affect neither the values of $B$ nor the
first rows. Terms from differentiating $w$ use only the already
fixed lower data in each of these prescriptions. Equivalently
one may extend $w$ smoothly off the first incidence by the
fixed rank chart before restricting the differentials to its
tangent space. This proves full rank for the combined equations.

\begin{proof}[Conclusion of Theorem~\ref{thm:sharpness}]
All the assigned jets are realized by polynomials near zero.
Multiply their differences from the constant frame by a smooth
cutoff in a sufficiently small ball, equal to one near zero.
The differences vanish at zero, so the global fields remain
independent by taking the support small. The nonzero minor
persists and the equations have a nearby solution for every
sufficiently close tuple in the strong Whitney topology. Closeness
through order three on a compact neighborhood of the origin suffices
for $C^1$ closeness of the equations. Indeed
fix the unused coordinates, apply the inverse function theorem
on the remaining ones, and use persistence of a regular zero
under small $C^1$ changes there. This last assertion also follows
by composing with the local inverse and applying Brouwer on a
small closed ball. The covector still pairs positively with the
drift. Thus in each range the required points, and hence the
minimizing arcs proved above, exist on a nonempty open family.
In the first range no jet prescriptions beyond $h=0$ are needed.
For any exponent greater than $\alpha$, applying the proposed
estimate at level $C\epsilon$ would bound $c\epsilon^\alpha$
by a higher power times a fixed constant for all sufficiently
small $\epsilon$. This is impossible.
\end{proof}

%% file: verification.tex
\section{Prescribed singular sets and smooth singular arcs}\label{sec:examples}

We return to Theorem~\ref{thm:return}. The minimum-norm compatible
control can be strictly interior on a whole perfect set of singular
times, and only one endpoint derivative need vanish. In fact we
can prescribe the first derived set, including both endpoints.
This shows why the genericity argument is essential even at
maximal odd rank.

\begin{prop}\label{prop:realize}
Let $k=2m+1\ge3$ and fix $\omega\in\R^{2m}$ with $\abs\omega<1$.
Given a closed nowhere dense $P_0\subset[0,1]$ containing $0,1$,
there exist an everywhere independent smooth tuple on $\R^{k+2}$
and a time-minimizing extremal with $\Sigma^{(1)}=P_0$ and
maximized Hamiltonian equal to one. Along this
lift $H$ has rank $k-1$ everywhere. At every $t\in P_0$ the
minimum-norm compatible control is $(\omega,0)$, and for the unit
kernel direction $e$ of the last control one has
\[
 c>0,\qquad b+\rho c=0,\qquad b-\rho c\ne0,\qquad
 \rho=(1-\abs\omega^2)^{1/2}.
\]
\end{prop}

\begin{proof}
Split each gap $(a,b)$ of $P_0$ at its midpoint and subdivide each
half dyadically toward the adjacent endpoint. Thus the intervals on
the left have endpoints $a+2^{-j-1}(b-a)$ and $a+2^{-j}(b-a)$,
$j\ge1$, and those on the right are their reflections. Call their
interiors $I=(d,d+L)$. The closed intervals avoid $P_0$ and are
locally finite off $P_0$. The sum of their lengths is at most one.

Let $\tau(s)=(s-1/3)^2(s-2/3)^2$, let $\tau_0$ equal $\tau$
on $[1/3,2/3]$ and zero elsewhere, and choose
$\chi\in C_c^\infty(0,1)$ between zero and one, equal to one on a
neighborhood of $[1/3,2/3]$. For $\epsilon_L=\epsilon\exp(-1/L)$
with a sufficiently small fixed $\epsilon>0$, define on $\R$
\begin{equation}\label{eq:gprofile}
 g(x)=\sum_I L^2\epsilon_L\tau_0((x-d)/L),\qquad
 \psi'(x)=1-\sum_I\epsilon_L(\chi\tau'')((x-d)/L),
 \qquad \psi(0)=0 .
\end{equation}
All summands have disjoint active interiors. The decay of
$\epsilon_L$ gives smoothness of $\psi$, with $\psi'=1$ on $P_0$.
Indeed $\sum_I\epsilon_L L^{-j}<\infty$ for each fixed $j\ge0$ by
comparison with $\sum_I L$. Similarly $g\ge0$ is $C^{1,1}$, since
$\tau_0$ and its first derivative match at both endpoints and the
Lipschitz constants of the first derivatives of the summands are
summable. Both $g$ and $g'$ vanish on $P_0$.

Put $y(t)=\psi(t)+g'(t)$ and $v=\dot y$ a.e. On the open middle
third of each $I$ we have $g>0$ and $v=1$. Elsewhere $v=\psi'$
a.e. and $0\le v\le1$ there because $\tau''\ge0$ outside the
middle third on $[0,1]$ and $\epsilon$ is small. Each of the two
ends of the middle third is a jump since $\tau''=2/9$ there.
These are all failures of local smoothness outside $P_0$. Their
set $D_0$ has accumulation set exactly $P_0$. Indeed, every
neighborhood of a point in $P_0$ meets gaps, and points in the
intervals approaching it must belong to intervals of lengths
tending to zero since only finitely many lengths exceed any positive
threshold. Local finiteness elsewhere gives the other inclusion.

Use coordinates $(x,y,\xi,z)$ with $\xi\in\R^{2m}$ and an invertible
skew $2m\times2m$ matrix $\Omega$. Set
\[
 Y=y+\omega\cdot\xi/\rho^2,\qquad
 V(x,Y)=-Y^2/2+\psi(x)Y ,
\]
\[
 f_i=\partial_{\xi_i}+\tfrac12\sum_{j=1}^{2m}
      \Omega_{ji}\xi_j\,\partial_z\quad(1\le i\le2m),
 \qquad f_k=\rho^{-1}\partial_y,\qquad
 f_0=\partial_x-\sum_{i=1}^{2m}\omega_i f_i+V(x,Y)\partial_z .
\]
These fields are independent by their $x,\xi,y$ components. Use
$u=(\omega,\rho v)$, $x=t$, the above $y$, $\xi=0$ and
$\dot z=V(t,y)$ with $z(0)=0$. This solves the state equation in
the ball. Since $\dot x=1$ for every control, every competitor between
these endpoints takes exactly one unit of time.

Take the covector
\[
 p_z=1,\qquad p_y=g(t),\qquad p_\xi=\omega g(t)/\rho^2,\qquad
 p_x=1-V(t,y(t))-g(t).
\]
The terms along $f_i$ for $i\le 2m$ cancel in $F_u$.
Since $g'=y-\psi$ and $g'(v-1)=0$ a.e., the equations
$\dot p_y=y-\psi$, $\dot p_\xi=(y-\psi)\omega/\rho^2$ and
$\dot p_x=-\psi' y$ give the adjoint equation. We have
\[
 h=\frac{g}{\rho^2}(\omega,\rho),\qquad
 H=\diag(\Omega,0).
\]
Thus $u$ maximizes and the maximized Hamiltonian equals one.
The singular set is $D_0\cup P_0$ by the jumps and local smoothness
off that closed set, and $\Sigma^{(1)}=P_0$.

Finally $e$ is the last unit vector and
$\alpha=p_z(Y-\psi)/\rho$. At $t\in P_0$ we have $Y=\psi$ and
$a=H(\omega,0)$, either by the brackets or directly by the fields
above. At those points $F_w$ has zero $y,\xi$ components,
$F_w x=1$, and $f_kY=1/\rho$. Hence $b=-1/\rho$ and
$c=1/\rho^2$, proving all the assertions.
\end{proof}

Taking $P_0$ to be the ternary Cantor set shows that no universal
finite order follows from maximal rank and the endpoint condition
alone. The example satisfies both local requirements on a set that
survives every finite derivative. It is outside the open dense set
of Theorem~\ref{thm:main}. Extra unused state coordinates may be
adjoined without changing the example.

Our next examples address a different distinction. Even on
an open set of frames the switching vector of an extremal
can vanish identically while its control is smooth. Such an
interval is invisible to the singular set but contributes its full
length to every switching sublevel set.

\begin{prop}\label{prop:arcs}
Let $n\ge k+1$, $k\ge2$. In the frame space on $\R^n$ there is a
nonempty open set on which some extremal has $h=0$ on a nontrivial
interval with a smooth strictly interior control. In particular,
neither the bound for $D_h$ in Theorem~\ref{thm:minimum}(a)
nor a positive-power sublevel estimate as in
Theorem~\ref{thm:sharpness} can hold generically for all extremals.
\end{prop}
\begin{proof}
It suffices to use the first $k+1$ coordinates. For even $k$ use
$(x,\xi)$ with $\xi\in\R^k$, and take
\[
 f_0=\partial_x,\qquad
 f_i=\partial_{\xi_i}+\tfrac12\sum_j\Omega_{ji}\xi_j\partial_x
 \quad(1\le i\le k),
\]
where $\Omega$ is invertible and skew. At the origin and $p=\dd x$
one has $h=0$, $H=\Omega$, $w=0$. The fields are independent everywhere
by their coordinate components. Under a small perturbation of
the tuple, keep the origin and prescribe $p_x=1$ and zero components
in unused coordinates, solving $p(f_i)=0$ for the $\xi$ components
of $p$. The relevant matrix remains invertible. Now $H$ is invertible
and $\abs w<1$. The smooth feedback $w$ preserves $h=0$, so on a
short interval the resulting lift is an extremal.

For odd $k$ use $(x,\xi,y)$ with $\xi\in\R^{k-1}$ and the same
formula for $f_i$ with $i\le k-1$ and the corresponding smaller
$\Omega$. Take $f_k=\partial_y$ and
$f_0=(1+y^2/2)\partial_x$. The fields again form an everywhere
independent tuple. On the line with all coordinates except $y$ zero take
$p=\dd x$. Then $h=0$, $H=\diag(\Omega,0)$, $w=0$,
$\alpha=-y$, $b=0$ and $c=-1$, with $e$ the last unit vector.
For nearby fields solve $h=0$ along a small compact segment of
that line by the same prescription for $p_x$ and unused components.
The remaining components vary smoothly in $y$. With the kernel
orientation continued from the original one, $\alpha$ still has
opposite signs at the two ends. At a root, the strict conditions
of (iii) in Section~\ref{sec:regularpieces} persist, by closeness
through two derivatives. The feedback $w-(b/c)e$ preserves $\alpha=0$
since $L_{w-(b/c)e}\alpha=0$. Then $\dot h=\alpha e=0$.
This gives the asserted interval. The required perturbation
conditions are open on a compact set in both constructions.
\end{proof}

In the unperturbed odd example even isolated contacts can be
arbitrarily numerous over a fixed horizon. On $\xi=0$ take $p_x=1$, $p_\xi=0$, all extra covector
components zero and $p_y=z$. Use only the last control, with value
$\operatorname{sign} z$ off its zeros. Then
$\dot z=-y$, $\dot y=\operatorname{sign} z$ and
$\dot x=1+y^2/2$. Starting at $x=0$, $z=0$, $y=-v$ for $v>0$ gives
$z(t)=vt-t^2/2$ up to $t=2v$. Alternating the sign of this
parabolic arc every $2v$ continues the extremal. The controls jump
at the interior zeros. As $v\downarrow0$ the number of isolated
jumps on a fixed interval is unbounded while the paths stay in a
common compact region. We make no persistence claim for these
oscillations under perturbation.

%% file: comparison.tex
\section{Discussion and open questions}\label{sec:limits}

Theorem~\ref{thm:main} bounds the number of iterations of
accumulation for all input dimensions in the frame space. The
new issue in extending \cite[Theorem~6]{BCS} to odd $k>1$ is
the behavior at a return to $h=0$ when the compatible controls
form a segment. On a singular interval, differentiation can
determine the last free component of the control, as in the
augmented Pfaffian equations of \cite[\S2, (2.8)--(2.10)]{CJT}.
At a nonisolated singular time Theorem~\ref{thm:return} singles out
an endpoint even in the presence of intervening excursions.
Proposition~\ref{prop:realize} shows that the alternative between
the two endpoints is necessary.

For scalar controls, Ivanov \cite[abstract]{Iv} studies a class
of problems under hypotheses ensuring chattering. For $C^r$
fields, $r\ge4$, he obtains $C^{r-4}$ regularity of extremal
controls up to modification on a null set, away from the switching
times and their finitely many accumulation points.
For $k=1$, Theorem~\ref{thm:dependent} bounds the depth of
accumulation on an open dense set of smooth pairs, without any
assumption that chattering occurs.

The codimension argument concerns jets of the fields. For
comparison, del Pino and Shin \cite[Theorem~2]{dPS} obtain infinite
codimension for a set of horizontal curve germs containing all
singular germs, for a fixed real analytic bracket-generating
distribution. Here the smooth curves used to differentiate
constraints are constructed from a failure of codimension growth.
The state of such a curve may move even on a locus of dependent
field values. In view of the examples in \cite[pp.~1--2]{IY}
and their discussion of \cite[Theorem~2.13]{CJT}, it is important
that the proof of Theorem~\ref{thm:dependent} counts moving arcs
there. The drift varies freely in this theorem. The question for
a fixed drift, in particular for driftless systems, requires a
different genericity argument.

For minimizers, the distinction between the unrestricted endpoint
map and its restriction to sphere-tangent variations enters
directly in \eqref{eq:secondineq}. For a fixed time horizon and
quadratic control cost, Chitour, Jean and Tr\'elat
\cite[Proposition~2.8 and Corollary~2.9]{CJT} state that for generic
field tuples nontrivial singular trajectories are strictly abnormal
and, with at least two inputs, cannot minimize. Here the unrestricted
linearized endpoint map is onto on each minimizing subarc, and
the sphere-tangent image has codimension one, even for variations
supported on a prescribed set of positive measure.

For a disk of controls in state dimension four, suppose
$f_1,f_2,[f_0,f_1],[f_0,f_2]$ span the tangent space at a
switching zero. For a single interior crossing with $|H_{12}|<|a|$,
Caillau, F\'ejoz, Orieux and Roussarie
\cite[(A), Theorem~3.3]{CFOR} describe a continuous local extremal
flow. The nearby initial data leading to a crossing form a
smooth hypersurface on which the crossing time is smooth.
In a separate study of the boundary case $|H_{12}|=|a|$,
Orieux and Roussarie \cite[\S2.3, Theorems~2--3]{OR} analyze
the flow under conditions (A) and (5).
The polar-coordinate cancellation in their proof of
Proposition~3 has a counterpart in
\eqref{eq:angcancel}. Theorem~\ref{thm:cusp} describes individual
germs in any dimension, including a nonzero component $B_z$ in
the kernel. We have not obtained a stratification of the
neighboring flow. In the separated disk case, Caillau and
Orieux \cite[(A1), Theorems~2--3]{CO} give sufficient conditions
for local minimality involving normality and the exponential map.
For the regular arcs near $h=0$ in Theorem~\ref{thm:sharpness}
we compare the endpoints of all competitors directly.

The size of small switching values also enters regularity
estimates. For example \cite[(H5), (2.5)]{CWW} assumes a linear
measure bound on a switching sublevel set in a bang-bang control
problem. We obtain such a bound in Theorem~\ref{thm:spacing} in
the range $B_k\ge2n$. Appendix~\ref{sec:minquant} gives a
positive power for every $k\ge2$ and a corresponding translation
estimate. In sub-Riemannian geometry, bounds for translations
of geodesic velocities depend on the step in
\cite[Theorems~1--2]{LZ} and Besov regularity depends on the
degree of abnormality in \cite[Theorem~1.3]{LDL}. Transport of
annihilators as in \cite[Lemma~2.8]{LDL} also enters \eqref{eq:span}.
In the minimum-time problem the drift acts during each control
pulse. Cancellation of the first time moment in \eqref{eq:commute}
allows us to use transported brackets in the presence of this drift.

The optimal generic Fuller order remains open. An order bound
alone gives no uniform count of isolated singular times. For
minimizers with $D_k+1<2n$, the arguments here do not decide
whether the uniform jump and variation bounds extend to that range.
Nor do they identify the best exponent for the measure of small
switching values there. The exponent $1/2$ in
Theorem~\ref{thm:sharpness} is an upper limit on any generic
exponent for frames in that range.

%% file: geometry.tex
\section{Where the different orders can occur}\label{sec:geometry}

The dimension estimates also constrain the locations of singularities
simultaneously across trajectories. Write
$\mathbb S^*M=(T^*M\setminus0)/\R_{>0}$ for the bundle of positive
covector rays. It has dimension $2n-1$. The sign of the covector is
retained.

\begin{cor}\label{cor:geom}
In either Theorem~\ref{thm:main} or Theorem~\ref{thm:dependent}, the
open dense set can be chosen to have the following properties. For
$k\le 2n-1$ and $K$ as in the respective theorem, there are nested
closed sets $Z_0\supset\cdots\supset Z_K$ in $\mathbb S^*M$,
depending only on the tuple. For $D=\cE_\lambda$ or $\cG_\lambda$
under the respective hypotheses of Theorem~\ref{thm:exception},
\begin{align*}
 t\in D^{(j)}&\ \Longrightarrow\ (q(t),[p(t)])\in Z_j,\\
 \dim_{\mathrm H} Z_0&\le 2n-1-k,\qquad
 \dim_{\mathrm H} Z_j\le K-j\quad(1\le j\le K).
\end{align*}
Here $\dim_{\mathrm H}$ denotes Hausdorff dimension in smooth
Riemannian charts. The set $Z_K$ is locally finite and meets the
bundle over each compact subset of $M$ in a finite set.
For any compact $C_*\subset M$ there is $\tau>0$, depending on
$f,C_*$, such that any two distinct times in $D^{(K)}$ on a
single such path with states at those times in $C_*$ are separated
by at least $\tau$. Hence at most $1+T/\tau$ such times occur in
$[0,T]$. The statements include $\Sigma_q$ and $\Sigma_u$ on
extremals by inclusion, and $D_h$ for time minimizers if $k\ge2$.
\end{cor}

\begin{proof}
Use $S_0=\{h=0\}$ at order zero and the corresponding $S_j$ of
\eqref{eq:induct} for $j\ge1$, starting with $\cB_*$ for the full
space. In the jet spaces with positive covector rays take the closure
of the image of each $S_j$ under passage to rays. Call these closed
sets $Y_j$. Locally one takes unit covectors. Positive homogeneity
splits off a free radial factor before closure. Thus codimension
is at least $k$ at index zero and at least $k+\delta_k+j-1$ at
$1\le j\le K$, by the preceding estimates. Truncation sends $Y_{j+1}$
into $Y_j$. Define $Z_j$ as the inverse image of $Y_j$ by
\[
 (q,[p])\longmapsto (j^{r_j}_q f,[p]),\qquad
 r_0=0,\qquad r_j=j+1\quad(j\ge1).
\]

We verify open dense transversality for these maps. In coordinate
boxes we stratify the semialgebraic closed sets by finite $C^a$
stratifications with Whitney condition (a), taking $a>2n$.
Indeed \cite[\S\S1.1--1.3]{Loi} gives a compatible Verdier
stratification for each finite family in the semialgebraic
structure. If $x$ lies in a stratum $A$ in the frontier of $B$,
the distance of every unit vector of $T_x A$ to $T_y B$ is
$O(|y-x|)$ as $y\to x$ in $B$. Thus each limit of $T_y B$
contains $T_x A$, which is condition (a). Work in local ray
charts as needed. Perturb
the fields by the cutoff polynomials of Section~\ref{sec:inc},
now of degree at least $\max_j r_j$. The evaluation including the
parameters is a submersion, since parameters span all jet fibers
and the source already varies $q,[p]$. The inverse image of each
stratum is a $C^a$ manifold. Sard's theorem applied to its projection
onto the parameter space shows that almost every parameter gives
transversality to that stratum. Indeed, surjectivity of this
projection's differential is equivalent to transversality of the
fixed-parameter map, by the submersion just noted. The dimension
of the source of the projection minus that of its target is at most
$2n-1<a$.

On a compact source block transversality to all strata of the
closed set is open. Otherwise we could take maps $g_i$ converging
in $C^1$ to a transverse map $g$, and points $x_i\to x$ where
transversality fails. After extraction $g_i(x_i)$ belongs to one
stratum $B$ and $T_{g_i(x_i)}B$ converges to a plane $P$. Take a
convergent subsequence of unit covectors annihilating both
$T_{g_i(x_i)}B$ and $\im\dd g_i(x_i)$. Closedness gives a stratum
through $g(x)$ and by (a) its tangent space lies in $P$. The
limiting covector therefore contradicts transversality of $g$ at
$x$. A finite collection of compact ray
charts covers the fibers over each compact coordinate block, with
the blocks chosen to cover by their interiors. Use the locally
finite perturbation argument of Section~\ref{sec:inc} to obtain
the open dense condition on all blocks at once.

Preimages of strata now have dimension at most $2n-1$ minus the
corresponding codimension. This gives the claimed Hausdorff bounds
by countable covers. At the top index the codimension is at least
$2n-1$, also when $K=0$ and $k=2n-1$. The only strata that can be
met have exactly that codimension. Near a hit, no different such
stratum can accumulate there, by the frontier condition and the
strict dimension drop on a frontier. The preimage is locally
zero-dimensional and discrete. Closedness gives local finiteness,
and the fibers over a compact base set form a compact bundle.

For the separation assertion we ensure that at an \emph{actual}
top-order time no frozen control in the ball gives zero velocity in
$\mathbb S^*M$. This is automatic for frames. For unrestricted tuples
and $k\le2n-2$ we have $K\ge1$, so the actual lifted second jet lies
in $\cB_*$. A zero ray velocity at a control $v$ would mean
$F_v=0$ and $-(\dd F_v)^\TT p=\gamma p$ for some scalar $\gamma$.
Then the fixed state with covector $e^{\gamma t}p$ and constant
control $v$ is a smooth arc in $\cB_*$ by homogeneity. The count
of Section~\ref{sec:stationary} excludes these data generically.
More explicitly, the locus of such data is semialgebraic, conic in
$p$, and has codimension at least $2n$. Project, take closure and
apply avoidance as before. For $k=2n-1$ one excludes
$h=0$, $p(f_0)=0$ instead, which gives $2n$ independent value
equations and is necessary for zero state velocity at $h=0$.

If the asserted separation failed there would be pairs of times
with differences tending to zero. Over $C_*$ only finitely many
initial and terminal rays are possible, so choose a subsequence
with each endpoint fixed in the ray bundle. The projected lifted
velocities are smooth in position and affine in control. They are
uniformly bounded on a small closed chart neighborhood of the
initial point for controls in the ball. The short paths therefore
remain in this chart and converge uniformly to the initial point,
so the two endpoints coincide. A convergent subsequence of interval
averages now gives a frozen control with zero ray velocity at that
point, a contradiction.
\end{proof}

%% file: quantitative.tex
\section{Quantitative bounds on clustering}\label{sec:quantitative}

Finite Cantor--Bendixson order by itself gives no power bound on
the lengths of small neighborhoods. For example, $0$ together with
$1/\log(j+1)$, $j\ge2$, has just one accumulation point. Its
$\epsilon$-neighborhood contains the interval from zero up to a
constant times $1/\log(1/\epsilon)$ for small $\epsilon$, by the gap
estimate at $j\ge1/\epsilon$. We prove a power bound for the
\emph{positive-order} times of all extremals simultaneously.

We use the fixed metric to measure $\abs p$ and the Frobenius norm
$\norm H_{\rm F}$ on matrices. Let $|I|$ denote Lebesgue measure in
time, and $N_\epsilon(D)=\{t\in[0,T]:\operatorname{dist}(t,D)<\epsilon\}$.

\begin{theorem}\label{thm:quantitative}
There is a number $0<\beta=\beta(n,k)<1$ with the following properties.
Use the open dense sets in Theorems~\ref{thm:main} and~\ref{thm:dependent}.
For each such tuple and compact subset of $M$ there is a constant $C$
valid for every path staying in that compact subset, every $T>0$
and $0<\epsilon\le1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For all extremals,
\[
 |N_\epsilon(\cE_\lambda^{(1)})|\le C(1+T)\epsilon^\beta .
\]
In particular the same holds for $\Sigma_q^{(1)}$ and
$\Sigma_u^{(1)}$. Their upper box dimensions are at most $1-\beta$.
\item For $k\ge2$ and any admissible trajectory with any nonzero
adjoint, even without maximization,
\begin{equation}\label{eq:sublevel}
 \left|\{t:\abs{h(t)}+\norm{H(t)}_{\rm F}\le\epsilon\abs{p(t)}\}\right|
 \le C(1+T)\epsilon^\beta .
\end{equation}
This also gives the neighborhood estimate for $\cG_\lambda$ itself.
\end{enumerate}
\end{theorem}

\subsection{A semialgebraic estimate}
An approximate secant condition will give a power estimate
for distance to $\mathcal P(S)$. To control the dependence of
the exponent, suppose a nonnegative bounded function $m(\tau)$,
$0<\tau\le1$, is semialgebraic and tends to zero at zero. Then
$m(\tau)\le C\tau^\theta$ for some $\theta>0$. For a family given
by a fixed semialgebraic formula with real parameters, the exponent
may be chosen independently of those parameters, allowing the
constant and threshold to vary.

Indeed, by real quantifier elimination we have a Boolean combination
of tests on a finite list of polynomials for the graph in
$(\tau,z)$ and parameters. Specialize the parameters and remove
identically zero polynomials, evaluating the corresponding tests.
At any graph point one remaining polynomial must vanish, since
otherwise all signs are locally constant and the graph has interior.
Divide each such polynomial by its highest common power of $\tau$.
The resulting $P$ has $P(0,z)$ nonzero as a polynomial. For small
$z\ge0$, $\abs{P(0,z)}\ge c z^d$, where $d$ is the order of its
zero at zero, allowing $d=0$. If $P(\tau,z)=0$, this is at most
$C\tau$ by a derivative bound. For $d=0$ this is impossible near
the origin. Otherwise use $d$ bounded by the maximum original
degree in $z$ and take the reciprocal of that degree, or $1$ if
the degree is zero. The list is finite. This proves the assertion.

Work in a coordinate chart using the universal jet formulas, with
the base coordinate allowed to range over $\R^n$. Let $S\subset\cA_r$
be closed relative to the allowed jets, and semialgebraic. Fix a
compact semialgebraic box in the open space $\cA_{r+1}$.
Consider points $Y$ of this box admitting $x,x'\in S$, $v\in\B^k$
and a number $\xi$ such that
\begin{equation}\label{eq:fuzzy}
 0<\abs\xi\le\tau,\qquad
 \abs{x-\pi_rY}\le\tau,\qquad
 \left|\frac{x'-x}{\xi}-V^r_v(Y)\right|\le\tau .
\end{equation}
Then for small $\tau$
\begin{equation}\label{eq:power}
 \operatorname{dist}(Y,\mathcal P(S))\le C\tau^\theta .
\end{equation}
If the target set is empty there are no such $Y$ for small $\tau$.
In fact every limit point as $\tau\downarrow0$ belongs to
$\mathcal P(S)$ by compactness of the control ball, closedness of
$S$ and the moving secants in \eqref{eq:cone}. The supremum of the
distance truncated at one on \eqref{eq:fuzzy}, defined to be zero
for an empty domain, therefore tends to zero. For an empty target
take truncated distance to be one. The supremum is semialgebraic
by the order definitions of distance and supremum, so the preceding
estimate applies. The box endpoints may be treated as parameters.

\subsection{Counting visits near successive incidences}
On a time interval of length at most one in one chart, keep the
lifted jets used below inside fixed compact subsets of their open
jet spaces, and with fixed Lipschitz bounds. Finitely many compact
boxes as above suffice. Put
\[
 A(S,\epsilon)=
 \{t:\operatorname{dist}(x_r(t),S)\le\epsilon\}.
\]
Throughout this estimate $A(S,\epsilon)$ is restricted to the
time interval under consideration. Partition the interval into
pieces of length $\epsilon^{1/4}$ with possibly a shorter last piece.
Those on which the time set $A(S,\epsilon)$ has diameter at most
$3\epsilon^{1/2}$ contribute total measure at most $6\epsilon^{1/4}$.

In any other piece every $t\in A(S,\epsilon)$ has a partner
$t'\in A(S,\epsilon)$ in the same piece with
$\epsilon^{1/2}\le\abs{t'-t}\le\epsilon^{1/4}$. Let $v$ be the
average control between them and $Y=x_{r+1}(t)$. Then
\[
 \left|\frac{x_r(t')-x_r(t)}{t'-t}-V^r_v(Y)\right|
 \le C\abs{t'-t}
\]
by \eqref{eq:total}, affinity and the Lipschitz bound on $x_{r+1}$.
Choose points $x,x'$ of $S$ within $2\epsilon$ of the respective
jets. Substitution adds at most $4\epsilon^{1/2}$ to this error.
Thus \eqref{eq:fuzzy} holds with $\tau=C_1\epsilon^{1/4}$ and
$\xi=t'-t$. By \eqref{eq:power},
\begin{equation}\label{eq:measurestep}
 |A(S,\epsilon)|\le 6\epsilon^{1/4}+
 |A(\mathcal P(S),C_2\epsilon^{\theta/4})|
\end{equation}
for small $\epsilon$. Neither the set of visits nor its complement
has to contain an interval.

For $k\le2n-1$ take $S_1,\ldots,S_{K+1}$ as in
\eqref{eq:induct}, with the full-space choice as appropriate.
They are closed and the last set is avoided. For a fixed tuple
as in the theorem the lifted jets over a compact base set with
covectors bounded above and away from zero form a compact set
disjoint from $S_{K+1}$. Thus the final term at this level is
zero for all sufficiently small radii. Iterating
\eqref{eq:measurestep} backwards gives a power bound for
$|A(S_1,\epsilon)|$. We can always decrease the exponent
to lie strictly between zero and one. At a step whose next bound
has exponent $\gamma$, one can use
$\min(1/4,\theta\gamma/4)$ at the current step.

\subsection{Application to the two time sets}

The first application uses $S_1$ directly. For the second we
include an extra incidence at first order.

\begin{proof}[Proof of Theorem~\ref{thm:quantitative}]
We first take $k\le2n-1$ and work on one chart interval.

\textbf{(a)} By Lemma~\ref{lem:larger}, $x_2(t)\in S_1$ on
$\cE_\lambda^{(1)}$. By Lipschitz continuity its
$\epsilon$-neighborhood lies in $A(S_1,C\epsilon)$, except
possibly for a strip of length $\epsilon$ at either end if the
nearby time lies outside the chart interval. The power bound
therefore applies. The other two sets are included by \eqref{eq:incl}.

\textbf{(b)} We use one more step starting with $S=\{h=0,H=0\}$
at order one. We have $\mathcal P(S)\subset S_1$. Indeed the
secants of two points with $h=0$ in \eqref{eq:cone} give a
velocity annihilating $\dd h$, by the same segment estimate as
for coordinate changes. Hence $a-Hv=0$, which gives $a=0$, and
the nullity is $k\ge2$. We can therefore apply
\eqref{eq:measurestep} and bound its last term by the estimate
for $S_1$. The sublevel condition in \eqref{eq:sublevel} implies
distance at most $C\epsilon^{\theta'}$ from $S$ on the compact
boxes. This follows by the same supremum argument as in
\eqref{eq:power}, using the continuous semialgebraic function
$\abs h+\norm H_{\rm F}$ and the upper bound on $\abs p$.
This proves the local bound. The neighborhood assertion for
$\cG_\lambda$ follows by Lipschitz continuity.

We take the smaller of the exponents for these two arguments
when both apply. All formulas involve only $n,k$ and finitely
many steps. For $k\ge2n$ the vector $h$ never vanishes on the
allowed lifts of the chosen tuple, so compactness after normalizing
$p$ suffices directly.

Finally, subdivision into at most $C(1+T)$ chart intervals is
uniform for paths in a fixed compact base set. Use finitely many
relatively compact charts with smaller interiors covering the set.
State speeds are uniformly bounded, so a positive uniform time
length works. On each interval rescale $p$ by a constant positive
factor to have initial norm one. The linear adjoint equation
gives uniform upper and positive lower bounds in the chart.
Smoothness of the fixed tuple gives the required compactness and
Lipschitz bounds through the last jet order, using one further field
derivative. The time sets in the statement are unchanged by
rescaling. Summing the estimates, including the end strips, and
enlarging the constant for the remaining radii proves both bounds.
The upper box dimension estimate follows by packing disjoint
time intervals of radius $\epsilon$ centered in the set.
\end{proof}

For arbitrary controls the second estimate quantifies
the spanning property \eqref{eq:span} on small time sets.
\begin{cor}\label{cor:gramian}
For $k\ge2$, fix also a bound on $T$. Let $B(t)$ be the matrix
in an orthonormal basis at the initial point with the $k$ field
columns and the $k^2$ ordered bracket columns of \eqref{eq:span}. Uniformly over the trajectories as in
Theorem~\ref{thm:quantitative} and measurable sets $I\subset[0,T]$,
\[
 \int_I B(t)B(t)^\TT\,\dd t\ \succeq\
 c\abs I^{\,1+2/\beta}\operatorname{Id}
\]
with $c>0$ and the order of symmetric matrices.
\end{cor}
\begin{proof}
Start with any unit covector and propagate it by the adjoint. Its
norm is bounded below uniformly for bounded horizons by the linear
equation on the compact set. If $\abs I>0$, choose
$\epsilon=(\abs I/(2C(1+T)))^{1/\beta}$ with $C\ge1$ in
\eqref{eq:sublevel}. On at least half of $I$ in measure, the sum
$\abs h+\norm H_{\rm F}$ is at least a fixed positive multiple of
$\epsilon$. The quadratic form of the integrand on that initial
covector is $\abs h^2+\norm H_{\rm F}^2$. Integration proves the
claim.
\end{proof}

%% file: minimizers.tex
\section{Quantitative regularity of minimizing controls}\label{sec:minquant}

Theorem~\ref{thm:quantitative}(a) controls the clustering of
nonisolated times. The last example of Section~\ref{sec:examples}
illustrates the problem with isolated contacts on general
extremals. For minimizers we can estimate all small switching
values, including isolated zeros, even in the dimensions where
Theorem~\ref{thm:uniform} does not apply. The extra ingredient
is a lower bound on the distance to strictly interior controls
measured by the uniform norm of a primitive.

\begin{theorem}\label{thm:smallh}
Suppose $k\ge2$. With the generic tuples and compact-set convention
of Theorem~\ref{thm:quantitative}, there exists
$0<\gamma=\gamma(n,k)<1$ such that for every time minimizer and
every extremal lift of it,
\begin{equation}\label{eq:smallh}
 \left|\{t:\abs{h(t)}\le\epsilon\abs{p(t)}\}\right|
       \le C(1+T)\epsilon^\gamma,\qquad 0<\epsilon\le1 .
\end{equation}
The same estimate holds for $|N_\epsilon(D_h)|$. In particular
the upper box dimension of $D_h$ is at most $1-\gamma$.
For $1\le p_*<\infty$ the minimizing control satisfies
\begin{equation}\label{eq:translation}
 \int_0^{T-\ell}\abs{u(t+\ell)-u(t)}^{p_*}\,\dd t
 \le C_{p_*}(1+T)\ell^\gamma,\qquad 0<\ell<\min(1,T).
\end{equation}
Consequently $u\in W^{\sigma,p_*}([0,T])$ for $0<\sigma<\gamma/p_*$.
The constants are independent of the minimizing trajectory, its
duration and the lift.
\end{theorem}

\subsection{A quantitative shortening test}

We quantify the endpoint construction of Lemma~\ref{lem:goh}
along a Lipschitz reference control, keeping track of the margin
to the sphere and the length of the interval.

\begin{lemma}\label{lem:shorten}
For the given compact region there are $c>0$, $L_0>0$ and a positive
integer $N=N(n,k)$ with the following property. On a minimizing
subarc of length $L\le L_0$, parametrized from zero, let $u_0$
be any control satisfying
\[
 0<\xi\le1,\qquad \abs{u_0}\le1-\xi,\qquad
 \operatorname{Lip}(u_0)\le\xi^{-1}.
\]
Then
\begin{equation}\label{eq:primitive}
 \sup_{0\le t\le L}\left|\int_0^t(u-u_0)\,\dd s\right|\ge c(\xi L)^N .
\end{equation}
\end{lemma}
\begin{proof}
Use finitely many enlarged compact coordinate neighborhoods. Take
$L_0\le1$ so small that all the short paths under consideration from
each starting point, including variations and the path driven by
$u_0$, stay in one such chart. This follows from uniform speed
bounds. Apply Theorem~\ref{thm:quantitative} on the enlargement.

Use the moving coordinates of Lemma~\ref{lem:goh}, now around
the reference path for $u_0$. We can choose the $n$ columns of
\eqref{eq:span} for that path at times in $[L/4,3L/4]$ separated
by at least $L/(10n)$ and with successive distances from the
spans of the preceding columns at least $c_1 L^{1/\beta}$.
Indeed, we exclude neighborhoods of radius $L/(10n)$ around
the times already chosen. The time set remaining has measure at least $L/4$.
Take a unit covector annihilating the previous span. On some
remaining time the sum $\abs h+\norm H_{\rm F}$ for its adjoint
is at least $c_2 L^{1/\beta}$, by \eqref{eq:sublevel} with
sufficiently small constant and a uniform lower bound on the adjoint
norm. One of the columns has at least a fixed fraction of that
pairing in absolute value. This proves the assertion by induction.
All columns are bounded, so by the determinant formula the inverse
basis matrix has norm at most $C L^{-n/\beta}$.

Use the pulses from Lemma~\ref{lem:goh} with amplitude $\xi/2$.
For an integer $m\ge\max(2,n/\beta)$ the resulting parameter map
in moving coordinates, defined on $\abs z\le c_3 L^2$, has the form
\[
 x_0+Pz+e(z),\qquad
 \norm{P^{-1}}\le C(\xi L)^{-m},\qquad
 \abs{e(z)}\le C\xi^{-1}\abs z^{3/2}.
\]
Here $c_3$ is small enough for disjoint windows before the final
time. To verify uniformity, the short reference flows and their
inverses have bounded spatial derivatives through order three,
by differentiating the integral equation in initial data. The
pulled-back fields $g_i$ have bounded spatial derivatives through
order two. Their time derivatives are the pullbacks of
$[F_{u_0(t)},f_i]$, with bounded first spatial derivatives and
Lipschitz constant in time at most $C\xi^{-1}$. Thus the linear
Taylor approximation in time used in \eqref{eq:commute} has remainder
at most $C\xi^{-1}\abs{t-t_0}^2$. All other estimates there use
only uniformly bounded derivatives. The same expansion therefore
holds for this Lipschitz reference with the stated errors.
For finitely many windows the compositions preserve the bound
by the spatial Lipschitz estimates on their leading coefficients.

We choose the parameter radius $a=c_4(\xi L)^{2m+4}$. For small
$c_4$ we have
\[
 \norm{P^{-1}}\max_{\abs z\le a}\abs{e(z)}
 \le C(\xi L)^{-m}\xi^{-1}a^{3/2}\le a/2.
\]
The fixed point argument gives a ball of radius
$c_5(\xi L)^{3m+4}$ around $x_0$ in the image. After the pulses
this image stays fixed in moving coordinates. The same argument
as at the end of Lemma~\ref{lem:goh} therefore reaches every
endpoint whose inverse image at time $L$ lies in the interior of
this ball, at a strictly earlier time.

Finally, if the left side of \eqref{eq:primitive} is $d_0$, the
actual endpoint differs from the reference endpoint by at most
$C d_0$. In the integral equation the term
$\int_0^t\sum_i (u_i-u_{0,i}) f_i(q(s))\,\dd s$ is bounded by
$C d_0$ by integration by parts, using the velocity bound. For
the remaining difference use the spatial Lipschitz bound and
Gronwall. The inverse flow is uniformly Lipschitz as well. Thus
$d_0<c(\xi L)^{3m+4}$ with $c$ sufficiently small would permit
shortening. This proves the lemma.
\end{proof}

\subsection{Three small values of the switching vector}

For $k\ge2n$ the normalized vector $h/\abs p$ is already bounded
away from zero on the compact region by avoidance. Thus suppose
$2\le k\le2n-1$. Work on the short chart intervals of
Appendix~\ref{sec:quantitative}, rescaling $p$ once on each interval
so it is bounded above and away from zero. We use the first
incidence $S_1$ on that chart. Three sufficiently small values of
$|h|$, separated on a suitable time scale, imply that the middle
jet is near $S_1$. The extra time to the right in the next lemma
is needed for the shortening test. All constants are uniform on
the chosen charts.

\begin{lemma}\label{lem:three}
Let $N$ be as in Lemma~\ref{lem:shorten}, let $P_*>8N+12$ be an
integer, and put $\omega=1/(2N)$. There exist $C>0$ and
$\eta>0$ such that the following holds for small $\tau>0$.
Let $t$ be a time on a minimizing trajectory with at least
$\tau^\omega$ time remaining in the chart interval. Suppose there
are lengths $D_-,D_+\in[\tau^2,\tau]$ with all three times
$t-D_-,t,t+D_+$ in that interval and
\begin{equation}\label{eq:triple}
 \abs{h(t-D_-)},\ \abs{h(t)},\ \abs{h(t+D_+)}\ \le\ d_0=\tau^{P_*}.
\end{equation}
Then $\operatorname{dist}(x_2(t),S_1)\le C\tau^\eta$.
One can choose $\eta$ depending only on $n,k,P_*$.
\end{lemma}

\begin{proof}
Translate $t$ to zero. In the estimates on either side we will
orient the interval from $0$ to $D=D_+$ or $D_-$ as in
Section~\ref{sec:return}. In this convention $b,c$ retain their
initial values and $y(0)$ changes sign on reversal. We will use
Lemma~\ref{lem:shorten} only in the original forward orientation.

\paragraph{Quantitative separation from the incidence.}
At the central jet put
\[
 R_0=\abs h+\min_{v\in\B^k}\abs{a-Hv},\qquad
 \rho_+=\sqrt{\max(0,1-\abs w^2)} .
\]
On each side, integration of $\dot h$ yields
$\abs{a(0)-H(0)\bar u}\le C(D+d_0/D)\le C\tau$, with the average
on that side. In particular $R_0\le C\tau$.
Let $M_H$ be the maximum absolute determinant of the principal
blocks of size $2\lfloor k/2\rfloor$ of $H$. Define a margin
$\delta=0$ if $M_H=0$. Otherwise use
\[
 \delta=\begin{cases}
 \min(1,M_H,\max(0,1-\abs w)) & k\ \text{even},\\
 \min(1,M_H,\big|\,\abs b-\rho_+\abs c\,\big|) & k\ \text{odd}.
 \end{cases}
\]
This is a continuous semialgebraic function, including at lower
ranks because of the factor limiting it by $M_H$. The zero set of
$R_0+\delta$ is exactly $S_1$. This uses compatibility in the closed
ball and the singleton equation. By the estimate of
Appendix~\ref{sec:quantitative} on compact boxes,
\begin{equation}\label{eq:margin}
 \min\{1,\operatorname{dist}(x_2(0),S_1)\}
 \le C(R_0+\delta)^{\theta}
\end{equation}
for some $\theta>0$ depending only on $n,k$. The distance to an
empty set is interpreted as infinity.

It suffices to prove that \eqref{eq:triple} is impossible if
$\delta>0$ and $\tau\le c_0\delta^{m_0}$ for suitable $c_0>0$ and
$m_0>0$. We give the estimates with all dependence on $\delta$
polynomial. In the rest of the proof $C_\delta$ denotes a positive
bound $C\delta^{-m}$, which can increase from line to line, with
$m$ depending only on the dimensions and $P_*$. Write $O_\delta(X)$
for a quantity bounded in norm by $C_\delta X$. In particular any
finite list of requirements $C_\delta\tau^a\le c\delta^b$, $a>0$,
can be met by increasing $m_0$ and decreasing $c_0$.

Choose a block with determinant of absolute value at least $\delta$.
Throughout the needed intervals, extending forward to $\tau^\omega$,
it stays at least $\delta/2$ in absolute value by bounded jet speeds.
The formulas \eqref{eq:block} and \eqref{eq:bc} show that the
coefficients $w,\Hp$ and, in odd size, $e,b,c,g$ and their time
Lipschitz constants are bounded by $C_\delta$. Indeed the inverse
block has a determinant denominator, the length used in normalizing
the kernel column is at least one, and the inverse on its orthogonal
complement can be computed by projecting a block solution as in
\eqref{eq:blockcontrol} for the projected right-hand side. Only
finitely many derivatives are needed on bounded jets. In particular
all errors in \eqref{eq:system} are $O_\delta(r)$. In odd size
$\abs{\alpha(0)}\le C\tau$ and $\abs{y(0)}\le C_\delta\tau$.

\paragraph{Invertible case.}
Here $1-\abs w\ge\delta/2$ throughout $[0,\tau^\omega]$.
The support gap $P=r-w\cdot h$ satisfies $P\ge\delta r/2$ and
$\abs{\dot P}\le C_\delta P$. Since $C_\delta\tau^\omega$ can be
made at most one, Gronwall gives $r\le C_\delta d_0$ there.
The primitive of $u-w=-\Hp\dot h$ is bounded by $C_\delta d_0$
by integration by parts. Use the reference control $w(\lambda(t))$
in Lemma~\ref{lem:shorten}, choosing $\xi\ge C_\delta^{-1}$ using
the norm margin and Lipschitz bound. The primitive must have norm
at least $C_\delta^{-1}\tau^{1/2}$, a contradiction.

\paragraph{One kernel direction, exterior inequality.}
Use subscripts zero for central values. Assume
\[
 |b_0|-\rho_+(0)|c(0)|\ge\delta .
\]
Put $\sigma=\operatorname{sign} b_0$.
We show on each oriented side that
\begin{equation}\label{eq:side}
 \sigma y(0)\le -\delta D/4 .
\end{equation}
This is impossible for the two opposite orientations.

First consider $\rho_+(0)\le\zeta$, where $\zeta>0$ will be chosen
as a small fixed power of $\delta$ times a constant. Integration at
the two ends of this side gives
$\bar u=w_0+\bar z e_0+O_\delta(\tau)$ with
$\bar z=e_0\cdot\bar u$, by projection of $a(0)-H(0)\bar u$.
Consequently
\[
 D^{-1}\int_0^D\abs{u-w_0}^2\le
 1-\abs{w_0}^2+C_\delta\tau\le\zeta^2+C_\delta\tau .
\]
This also covers a minimum-norm solution just outside the ball.
By Cauchy--Schwarz and the switching equation,
\[
 \int_0^D\abs\nu\le C_\delta D(\zeta+\sqrt\tau),\qquad
 \max_{[0,D]}r\le d_0+C_\delta D(\zeta+\sqrt\tau).
\]
For the second bound use
$\abs{a(0)-H(0)w_0}=\abs{\alpha(0)}\le C\tau$.
Integrating \eqref{eq:system} twice and using $\abs{s(0)},\abs{s(D)}
\le d_0$ yields
\[
 \left|y(0)+b_0D/2\right|
 \le C_\delta D(\zeta+\sqrt\tau)+2d_0/D .
\]
These constants are independent of $\zeta$. Choose
$\zeta=c_1\delta^{m_1}$ so $C_\delta\zeta\le\delta/8$, then take
$\tau$ sufficiently small as specified above. This proves
\eqref{eq:side} in this case.

If $\rho_+(0)>\zeta$, then $1-\abs w$ is bounded below by
$C_\delta^{-1}$ on the short interval, using this choice of $\zeta$.
For $0\le t\le D$ we have $\abs y\le C_\delta\tau$, and the
estimate for $P$ from \eqref{eq:system} gives
$r(t)\le C_\delta(d_0+\tau t)$ by Gronwall. Averaging
\eqref{eq:elim} from zero to $t>0$ and integrating by parts gives
\[
 \bar u_t=w_0+\bar\nu_t e_0+O_\delta(\tau+d_0/t),\qquad
 \abs{\bar\nu_t}\le\rho_+(0)+C_\delta\sqrt{\tau+d_0/t}.
\]
For the latter inequality use the norm bound on the average.
If the error bound is large the inequality follows already from
$\abs{\bar\nu_t}\le1$. Thus
\[
 \sigma(y(t)-y(0))
 \ge \delta t-C_\delta(\sqrt\tau\,t+\sqrt{d_0 t})
\]
by integrating $\dot y$. Integrate $\dot s=y+O_\delta(r)$
over this side. The result is
\[
 \sigma y(0)\le-\delta D/2+
 C_\delta(\sqrt\tau\,D+\sqrt{d_0 D}+d_0/D).
\]
As $D\ge\tau^2$ and $P_*>12$, this again gives \eqref{eq:side}.

\paragraph{One kernel direction, interior inequality.}
It remains that $\rho_+(0)\abs{c(0)}-\abs{b(0)}\ge\delta$.
On $[0,\tau^\omega]$, $\rho$ and $\abs c$ are bounded below by
$C_\delta^{-1}$ and $\rho\abs c-\abs b\ge\delta/2$. Indeed these
bounds first hold at zero and persist by the coefficient estimates,
using the square root modulus or differentiating away from zero.
Set $\ell=-b/c$ and $v_0=w+\ell e$. Then $1-\abs{v_0}\ge
C_\delta^{-1}$ since $1-\abs{v_0}^2=\rho^2-\ell^2$ and
$\rho-\abs\ell\ge\delta/(2\abs c)$. This reference control along
the actual lift is Lipschitz with constant $C_\delta$.
Use $Q,E$ of \eqref{eq:energy}. We have
\begin{equation}\label{eq:energyquant}
 C_\delta^{-1}r\le Q\le2r,\quad
 \abs{\dot E}\le C_\delta(r+y^2),\quad
 u-v_0=\frac e c\dot y-\Hp\dot h+O_\delta(r).
\end{equation}
In particular on any initial interval the norm of the primitive of
$u-v_0$ is bounded by $C_\delta\max(r+\abs y)$, by integration
by parts. If $c<0$, then $E\ge C_\delta^{-1}(r+y^2)$ and
$E(0)\le C_\delta\tau^2$. On $[0,\tau^\omega]$ Gronwall gives
$r+y^2\le C_\delta\tau^2$. This would give a primitive of norm
at most $C_\delta\tau$, contradicting the lower bound
$C_\delta^{-1}\tau^{1/2}$ from Lemma~\ref{lem:shorten}.

For $c>0$ use just the forward side of length $D=D_+$. Put
$M=\max_{[0,D]}\abs y$, so $M\le C_\delta\tau$. If
$M\ge d_0^{1/4}$ then $d_0\le \tau^{P_*/2}M^2$. As
$r\le C_\delta(\abs E+y^2)$, \eqref{eq:energyquant} and
Gronwall give
\[
 E(t)=-\frac{y(0)^2}{2c(0)}+O_\delta(\tau M^2),\qquad
 r(t)\le C_\delta M^2.
\]
Here $Q(0)\le2d_0$, and $Q(D)\le2d_0$ as well. Since
$c(t)/c(0)=1+O_\delta(\tau)$, we have
\[
 y(t)^2\ge y(0)^2-C_\delta\tau M^2,\qquad
 \left|y(D)^2-y(0)^2\right|\le C_\delta\tau M^2 .
\]
If $\abs{y(0)}\ge M/2$, then $\abs y\ge M/3$ with constant sign,
so $\dot s$ has that sign and magnitude at least $M/4$ a.e.
This contradicts $|s(D)-s(0)|\le2d_0$ since
$DM\ge\tau^2 d_0^{1/4}$.

Otherwise a maximum of $\abs y$ occurs at a time $t_1\in(0,D)$,
where $2r(t_1)\ge Q(t_1)\ge C_\delta^{-1}M^2$. Repeat the support
estimate \eqref{eq:normal} with $\sigma=\operatorname{sign}y(t_1)$,
starting at the last zero of $y$ before $t_1$, or at zero time
if there is none. At a zero of $y$, $Q=E\le C_\delta\tau M^2$.
At zero time $r\le d_0$. Thus the starting support gap is at most
$C_\delta\tau M^2$ in either case. The row
$\abs y\,w^\TT\Hp/\rho$ has norm at most $C_\delta\tau$ and
Lipschitz constant $C_\delta$. Integration by parts as in
Section~\ref{sec:return} gives
\[
 (P-\sigma\rho s)(t_1)\le C_\delta\tau M^2,\qquad
 \big|u(t_1)-(w+\sigma\rho e)(t_1)\big|\le C_\delta\sqrt\tau .
\]
Here $r(t_1)>0$, so the lift is smooth there. It follows that
$\sigma\dot y(t_1)\ge\delta/2-C_\delta(\sqrt\tau+M^2)>0$,
a contradiction.

We are left with $M<d_0^{1/4}$. The same Gronwall estimate without
absorbing $d_0$ gives $\max r\le C_\delta(d_0+M^2)$.
The primitive in \eqref{eq:energyquant} now has norm at most
$C_\delta d_0^{1/4}$ on this shorter interval. The lower bound
from Lemma~\ref{lem:shorten} is at least
$C_\delta^{-1}D^N\ge C_\delta^{-1}\tau^{2N}$. This is impossible
since $P_*/4>2N$.

Each comparison used to obtain a contradiction has the form
$\tau^a\le c\delta^b$ with $a>0$ and exponents depending only
on $n,k,P_*$. We may take $m_0$ larger than all finitely many
ratios $b/a$ and $c_0$ sufficiently small. Under
\eqref{eq:triple} we must therefore have
$\delta\le C\tau^{1/m_0}$. By \eqref{eq:margin} and $R_0\le C\tau$
the desired bound follows with
$\eta=\theta\min(1,1/m_0)$.
\end{proof}

\subsection{Sublevels and translations}

The set of times without a separated sample on each side
can be bounded in measure by subdivision. For the rest we
use the estimate of Appendix~\ref{sec:quantitative}.
\begin{proof}[Proof of Theorem~\ref{thm:smallh}]
If $k\ge2n$, the uniform positive lower bound on $|h|/|p|$
gives \eqref{eq:smallh} directly. Otherwise fix $P_*=8N+13$.
On each chart interval $\abs p$ is bounded above
after the chosen constant normalization. Set
$\tau=(C_0\epsilon)^{1/P_*}$ with $C_0$ at least this upper bound
and at least one. Write $A$ for the time set in
\eqref{eq:smallh} on this interval. For small $\epsilon$, discard a
final strip of length at most $\tau^\omega$. Partition the remainder
into pieces of length at most $\tau$, using at most $1+1/\tau$
pieces. In each piece with hits, omit the parts of $A$ within
$2\tau^2$ of the infimum or supremum of the hits in that piece.
This costs at most $4\tau^2(1+1/\tau)$ in measure. Every remaining
hit has a hit on each side in the same piece at distance at least
$\tau^2$. Thus these times belong by Lemma~\ref{lem:three} to
$A(S_1,C\tau^\eta)$ in the notation of
Appendix~\ref{sec:quantitative}. The estimate there for visits to
$S_1$ gives
\[
 |A|\le \tau^\omega+8\tau+C'\tau^{\eta\beta_1}
\]
for a dimension-dependent $\beta_1>0$. When $K=0$ the last term
vanishes for small $\tau$ by avoidance. Sum over the chart
intervals and enlarge the constant for the remaining radii.
This proves \eqref{eq:smallh} with some $0<\gamma<1$.

The normalized switching vector $h/\abs p$ is uniformly Lipschitz
on the whole time interval by the state and adjoint equations and
the compact-set bounds. This proves the neighborhood and box
dimension assertions. Write $z(t)=\abs{h(t)}/\abs{p(t)}$.
Off the null set of zeros the control is the normalized direction,
so for almost all $t$ with both times in the interval
\[
 \abs{u(t+\ell)-u(t)}\le C\min(1,\ell/z(t)).
\]
This follows by adding and subtracting the vector at the second
time divided by the first length. Use \eqref{eq:smallh} on
$\{z\le\ell\}$ and on $2^j\ell<z\le2^{j+1}\ell$, $j\ge0$,
extending the sublevel bound trivially to radii above one. The sum
is bounded by a constant times
$(1+T)\ell^\gamma(1+\sum_{j\ge0}2^{-j(p_*-\gamma)})$.
This proves \eqref{eq:translation}. Integration against
$\ell^{-1-\sigma p_*}\,\dd\ell$ near zero gives the stated
fractional Sobolev regularity by the double-integral definition.
\end{proof}